\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=25mm,right=25mm,top=24mm,bottom=24mm,
 headheight=15pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{enumitem,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\definecolor{ink}{RGB}{23,49,73}
\definecolor{sea}{RGB}{0,91,98}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdftitle={High Schmidt number in compositions of two PPT channels with diagonal orthogonal covariance},
pdfauthor={Aabhas Gulati, Ion Nechita, Sang-Jun Park},
pdfsubject={A counterexample to the PPT-squared conjecture for DOC maps},
pdfkeywords={PPT channels, sign covariance, Schmidt number, entanglement breaking, factor width},
bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2}
\newtheorem{intromain}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Diag}{\operatorname{Diag}}
\newcommand{\off}{\operatorname{off}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\ii}{\mathrm i}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Ucal}{\mathcal U}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\DeclareMathOperator{\SN}{SN}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\id}{id}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\secx}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\setlist{leftmargin=1.85em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.3em}}
\makeatother

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{High Schmidt number in PPT DOC compositions}{cover}
\begin{center}
{\LARGE\bfseries\color{ink} High Schmidt number in compositions of two PPT\\[4pt]
channels with diagonal orthogonal covariance\par}

\vspace{14pt}
{\large Aabhas Gulati\textsuperscript{1}\qquad
 Ion Nechita\textsuperscript{2}\qquad
 Sang-Jun Park\textsuperscript{3}\par}

\vspace{8pt}
{\small
\textsuperscript{1}\,Centrum Wiskunde \& Informatica (CWI), Science Park 123, 1098 XG Amsterdam, The Netherlands\\
\href{mailto:aabhas@cwi.nl}{\nolinkurl{aabhas@cwi.nl}}\\[4pt]
\textsuperscript{2}\,Laboratoire de Physique Th\'eorique, Universit\'e de Toulouse, CNRS, France\\
\href{mailto:ion.nechita@univ-tlse3.fr}{\nolinkurl{ion.nechita@univ-tlse3.fr}}\\[4pt]
\textsuperscript{3}\,School of Mathematics and Statistics, Wuhan University,
430070, Wuhan, Hubei, China\\
\href{mailto:sjpark@whu.edu.cn}{\nolinkurl{sjpark@whu.edu.cn}}\par}

\vspace{10pt}
\end{center}

\begin{abstract}
We disprove the conjecture of Singh and Nechita that composing two
PPT maps covariant under diagonal sign changes always breaks
entanglement. We construct two channels in a common basis on
$M_{22\,950}$ and give an explicit entanglement witness for their
composition. If $F(d)$ denotes the largest Schmidt number of a
composite Choi state in this class, we prove
\[
 c(d/\log d)^{0.14737}\le F(d)\le C d^{1/5.38494}
\]
for all sufficiently large $d$. The lower bound holds even for real
bistochastic channels invariant under input and output transposition
separately. Our construction uses ordered paths to turn a restriction
on the support of a vector into an obstruction to decompositions of
low Schmidt rank. We also show that the range criterion never detects
these counterexamples and determine exactly how additional diagonal
symmetries restrict the maximum Schmidt number. 
\end{abstract}

{\small
\begin{quotation}
\noindent\textbf{AI statement.}\enspace This paper was almost entirely
generated by OpenAI Astra 6.3. The authors are preparing an exposition that properly incorporates results from the literature and is human readable, which will be later
integrated into the companion paper \emph{Factor widths and compositions
of DOC maps}. We welcome contributions from others who may have been working on similar problems.
\end{quotation}}

\begingroup
\small
\setlength{\parskip}{0pt}
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\secx{Introduction}\label{sec:doc-intro}

Suppose that two quantum channels act in succession on one half of a
maximally entangled state. Each channel has positive partial transpose
(PPT), so the state shared with the reference system is PPT after the
first use. Must it become separable after the second? For channels
covariant under all diagonal unitaries, Singh and Nechita proved that
the answer is yes. They conjectured that the same conclusion holds
under covariance by diagonal sign matrices alone
\cite[Theorem~4.5 and Conjecture~5.1]{SN22}.

In this work, we disprove this conjecture. Furthermore, we show that the Schmidt number of the surviving state
can grow polynomially with the local dimension, even when both channels
are real and invariant under input and output transposition separately.

To state the problem precisely, fix an orthonormal basis of $\C^d$ and write
$M_d=M_d(\C)$, $E_{ij}=\ket{i}\bra{j}$. For a channel $\Phi:M_d\to M_d$ our Choi matrix and normalized Choi state are
\[
 J(\Phi)=\sum_{i,j=1}^d\Phi(E_{ij})\otimes E_{ij},
 \qquad \omega_\Phi=\frac1d J(\Phi).
\]
We call a map $\Phi$ PPT if both $\Phi$ and $T\circ\Phi$ are completely
positive, where $T$ denotes transposition. A channel is a completely
positive trace-preserving map. It is entanglement breaking (EB) if
applying it to one part of any bipartite state gives a separable state. Equivalently,
$\omega_\Phi$ is separable \cite{HSR03}. We call $\Phi$ \emph{diagonal
orthogonal covariant} (DOC) if
\[
 \Phi(OXO)=O\Phi(X)O,\qquad
 O=\Diag(\varepsilon_1,\ldots,\varepsilon_d),\quad \varepsilon_i\in\{-1,1\}.
\]

\begin{intromain}[A counterexample to the DOC conjecture]\label{thm:intro-pair}
There exist PPT DOC channels $\Phi,\Psi$ on $M_{22\,950}$ such that
$\Psi\circ\Phi$ is not entanglement breaking. Both channels can be
chosen bistochastic (i.e., TP and unital) in dimension $68\,850$.
\end{intromain}

\lead{The unrestricted problem.}
In 2012 Christandl asked whether two PPT channels in succession must
break entanglement \cite{Christandl12}. One motivation comes from
entanglement swapping. An intermediate station shares a PPT state
with each of two distant parties. Can a joint measurement at the station,
conditioned on one outcome, leave the parties entangled? This formulation
is equivalent to the unrestricted composition problem \cite{CMW19}. OpenAI \cite{OpenAI26} constructed two PPT maps
on $M_{10}$ whose composition has a nonzero Choi matrix with no nonzero
product vector in its range, and a PPT channel on $M_{21}$ whose square
is not EB. The DOC problem requires a different argument. Even one DOC factor rules out this use of the range criterion
in every dimension.

\lead{Two channels versus one channel used twice.} In the unrestricted setting the two universal assertions
are equivalent, since an auxiliary bit can select the next channel
\cite[Section~IV]{CMW19}. In the enlarged basis a diagonal sign can
depend on both the bit and the original coordinate. The switching
construction need not respect this symmetry. Our examples use two
different channels. Whether $\Phi^2$ can fail to be EB for a single
PPT DOC channel remains open.

\subsection{How much entanglement can survive?}

How many Schmidt coefficients are unavoidable in a pure-state description of the output? The
\emph{Schmidt number} $\SN(\rho)$ is the least $r$ such that $\rho$
is a convex combination of pure states of Schmidt rank at most $r$
\cite{TH00}. We use the same definition after normalization for a
nonzero positive operator. Thus $\SN(\omega_{\Psi\circ\Phi})>r$ means
that \emph{every} pure-state ensemble for the output contains a vector
of Schmidt rank greater than $r$.

Let $\Dcal_d$ be the set of PPT DOC channels on $M_d$ in our fixed
basis. Define
\[
 F(d)=\max_{\Phi,\Psi\in\Dcal_d}\SN\bigl(\omega_{\Psi\circ\Phi}\bigr),
 \qquad D_k=\min\{d:F(d)\ge k\}\quad (k\ge2).
\]
Extending both channels by complete dephasing on the new coordinates and
annihilating the cross terms shows that $F$ is nondecreasing.

\begin{intromain}[Growth of the Schmidt number]\label{thm:intro-growth}
There are absolute constants $c,C>0$ such that, for all sufficiently
large $d$,
\begin{equation}\label{eq:intro-powers}
 c\left(\frac{d}{\log d}\right)^{0.14737}
 \ \le\ F(d)\ \le\ C d^{1/5.38494}.
\end{equation}
The lower bound holds, with a possible change of $c$, for real
bistochastic channels satisfying
\[
 T\circ\Lambda=\Lambda\circ T=\Lambda\qquad(\Lambda=\Phi,\Psi).
\]
The upper bound holds for all pairs in $\Dcal_d$, including complex
channels with different actions on diagonal matrices.
\end{intromain}

In terms of the smallest dimension needed to reach a given Schmidt
number, we obtain, for all sufficiently large $k$,
\[
 c' k^{5.38494}\le D_k\le C' k^{100000/14737}\log k .
\]
The first two thresholds satisfy
$4\le D_2\le22\,950$ and $12\le D_3\le6843\cdot2^{103}$.
The lower bound on $D_2$ follows since the PPT$^2$ conjecture holds on $M_3$
even without covariance \cite{CMW19}. The pair on $M_{22\,950}$ uses complex entries. The real examples in Theorem~\ref{thm:intro-growth} come from
a separate family. The optimal exponent and the first dimension of failure remain open.

The upper bound is specific to the factorization problem. Under the
PPT condition alone, Johnston and Lovitz \cite{JL26} construct states
on $\C^d\otimes\C^d$ with Schmidt number at least
$d-\lfloor\sqrt{2d-1}\rfloor$. For compositions of PPT DOC channels
the largest Schmidt number grows sublinearly.

The Schmidt number quantifies the dimension needed in a pure-state
decomposition. It does not in itself imply a positive communication
rate. In particular, by Das, B\"auml and Horodecki
\cite[Theorem~1]{DBH26}, the secret-key-agreement capacity of the
composition of any two PPT channels vanishes. This applies to the
whole family in Theorem~\ref{thm:intro-growth}, even as its Schmidt
number tends to infinity.

\lead{Why tensor powers do not give the result.}
For an unrestricted pair with entangled Choi state $\rho$, tensoring
the pair already gives a polynomial lower bound in the enlarged
dimension. Indeed, entanglement of formation $E_F$ and its
regularization, the entanglement cost $E_C$, satisfy
\[
 \log_2\SN(\rho^{\otimes m})\ge E_F(\rho^{\otimes m})
 \ge m E_C(\rho)>0
\]
by the pure-state entropy bound, subadditivity and faithfulness of
entanglement cost \cite{HHT01,YHHS05}. Here the local dimension is $d^m$.

For a PPT DOC channel with any surviving coherence, the tensor
square fails DOC covariance in the product basis. Indeed, if
$\Phi(E_{ab})\ne0$ for $a\ne b$, the PPT inequalities below force a
positive $E_{aa}$ coefficient in $\Phi(E_{bb})$. Thus
$\Phi^{\otimes2}(E_{ab}\otimes E_{bb})$ has a nonzero component in
$\operatorname{span}\{E_{ab},E_{ba}\}\otimes E_{aa}$. The sign that
flips only $\ket{a,b}$ negates the input and fixes this component.
The tensor product has lost a symmetry required in the definition of $F(d^2)$.

\subsection{What a counterexample must overcome}

Diagonal symmetry imposes a strong constraint on the two maps.
Under conjugation by $L=\Diag(z_1,\ldots,z_d)$, the matrix units
$E_{ij}$ and $E_{ji}$ acquire the phases $z_i\bar z_j$ and
$z_j\bar z_i$. The full diagonal unitary group distinguishes them.
Diagonal signs give them the same character $\varepsilon_i\varepsilon_j$.
A DOC channel can therefore mix the two orientations of each coherence.
This is the only extra freedom on the off-diagonal matrix units.

Singh and Nechita \cite{SN22,SN21} treated the two diagonal unitary
covariance classes, in which a channel preserves or reverses these
orientations. Nechita and Park \cite[Corollary~6.4]{NP26} proved that
one PPT factor in either class already forces an EB composition with an
arbitrary PPT DOC partner, in either order. They also obtained almost
sure separability in their random DOC model when both environment
dimensions grow at least as positive powers of $d$
\cite[Theorem~6.5]{NP26}. Further sufficient conditions use toroidal
correlation matrices \cite{MG26} and comparison matrices \cite{Hughes26}.
Our examples exploit the simultaneous presence of both orientations
in each factor. We choose their actions on diagonal matrices to constrain every
pure-state decomposition of the output.

\lead{The range criterion.}
If a positive operator $Y$ is separable, there are product vectors
$x_\ell\otimes y_\ell$ spanning $\ran Y$ such that the vectors
$\bar x_\ell\otimes y_\ell$ span $\ran Y^\Gamma$, where
$\Gamma=T\otimes\id$ \cite{PH97}. If $Y\ne0$ and $\ran Y$ contains no nonzero
product vector, this criterion detects entanglement immediately,
as in \cite{OpenAI26}. For $d=4,5$, Tomar \cite{Tomar26} proved that
the Choi range of any nonzero composition of two PPT maps on $M_d$
contains a nonzero product vector. Under a symmetry assumption on just one factor, we
obtain both spanning conditions in arbitrary dimension.

\begin{intromain}[The ranges of a PPT composition]\label{thm:intro-ranges}
Let $\Phi,\Psi$ be PPT maps on $M_d$, and assume that at least one
of them is DOC. For $Y=J(\Psi\circ\Phi)$ there is a separable positive
operator $Z$ such that
\[
 \ran Z=\ran Y,\qquad \ran Z^\Gamma=\ran Y^\Gamma .
\]
\end{intromain}
In particular, both the ranges of $Y$ and $Y^{\Gamma}$ are spanned by separable vectors.
Indeed, decompose $Z$ into projectors onto product vectors. Its
range is spanned by those vectors, and the range of $Z^\Gamma$ is
spanned by their partial conjugates. These are exactly the two spans
required for $Y$. This holds also for singular outputs. Therefore, the two ranges alone
cannot detect the entanglement in Theorems~\ref{thm:intro-pair} and~\ref{thm:intro-growth}.

\lead{Factor width and Schmidt rank.}
Gulati, Park and Nechita \cite[Theorem~5.8]{GPN} constructed pairs of
PPT DOC channels with EB compositions of arbitrarily large factor width.
To see the distinction, average a separable decomposition of a DOC
Choi matrix over the diagonal signs. Each product vector $x\otimes y$
contributes the separable operator
\[
 2^{-d}\sum_O (O\otimes O)\proj{x\otimes y}(O\otimes O).
\]
Factor width at most $k$ means that the decomposition can be chosen
with $|\operatorname{supp}x\cup\operatorname{supp}y|\le k$ in every
summand. The examples in \cite{GPN} rule out any fixed $k$ while
remaining separable. A rank-one matrix $xy^{\mathsf T}$
can have every diagonal entry nonzero. Hence an obstruction
to decompositions on small coordinate sets is compatible with Schmidt
number one. Our key step is to choose the populations so that \emph{low
rank itself forces a restriction on the diagonal support} in a suitable
limit. This makes the graph witnesses of \cite{GPN} useful for testing
arbitrary pure-state decompositions.

\subsection{How local positivity forces high Schmidt number}

We describe the mechanism behind the lower bound. A Hermiticity-preserving DOC map has a
triple $(A,B,C)$ with common diagonal \cite{SN21}, acting by
\[
 \Phi(E_{jj})=\sum_i A_{ij}E_{ii},\qquad
 \Phi(E_{ij})=B_{ij}E_{ij}+\overline{C_{ij}}E_{ji}\quad(i\ne j).
\]
The PPT conditions are $A\ge0$ entrywise, $B,C\succeq0$ and
$A_{ij}A_{ji}\ge\max\{|B_{ij}|^2,|C_{ij}|^2\}$. Thus the population weights in opposite directions can vary considerably
while their product, and hence the allowed coherences, stay fixed.
We first work with maps and then use invertible diagonal filters to
obtain channels without changing the Schmidt number of the composition.

For an $n\times n$ positive semidefinite matrix $G$, define
\[
 \Ucal(G)_{ii}=\sum_j |G_{ji}|,\qquad
 \Ucal(G)_{ij}=2G_{ij}\quad(i\ne j).
\]
Suppose $G$ is real, $r\ge1$ is an integer, and $H$ is real symmetric with unit diagonal and
\begin{equation}\label{eq:intro-local}
 H[I,I]\succeq0\quad (|I|\le 8r),\qquad
 \Tr\bigl(H\Ucal(G)\bigr)<0 .
\end{equation}
If $G$ has $m$ nonzero entries strictly above the diagonal, we construct
two real PPT DOC channels whose composition has Schmidt number greater
than $r$ in dimension at most
\[
 n+\bigl(2+3\lceil\log_2 n\rceil\bigr)m .
\]

\lead{Keeping the coherences fixed.}
Treat the off-diagonal support of $G$ as a graph. Replace its edges by
paths and order the resulting vertices in four lists. Each new vertex
$u$ carries an original label $\pi(u)$. A stable binary sort routes
edges from source order to target order. Move each off-diagonal entry of $G$ to a chosen edge on the
corresponding path and keep the diagonal at the original vertices.
A small diagonal perturbation on those vertices and a large multiple
of the Laplacian within each label make the enlarged matrix
$\widetilde G$ positive definite.
Put $\widetilde H_{uv}=H_{\pi(u),\pi(v)}$. Each Laplacian edge of weight
$K$ joins copies of one label. It contributes $4K$ on the diagonal
and $-4K$ off the diagonal in the trace pairing, so strict negativity
survives.

With $\mathbf 1$ the all-ones vector, take the inner and outer triples
\[
 (|\widetilde G|,\widetilde G,\widetilde G),\qquad
 (W_t,\mathbf 1\mathbf 1^{\mathsf T},\mathbf 1\mathbf 1^{\mathsf T}),
 \qquad 0<t<1,
\]
where absolute values are entrywise. The entries of $W_t$ are reciprocal
in opposite directions and equal one on the support of $\widetilde G$.
Both maps are PPT. The Choi block on $\operatorname{span}\{\ket{uu}\}$
is always $\Ucal(\widetilde G)$, whereas the population matrix
$P_t=W_t|\widetilde G|$ varies. If $u$ precedes $v$ on a list and $\pi(u)\ne\pi(v)$, we set
$(W_t)_{uz}=t$ for every $z$ with $\widetilde G_{zv}\ne0$.
The ordering prevents conflicts with the reciprocal assignments.
Thus $(P_t)_{uv}=O(t)$ on these pairs and every entry is $O(t^{-1})$.

\lead{Why four lists suffice.}
Suppose that along a sequence $t\downarrow0$ the Choi matrix
is a sum of outer products of vectors
$\ket{X}=\sum_{u,v}X_{uv}\ket{uv}$ with $\rank X\le r$.
Each satisfies $|X_{uv}|^2\le(P_t)_{uv}$. Carath\'eodory's theorem lets us bound the number of terms uniformly. Passing to a subsequence,
the bounded diagonals converge to vectors $z_\ell$ with
$\Ucal(\widetilde G)=\sum_\ell z_\ell z_\ell^*$.
If one $z_\ell$ were nonzero on $q=2r+1$ distinct labels in one list, zeroing the strictly upper
triangle of that submatrix would give a triangular matrix $Y_t$.
Its first $r$ singular values are $O(t^{-1/2})$ and the others are $O(t^{1/2})$ since the discarded triangle has norm $O(t^{1/2})$. Hence
$|\det Y_t|=O(t^{(q-2r)/2})\to0$, contradicting the diagonal product.
Each $z_\ell$ thus uses at most $8r$ labels. Local positivity
gives $\Tr(\widetilde H\Ucal(\widetilde G))=\sum_\ell z_\ell^*\widetilde H z_\ell\ge0$,
a contradiction.

\subsection{The finite example and the growth estimates}

\lead{A finite certificate.}
For Theorem~\ref{thm:intro-pair} we specialize to product vectors
and use a smaller construction. Start with the affine plane over
$\mathbb F_{13}$ and retain $160$ points and all $182$ lines. Use coordinates $(x,u)$
for points and $(y,v)$ for ordinary lines. With
$\chi(a)=\exp(2\pi\mathrm i a/13)$, the nonzero entries of the
point--line block of the Hermitian adjacency matrix $S$ are
\[
 S_{(x,u),(y,v)}=\chi(x^2y)\quad (u+v=xy),\qquad
 S_{(x,u),V_x}=\chi(2xu),
\]
where $V_x$ is the vertical line through $(x,u)$.
Each point lies on $14$ lines, giving $2\,240$ incidences. Fourier
orthogonality bounds the norm of the weighted incidence matrix by
$\sqrt{26}$. The local positivity test now involves at most two points
and three lines.

Each incidence contributes one point coordinate and one midpoint.
Ordered paths for the lines contribute another $18\,470$ coordinates,
giving $2\cdot2\,240+18\,470=22\,950$. For a product vector represented by
$X=xy^{\mathsf T}$, bounds on $|X_{uv}|^2$ give inequalities for
differences of $\log_t(|x_u|/|y_u|)$ on the nonzero diagonal support.
The orders of the paths force the support in the limit to project to
one of the configurations above.

There is also a certificate at fixed parameters. For the diagonal
perturbation $\eta I$, Laplacian weight $K$ and population parameter
$t$, one can take
\[
 \eta=2^{-10},\qquad K=2^{90},\qquad t=2^{-2^{44}}.
\]
For the unnormalized Choi matrix $Y$ we obtain a witness $\mathcal W$
with \mbox{$\Tr(\mathcal W Y)<-3$} and $\bra{x\otimes y}\mathcal W\ket{x\otimes y}\ge0$ for all $x,y$. This proves entanglement without a limiting argument. The size
of the pairing depends on the normalization and gives no uniform
noise tolerance for the channels.

\lead{Stability.}
A small perturbation can destroy a range obstruction simply by
making the Choi matrix invertible. Entanglement itself persists in
a neighborhood of every entangled state, including those detected
by the range criterion. For our pair the witness also gives a
quantitative estimate. Under independent replacement by the completely
depolarizing channel with probability $\epsilon$ at each step, the
composition remains entangled for $\epsilon\le t^4$. An explicit
separable decomposition applies for $\epsilon\ge4dt/(1+4dt)$
(Proposition~\ref{prop:noise}). With our choice of $t$, even this
upper bound is extremely small. The value of the certificate lies
in its exactness and its applicability when the range criterion
is inconclusive.

\lead{Bistochastic channels.}
To preserve the Schmidt number while making both channels unital, we
scale the original maps down and complete their row and column sums
using two disjoint auxiliary coordinate sets. Population leaving the
original coordinates in the first step cannot return in the second.
The resulting Choi matrix consists of a positive multiple of the
original one and additional diagonal product terms on the complement.
Compression recovers the original Schmidt number. This accounts for
the dimension increase from $d$ to $3d$ in Theorem~\ref{thm:intro-pair}.

\lead{The lower bound.}
For Theorem~\ref{thm:intro-growth} we choose random signs on
graphs of bounded degree. Polynomials counting nonbacktracking walks give a matrix that
is positive on all small principal submatrices simultaneously. After
subdivision the resulting pair satisfies \eqref{eq:intro-local} with
$r$ of order $n^{0.14737}$ and $m=O(n)$. The four lists require
$O(n\log n)$ coordinates, accounting for the logarithm in
\eqref{eq:intro-powers}.

\lead{The upper bound.} The same trace inequality gives a necessary condition. For
$r\ge2$, all Choi blocks outside $\operatorname{span}\{\ket{ii}\}$
already have Schmidt number at most two. If the composition has
Schmidt number greater than $r$, duality on the remaining block gives
a Hermitian witness positive on every set of at most $r$ coordinates.
The PPT inequalities and diagonal scaling then give a positive
semidefinite $G$ and a unit-diagonal witness $H$ with
$\Tr(H\Ucal(G))<0$. The identity
\[
 \Tr(H\Ucal(G))=2\Tr(HG)+\sum_{i\ne j}|G_{ij}|-\Tr G
\]
shows how negative $\Tr(HG)$ must be to overcome the total
off-diagonal weight. We use $|G_{ij}|$ as edge weights and retain the complex
phases in the walk on this graph. We estimate the pairing using local Gram representations as in the approach of
O'Donnell and Schramm \cite{OS21}. Weighted resolvent estimates exclude
such a pair once $r$ exceeds the upper scale in \eqref{eq:intro-powers}.

\subsection{Which extra diagonal symmetries force separability?}

The distinction between phases and signs admits a quantitative
formulation. Consider two sets $\mathcal G,\mathcal H$ of diagonal
unitaries. In addition to DOC covariance impose
$\Phi\circ\Ad_L=\Ad_L\circ\Phi$ for every $L\in\mathcal G$, and the
same condition on $\Psi$ for every $L\in\mathcal H$, where
$\Ad_L(X)=LXL^*$. Write $F_{\mathcal G,\mathcal H}(d)$ for the
resulting maximum. Partition the coordinates by
\[
 i\sim j \quad\Longleftrightarrow\quad
 L_{ii}^2=L_{jj}^2\quad\text{for all }L\in\mathcal G\cup\mathcal H.
\]
These are precisely the pairs on which none of the additional
symmetries distinguishes $E_{ij}$ from $E_{ji}$.

\begin{intromain}[Additional diagonal symmetries]\label{thm:intro-phases}
If $s$ is the size of the largest equivalence class, then
\[
 F_{\mathcal G,\mathcal H}(d)=F(s).
\]
\end{intromain}

For example, index a basis of $\C^{n^2}$ by $(a,b)$ with
$0\le a,b<n$. Impose on the first channel covariance under
conjugation by $L$ and on the second covariance under conjugation by
$K$, where
\[
 L\ket{a,b}=e^{\pi\mathrm i a/n}\ket{a,b},\qquad
 K\ket{a,b}=e^{\pi\mathrm i b/n}\ket{a,b}.
\]
Either symmetry alone leaves a largest class of size $n$, so that the
maximum Schmidt number is $F(n)$ and grows without bound. Together
they separate every pair of coordinates. The maximum drops to
$F(1)=1$ even though neither requirement by itself imposes covariance
under all diagonal unitaries for $n>1$.

The proof of Theorem~\ref{thm:intro-phases} separates the pairs of
indices in different classes into two-qubit PPT blocks. These
blocks can all be removed at once. The remaining entanglement is
confined to compositions of the two maps restricted to individual
classes.

\lead{Open questions.}
Can two PPT DOC channels on $M_4$ have a non-EB composition? In this dimension we prove that two real factors
always give an EB composition. If the two maps agree on diagonal
matrices, we prove separability through dimension five, including
every square in those dimensions. Is there any dimension in which the square of a PPT DOC
channel preserves entanglement? For independently chosen channels,
does $\lim_{d\to\infty}\log F(d)/\log d$ exist, and what is its value?

\subsection{Organization}

For a direct verification of Theorem~\ref{thm:intro-pair}, start with
the composition and normalization formulas in Section~\ref{bas:notation}.
The graph construction in Section~\ref{sec:track} explains the role of
the populations. Section~\ref{sec:time} specializes the construction
to a finite incidence structure and gives two proofs of entanglement.
The second proof, Proposition~\ref{prop:fixed-witness}, fixes all
parameters and produces a block-positive witness. The formulas for the
channels are collected in Section~\ref{sec:channels}. The orders and times
are given in Appendix~\ref{sec:list}. Section~\ref{sec:stability}
quantifies the effect of perturbing the resulting channels.

The proof of Theorem~\ref{thm:intro-growth} has two independent parts.
Sections~\ref{sec:growth} and~\ref{sec:long} construct the graphs and
signs for the lower bound. Sections~\ref{sec:matching}--\ref{sec:heat}
give the upper estimates. Section~\ref{sec:explicit} gives effective
dimensions for individual target Schmidt numbers and assembles the
bounds. Theorems~\ref{thm:intro-ranges} and~\ref{thm:intro-phases}
are proved in Section~\ref{sec:structure}. Appendices~\ref{sq:sec:common}
and~\ref{mx:sec:directed} contain the small-dimensional results.
Appendix~\ref{app:checks} separates the finite computations from the
analytic arguments.

\secx{DOC maps, Choi matrices and normalization}\label{bas:notation}
\paragraph{Conventions.}
We use the convention $J(\Phi)=\sum_{ij}\Phi(E_{ij})\otimes E_{ij}$ and
$|X\rangle=\sum_{ij}X_{ij}|ij\rangle$. A nonzero positive matrix
has Schmidt number at most $r$ if it is a sum of
$|X\rangle\langle X|$ with $\operatorname{rank}X\le r$.
This cone, including zero, is closed by compactness on the trace-one
slice. Local filters cannot increase Schmidt number, and invertible
ones preserve it. Schmidt number one means separability, or
entanglement breaking for the map.

DOC denotes covariance under conjugation by diagonal sign matrices.
Explicitly, $\Phi(OXO)=O\Phi(X)O$ for every $O=\Diag(\epsilon)$
with $\epsilon\in\{-1,1\}^d$. The fixed space is the diagonal
subspace. Each unordered pair $i,j$ with $i\ne j$ determines the
character $\epsilon_i\epsilon_j$ and the corresponding space
$\operatorname{span}\{E_{ij},E_{ji}\}$. These characters are distinct.
Equivariance on the matrix units gives the usual triple \cite{SN21}
\[
 \Phi_{A,B,C}(X)=\Diag(A\diag X)+\off(B)\odot X+\off(C)\odot X^{\mathsf T}.
\]
The diagonal of $A,B,C$ is common, $\diag$ extracts a diagonal,
$\Diag$ forms a diagonal matrix, $\off$ zeros the diagonal, and
$\odot$ is entrywise multiplication. Hermiticity preservation is
equivalent to $A$ real and $B,C$ Hermitian. Under this assumption
the Choi blocks are $B$ on
$|ii\rangle$ and
$\left(\begin{smallmatrix}A_{ij}&C_{ij}\\\bar C_{ij}&A_{ji}\end{smallmatrix}\right)$
on $|ij\rangle,|ji\rangle$ for $i<j$.
Transposing the input swaps the roles of $B,C$. Complete positivity
before and after this transposition (PPT) is equivalent to
\[
 A\ge0\ \text{entrywise},\quad B,C\succeq0,\quad
 A_{ij}A_{ji}\ge\max\{|B_{ij}|^2,|C_{ij}|^2\}.
\]
For inner $(A,B,C)$ and outer $(D,E,F)$ the composition has triple
$(P,U,V)$ with
\[
 P=DA,\quad U_{ij}=E_{ij}B_{ij}+F_{ij}\overline{C_{ij}},\quad
 V_{ij}=E_{ij}C_{ij}+F_{ij}\overline{B_{ij}}\qquad(i\ne j).
\]

The map is trace preserving exactly when $A$ has column sums one,
and unital exactly when $A$ has row sums one. Both properties
together are called bistochastic. We use $X^*$ for the adjoint,
$\bar X$ for entrywise conjugation and $X^{\mathsf T}$ for the
transpose. Inequalities between real arrays are entrywise, whereas
$\succeq$ denotes the positive semidefinite order. The term
\emph{correlation} means a positive semidefinite matrix with unit
diagonal. Parameters local to a section, especially weights assigned
to coordinates and paths, are defined where used.

\paragraph{Diagonal normalization.}
We can work with arbitrary PPT DOC maps. If $A,D$ have positive
diagonals, put $R_{jj}^{-2}=\sum_i D_{ij}$,
$Q_{jj}^{-2}=\sum_i P_{ij}$ for positive diagonal $R,Q$.
With $\Ad_L(X)=LXL^*$, replace the two maps by
\[
   \Ad_{R^{-1}}\circ\Phi\circ\Ad_Q,\qquad \Psi\circ\Ad_R .
\]
Both population matrices $R^{-2}AQ^2$ and $DR^2$ now have unit
column sums. This makes both maps trace preserving while preserving
PPT and DOC. For real triples it also preserves reality. Since the filters are real diagonal, they commute with transposition, so separate input and output transpose invariance is preserved as well. The composite Choi matrix is filtered by $I\otimes Q$.
For general $A,D$ add $\epsilon$ times complete dephasing to both
maps and take a limit, using closedness of the fixed Schmidt number
cones. Thus $F(d)$ bounds arbitrary PPT DOC products as well.

\paragraph{Schur completion.}
For a positive block matrix
$Y=\left(\begin{smallmatrix}G&E\\E^*&L\end{smallmatrix}\right)$,
any decomposition $G=\sum z_i z_i^*$ extends by adjoining
$E^*G^\dagger z_i$ to each vector, then decomposing
$L-E^*G^\dagger E\succeq0$ on the complementary coordinates.
Here $G^\dagger$ is the Moore--Penrose inverse and positivity gives
$GG^\dagger E=E$. If this restores a single output or input
coordinate of a bipartite matrix, each reshaped vector gains just
one row or column, increasing its rank by at most one. The residual
vectors are product vectors.

\begin{proposition}\label{prop:interlace}
For every $d\ge1$ one has $F(d)\le F(d+1)\le F(d)+1$.
\end{proposition}
\begin{proof}
Extend each channel by dephasing on extra basis vectors and set
all cross terms to zero. This adds only product terms to the Choi
matrix of the product. Local compression recovers the original
state, proving the first inequality and preservation of every
attained Schmidt number.

For the other inequality, compress the product on its output only,
dropping coordinate $d+1$. Every coherence involving that index
vanishes. Compressing each triple to the first $d$ indices gives
two PPT DOC maps. Their product has the same surviving coherences.
The only extra terms of the compressed Choi matrix are nonnegative
diagonal populations $D_{i,d+1}A_{d+1,j}$ for $i,j\le d$ and
$P_{i,d+1}$ for input $d+1$. These are separable. Thus the
compression has Schmidt number at most $F(d)$. Schur completion
gives the second inequality. Since $F(1)=1$ and the constructions
below make $F$ unbounded, it follows that $F(D_k)=k$ for every $k$.
\end{proof}

\subsection{Bistochastic channels}
\begin{proposition}\label{gr:bistoch}
For any pair of PPT DOC maps on $M_d$ with nonzero product Choi
matrix of Schmidt number $r$, there are two bistochastic PPT DOC
channels on $M_{3d}$ whose product again has Schmidt number $r$.
Real entries and separate input and output transpose invariances,
when present, are preserved.
\end{proposition}
\begin{proof}
Use three coordinate groups $0,1,2$ of size $d$. For a map with
DOC triple $(A,B,C)$ take $\lambda>0$ small enough that
$E=\lambda A$ has row and column sums at most one. On group $0$
and one auxiliary group use the population matrix
\[
 \begin{pmatrix}
 E & \Diag(\one-E\one)\\
 \Diag(\one-E^{\mathsf T}\one) & E^{\mathsf T}
 \end{pmatrix}.
\]
On the unused group use the identity population matrix, with zeros
between it and the other two groups. In the two coherence matrices
keep $\lambda \off(B)$ and $\lambda\off(C)$ on group $0$, set
all other off-diagonal entries to zero, and set both diagonals
equal to the new population diagonal. This is PPT DOC by the Choi
block conditions, and all row and column sums of the population
matrix equal one.

Use group $1$ for the inner map and group $2$ for the outer map.
An input supported on group $0$ can send mass to group $1$ at the
first step, but no mass from that group returns to group $0$ at
the second step. Thus the block of the product Choi matrix obtained
by projecting both systems to group $0$ is the original Choi matrix
times the product of the two positive scaling factors. Everything
outside that block consists of nonnegative diagonal entries. The
lower bound follows by local compression and the upper bound by
adjoining these product terms. The symmetry assertion follows
from the construction of the coherence blocks.
\end{proof}

\secx{Ranges and additional diagonal symmetries}\label{sec:structure}

We first explain why the simplest entanglement test for an
unrestricted composition cannot work here. We then identify the
indices at which extra symmetries allow entanglement to persist.

\subsection{The range criterion with one DOC factor}

Write $\Gamma$ for partial transpose on the first system.
The range criterion \cite{PH97} requires product vectors
$x_i\otimes y_i$ spanning $\operatorname{ran}Y$ for which
$\bar x_i\otimes y_i$ span $\operatorname{ran}Y^\Gamma$.

These simultaneous spanning conditions are equivalent to the
existence of $Z$ as in Theorem~\ref{thm:intro-ranges}. In one
direction sum the projectors onto the spanning vectors, and in the
other direction decompose $Z$ into pure product terms.

\begin{proof}[Proof of Theorem~\ref{thm:intro-ranges}]
It suffices to consider $Y=(\Theta\otimes\mathrm{id})(X)$ for PPT
$X=[X_{ij}]$ and PPT DOC $\Theta$. Indeed if the inner factor $\Phi$
is DOC, use
$J(\Psi\circ\Phi)=(\mathrm{id}\otimes(T\circ\Phi^*\circ T))J(\Psi)$
with Hilbert--Schmidt adjoint $\Phi^*$, and swap systems.
If $\Phi$ has triple $(A,B,C)$ then $T\circ\Phi^*\circ T$
has triple $(A^{\mathsf T},B,\bar C)$, so it is PPT DOC.
After swapping systems the two choices of partial transpose differ
by full transposition, which preserves equality of ranges for
Hermitian matrices by complex conjugation.

Write $\Theta=\Phi_{A,B,C}$ as in \cite{SN21,GPN}.
Then $Y_{ii}=\sum_j A_{ij}X_{jj}$ and
$Y_{ij}=B_{ij}X_{ij}+C_{ij}X_{ji}$ for $i\ne j$.
Here $A\ge0$ entrywise, $B,C\succeq0$ have the same diagonal as $A$
and $A_{ij}A_{ji}\ge\max(|B_{ij}|^2,|C_{ij}|^2)$, by the Choi blocks.
For $i<j$ form the two embedded matrices
\[
 \Omega_{ij}^B=
 \begin{pmatrix} A_{ij}X_{jj}&B_{ij}X_{ij}\\
 \overline{B_{ij}}X_{ji}&A_{ji}X_{ii}\end{pmatrix}_{ij},
 \qquad
 \Omega_{ij}^C=
 \begin{pmatrix} A_{ij}X_{jj}&C_{ij}X_{ji}\\
 \overline{C_{ij}}X_{ij}&A_{ji}X_{ii}\end{pmatrix}_{ij}.
\]
Both are PPT. Indeed, use the $(j,i)$ compression of $X^\Gamma$
for $\Omega^B$ and that of $X$ for $\Omega^C$, followed by
blockwise Schur multiplication by the scalar matrix with diagonal
$(A_{ij},A_{ji})$ and upper entry $B_{ij}$ or $C_{ij}$ respectively.
Each multiplier is positive semidefinite by the stated PPT
inequalities. The partial transpose uses its transpose and the
partially transposed compression, so it is positive as well. The two decompositions
\[
 Y=[B_{ij}X_{ij}]+\sum_{i<j}\Omega_{ij}^C
  =[C_{ij}X_{ji}]+\sum_{i<j}\Omega_{ij}^B
\]
have PPT summands, since blockwise Schur multiplication by a positive
scalar matrix preserves PPT. Put
$F=\bigoplus_i(A_{ii}X_{ii}-\sum_{j\ne i}A_{ij}X_{jj})$.
Then $Y=F+\sum_{i<j}(\Omega_{ij}^B+\Omega_{ij}^C)$. Each $\Omega$
has range contained in that of $Y$ by the two positive decompositions,
and so does $F$ by subtraction. Hence the range of $Y$ is the sum of
these ranges. The same argument holds after $\Gamma$, with $F^\Gamma=F$.

Replace $F$ by $|F|$, a separable matrix of the same range. On each
pair replace $\Omega^B+\Omega^C$ by $a\Omega^B+b\Omega^C$ with $a,b>0$
such that $a|B_{ij}|=b|C_{ij}|$ when both coefficients are nonzero.
This preserves the range sum for $Y$ and the range sum for $Y^\Gamma$, by positivity. If either coefficient vanishes, retain
only the corresponding block diagonal matrix. Its range contains
the other range both before and after $\Gamma$. Indeed a kernel
vector of a diagonal block, embedded in that coordinate, is killed
by each positive matrix having that diagonal block. For nonzero coefficients a diagonal unitary on the
first system makes the new off-diagonal block Hermitian, by matching
the two coefficients as complex conjugates. Explicitly, for off-diagonal
block $\alpha X_{ij}+\beta X_{ji}$ with $|\alpha|=|\beta|>0$ choose
a phase $\omega$ satisfying $\omega^2=\bar\alpha/\beta$ and conjugate
by $\Diag(\omega,1)$ on the pair. This unitary is used only
to check separability of the summand, leaving its original range intact.

Finally a positive matrix with two-by-two blocks
$\left(\begin{smallmatrix}P&R\\R&Q\end{smallmatrix}\right)$,
$R=R^*$, is separable. Add $\varepsilon I$ to $P$, whiten that block
by a local filter and denote the new blocks by $I,R',Q'$.
Diagonalizing $R'$ shows that the block matrix with entries
$I,R',R',(R')^2$ is separable. Indeed, each eigenpair $(\lambda,v)$ of $R'$ contributes
$(1,\lambda)^{\mathsf T}(1,\lambda)\otimes vv^*$ in an orthonormal
eigenbasis. The remainder $Q'-(R')^2$ is positive
by the Schur complement. Undo the filter and let $\varepsilon$ decrease
to zero, using closedness of the separable cone. Summing the replacements
gives the desired $Z$.
\end{proof}

\subsection{Additional diagonal symmetries}\label{sec:phases}

The essential observation behind Theorem~\ref{thm:intro-phases} is that
all pairs of coordinates separated by an extra phase can be treated
at once. For convenience write $\Phi=\Phi_{A,B,C}$ and $\Psi=\Phi_{D,E,F}$
and denote their composition by $\Phi_{P,U,V}$ as in
Section~\ref{bas:notation}. Let $S$ range over the equivalence classes
defined in the introduction. Let $\Phi_S$ denote the map obtained by
embedding a matrix on $S$ into $M_d$, applying $\Phi$, and compressing
the output to $S$. Define $\Psi_S$ similarly. These maps remain PPT and
DOC, although their traces may decrease.

\begin{proof}[Proof of Theorem~\ref{thm:intro-phases}]
For $i\not\sim j$ choose a diagonal unitary $L$ in $\mathcal G\cup\mathcal H$
with $L_{ii}^2\ne L_{jj}^2$. The two eigenvalues of $\Ad_L$ on
$\operatorname{span}\{E_{ij},E_{ji}\}$ are distinct. If $L\in\mathcal G$
then $C_{ij}=0$ and if $L\in\mathcal H$ then $F_{ij}=0$.
Consequently each of $U_{ij},V_{ij}$ is a single product of coefficients.
With $w_{ij}=D_{ij}A_{ji}$ the PPT inequalities for the factors and
for their composition give
\[
 \max\{|U_{ij}|^2,|V_{ij}|^2\}
 \le \min\{w_{ij}w_{ji},P_{ij}P_{ji}\}.
\]
For each such pair $i<j$ place the following matrix on
$\ket{ii},\ket{ij},\ket{ji},\ket{jj}$, extending it by zeros,
\[
 Z_{ij}=\begin{pmatrix}
 w_{ij}&0&0&U_{ij}\\
 0&P_{ij}&V_{ij}&0\\
 0&\bar V_{ij}&P_{ji}&0\\
 \bar U_{ij}&0&0&w_{ji}
 \end{pmatrix}.
\]
Both $Z_{ij}$ and its partial transpose are positive, so it is
separable by the two-qubit PPT criterion \cite{HHH96}. Since
$P_{ii}=\sum_j w_{ij}$, we have the exact decomposition
\begin{align*}
 J(\Psi\circ\Phi)&=
 \sum_{\substack{i<j\\i\not\sim j}}Z_{ij}+
 \sum_S J(\Psi_S\circ\Phi_S)\\
 &\quad+\sum_S\sum_{\substack{i,j\in S\\i\ne j}}\sum_{k\notin S}
 D_{ik}A_{kj}\proj{ij}.
\end{align*}
Indeed the coherence entries within each class are unchanged.
The last sum accounts for population that leaves a class and
returns at a different coordinate. The first sum already accounts
for the returns at the same coordinate.
By diagonal normalization and Proposition~\ref{prop:interlace},
each term in the middle sum has Schmidt number at most $F(s)$.
This gives the upper bound.

Conversely, on a largest class every unitary in either set restricts
to a scalar multiple of a diagonal sign matrix. Place a pair attaining
$F(s)$ there. Extend both channels by complete dephasing on the
complement, annihilating the cross terms. The extensions have the
required covariance and local compression recovers the original
product. This proves equality.
\end{proof}

In particular, a single additional unitary with pairwise distinct
squared phases on one of the two factors forces separability.
This endpoint recovers the corresponding case of
\cite[Corollary~6.4]{NP26}. The proof also explains how the conclusion
changes when the squared phases have multiplicities.

\subsection{Changing the symmetry of one factor}
The common basis is important in the definition of $F(d)$. The
following observation shows how an entangled example can also be
placed in the situation of Theorem~\ref{thm:intro-ranges} with
exactly one DOC factor in that basis.

\begin{proposition}\label{gr:one}
Suppose the product of two PPT DOC channels on $M_d$ has Schmidt
number $r>1$. There are two PPT channels on $M_d$ with the same
product Schmidt number and with exactly one factor DOC in the
specified basis. Either factor may be left unchanged.
\end{proposition}
\begin{proof}
Write the product as $\Psi\circ\Phi$. A DOC map takes each
diagonal input to a diagonal output, and each off-diagonal matrix
unit to a matrix with zero diagonal. The outer map $\Psi$ acts
nontrivially on some $E_{ij}$ with $i\ne j$, since otherwise it
would measure in the coordinate basis and prepare output states,
making the product EB. Take a unit vector $v$ such that
$v^*\Psi(E_{ij})v\ne0$, which exists by polarization. Choose a
unitary $L$ with $L^*e_1=v$. Then $\Ad_L\circ\Psi$ fails the
second condition above.
Alternatively, there exists a unit vector $u$ such that
$\Phi(uu^*)$ is nondiagonal. Otherwise $\Phi$ has diagonal range
by linearity and would be EB, since its Choi matrix would be a sum
of positive product matrices supported on the individual output
coordinates. For $L e_1=u$, the map $\Phi\circ\Ad_L$ fails the
first condition above. Either modification preserves PPT and acts
on the Choi matrix of the product by a local unitary, which preserves
Schmidt number.
\end{proof}

\secx{From local positivity to high Schmidt number}\label{sec:track}

We now prove the construction principle behind the two lower bounds.
For the rest of the paper write $U(B)$ for $\Ucal(B)$ in the
introduction. Thus, for a Hermitian matrix $B$,
\[
 U(B)_{ii}=\sum_j |B_{ji}|,\qquad U(B)_{ij}=2B_{ij}\quad(i\ne j).
\]
A track is an ordered set of vertices. We use a partition into
four tracks to impose upper triangular entry bounds on the matrices
in a putative low Schmidt number decomposition.

\begin{theorem}\label{thm:track}
Let $B\succeq0$ and $H$ be real symmetric $n\times n$ matrices, $n\ge2$.
Assume that $H$ has diagonal one, that all its principal submatrices
of size at most $M_H\times M_H$ are positive semidefinite, and that
$\Tr(H U(B))<0$. Write $m$ for the number of pairs $i<j$ with
$B_{ij}\ne0$ and put $h=\lceil\log_2 n\rceil$. For every integer
$r\ge1$ with $8r\le M_H$ there are two real PPT DOC channels
in a common basis, invariant under input and output transposition
separately, whose product has Schmidt number greater than $r$ in
dimension at most
\[
                 n+2m+3mh .
\]
In particular $D_{r+1}\le n+2m+3mh$.
\end{theorem}

\begin{proof}
We first specify a larger graph and then choose the populations.
\paragraph{Routing the edges.}
Let $G$ be the support graph of $B$. Orient each edge arbitrarily.
Use four ordered sets of vertices $P,A,B_0,C$, writing $P=B_1$
when convenient. The track $P$ contains one root of each original
vertex in a fixed order. Label the target vertices by $0,\ldots,n-1$
in this order. List the edges by source root, breaking ties arbitrarily.

Sort this list by target using $h$ successive stable binary sorts, from
least to most significant bit. At each stage place one new vertex per
edge on $A$ in the old order, one on $B_0$ or $P$ according to the bit
in the inherited order, and one on $C$ in the new order. List stages
on each track chronologically. On $P$, interleave the roots with
the first stage by placing each root immediately before the list of
its first-stage $B_1$ vertices, possibly empty. Concatenate these
groups in root order. Join the three
vertices for each edge in the order $A,B_i,C$. Join the $C$ vertex to
the $A$ vertex at the next stage and the source root to the first $A$
vertex. Finally, after all stages, append vertices on $A$ and $B_0$,
one per edge in final list order, and join
$C_{\rm last}, A_{\rm extra}, (B_0)_{\rm extra}, P_{\rm target}$
in this order along each edge's path. Only $A_{\rm extra}$ to
$(B_0)_{\rm extra}$ is weak. The remaining edges are strong.
This uses $d=n+(3h+2)m$ vertices.
Figure~\ref{fig:four-tracks} illustrates both stages for two edges on
four roots.

\begin{figure}[tbp]
\centering
\begingroup
\definecolor{trnavy}{RGB}{27,61,104}
\definecolor{trteal}{RGB}{0,105,96}
\definecolor{trred}{RGB}{165,65,28}
\definecolor{trrule}{RGB}{181,195,207}
\begin{tikzpicture}[
  x=1cm,y=1cm, font=\small,
  trvertex/.style={circle,minimum size=6.2mm,inner sep=.7pt,
                   line width=.75pt,fill=white},
  tre/.style={trvertex,draw=trnavy,text=trnavy},
  trf/.style={trvertex,draw=trteal,text=trteal},
  trpath/.style={line width=.95pt,line cap=round},
  trweak/.style={trpath,draw=trred,dash pattern=on 1.7pt off 1.45pt},
  trhead/.style={font=\sffamily\small\bfseries,text=black!80,inner sep=1pt},
  trnote/.style={font=\sffamily\footnotesize,text=black!75,inner sep=1pt}
]
\fill[trnavy!4] (1.65,.62) rectangle (5.58,-5.18);
\fill[trnavy!4] (9.88,.62) rectangle (12.57,-5.18);
\foreach \x/\name in {.60/Source,3.615/Low bit,7.73/High bit,11.225/Extra,13.61/Target}
  \node[trhead] at (\x,.29) {\name};
\draw[trrule,line width=.55pt] (-.18,-.08)--(14.39,-.08);
\draw[trpath,trnavy] (.60,-.70)--(3.615,-.70)--(4.89,-1.77)--(10.58,-1.77);
\draw[trpath,trteal,preaction={draw=white,line width=3.8pt}]
  (.60,-1.77)--(3.615,-1.77)--(4.89,-.70)--(10.58,-.70);
\foreach \y in {-.70,-1.77}
  \draw[trweak] (10.58,\y)--(11.87,\y);
\draw[trpath,trteal] (11.87,-.70)--(13.61,-.70);
\draw[trpath,trnavy] (11.87,-1.77)--(13.61,-1.77);
\foreach \x/\name in {.60/r_0,2.34/A,3.615/P}
  \node[tre] at (\x,-.70) {$\name$};
\foreach \x/\name in {.60/r_1,2.34/A,3.615/B_0}
  \node[trf] at (\x,-1.77) {$\name$};
\foreach \x/\name in {4.89/C,6.455/A,7.73/P,9.005/C,10.58/A,11.87/B_0}{
  \node[trf] at (\x,-.70) {$\name$};
  \node[tre] at (\x,-1.77) {$\name$};
}
\node[trf] at (13.61,-.70) {$r_2$};
\node[tre] at (13.61,-1.77) {$r_3$};
\node[above,inner sep=2.2pt,text=trnavy] at (1.45,-.70) {$e$};
\node[above,inner sep=2.2pt,text=trteal] at (1.45,-1.77) {$f$};
\draw[trrule,line width=.55pt] (-.18,-2.37)--(14.39,-2.37);
\foreach \x/\name in {.60/List,3.615/Stage 1,7.73/Stage 2,11.225/Extra,13.61/Size}
  \node[trnote] at (\x,-2.70) {\name};
\draw[trrule,line width=.35pt] (-.18,-2.99)--(14.39,-2.99);
\def\trE{\textcolor{trnavy}{e}}
\def\trF{\textcolor{trteal}{f}}
\def\trEmpty{\textcolor{black!55}{\varnothing}}
\foreach \y/\track/\first/\second/\extra/\total in {
 -3.30/{P=B_1}/{r_0,\trE,r_1,r_2,r_3}/{\trF,\trE}/\trEmpty/7,
 -3.83/A/{\trE,\trF}/{\trF,\trE}/{\trF,\trE}/6,
 -4.36/B_0/\trF/\trEmpty/{\trF,\trE}/3,
 -4.89/C/{\trF,\trE}/{\trF,\trE}/\trEmpty/4}{
 \node at (.60,\y) {$\track$};
 \node at (3.615,\y) {$\first$};
 \node at (7.73,\y) {$\second$};
 \node at (11.225,\y) {$\extra$};
 \node at (13.61,\y) {$\total$};
}
\draw[trrule,line width=.55pt] (-.18,-5.18)--(14.39,-5.18);
\end{tikzpicture}
\endgroup
\caption{Routing $e=(0,3)$ and $f=(1,2)$ on four tracks.
For binary targets $11$ and $10$, the low bit reverses the order and
the high bit preserves it. Solid edges are strong and dashed edges are
weak. Read each row from left to right. Each $r_i$ marks a root and each
$e$ or $f$ in the table marks a new vertex on that path.}
\label{fig:four-tracks}
\end{figure}

No edge has both endpoints on the same track. Between any two
tracks the two endpoint orders agree, except that ties or inversions
are allowed when all involved vertices are in one strong component.
Indeed the $A,B_i$ and $B_i,C$ edges of the sorts preserve order
by stability. On $P,A$, the initial root edges and the first-stage
$B_1,A$ edges are grouped in the same source order on both tracks,
and all edges within each group are strong and connected to that
source. Later stages follow these groups on both tracks.
The extra $A,B_0$ edges follow all other $A,B_0$ edges.
Connections on $C,A$ preserve the lists between stages.
Finally $B_0,P$ is used only for the target connections in sorted
order, with all edges at one target strong.

\paragraph{Lifting the matrices.}
The strong components are indexed by $V(G)$, each consisting of a
root, the outgoing paths through their extra $A$ vertices and the
extra $B_0$ vertices on incoming paths.
Let $\pi$ send each new vertex to its component index and set
$\widetilde H_{uv}=H_{\pi(u),\pi(v)}$. This matrix is still
$M_H$-locally positive since repetitions of coordinates preserve
positive semidefiniteness.

First replace $B$ by $B+\epsilon I$ for a sufficiently small
$\epsilon>0$. This preserves strict negativity and the support
graph, and we keep the notation $B$. Place each $B_{vv}$ at the
root of $v$ and each pair of entries $B_{vw},B_{wv}$ on the
corresponding weak edge. Set all other entries to zero, obtaining
a matrix $R$. With $L$ the Laplacian of the strong edges put
$\widetilde B=R+K L$. This is positive definite for sufficiently
large $K$. Indeed $R$ on the subspace of vectors constant on
each component has quadratic form $x^*Bx$ in the component
values $x$. This subspace is $\ker L$. On its orthogonal complement
$L$ is positive definite, so the Schur complement on $\ker L$
converges to the positive definite compression of $R$ as
$K\to\infty$. For each strong edge the contribution to the
diagonal sum of $U(\widetilde B)$ is $4K$, while the off-diagonal
pairing with $\widetilde H$ is $-4K$. Hence
\begin{equation}\label{eq:track-gap}
 \Tr\big(\widetilde H U(\widetilde B)\big)=\Tr(HU(B))<0.
\end{equation}

\paragraph{Ordered population constraints.}
Write $N[v]$ for the closed neighborhood of $v$ in the new graph.
For $0<t<1$ start with the all-ones matrix $W$. Whenever $u<v$
in one track with $\pi(u)\ne\pi(v)$ and $z\in N[v]$, prescribe
\[
                     W_{uz}=t,\qquad W_{zu}=t^{-1}.
\]
These prescriptions avoid the diagonal and the edges. In fact,
$z=v$ lies in the same track as $u$, and a neighbor $z$ of $v$
cannot also be a neighbor of $u$. Such a tie would force
$\pi(u)=\pi(v)$ by the order property.
No two prescriptions conflict. Within one track this is immediate.
Between two tracks a conflict would require edges $vz$ and $yu$
with $u<v$ and $z<y$. Such an inversion would again imply
$\pi(u)=\pi(v)$.

Use the following inner and outer DOC triples
\[
 \Phi=(|\widetilde B|,\widetilde B,\widetilde B),
 \qquad \Psi_t=(W,J_d,J_d),
\]
where the absolute value is entrywise and $J_d$ is all ones.
Both maps are PPT, since their coherence matrices are positive
semidefinite and opposite populations multiply to the squared
coherence entry. The product has population matrix
$P_t=W|\widetilde B|$ and principal Choi block $U(\widetilde B)$
on the $|ii\rangle$ coordinates because $W$ is one on the
support of $\widetilde B$. Put $c=\max_i U(\widetilde B)_{ii}$.
The support of column $v$ of $|\widetilde B|$ lies in $N[v]$.
It follows that
\[
 (P_t)_{uv}\le c/t\quad\text{for all }u,v,
 \qquad (P_t)_{uv}\le ct\quad\text{if }u<v\text{ on one track},\ \pi(u)\ne\pi(v).
\]

\paragraph{The triangular determinant bound.}
Suppose there are arbitrarily small positive $t$ for which the
product has Schmidt number at most $r$. Along a sequence $t\to0$
write its Choi matrix as a sum of at most $d^4$ rank-one terms
$|X_s(t)\rangle\langle X_s(t)|$ with
$\operatorname{rank} X_s(t)\le r$. This uses Carath\'eodory's
theorem after trace normalization, padding with zero terms if
needed. Every entry satisfies $|X_s(t)_{uv}|^2\le(P_t)_{uv}$.
In particular the diagonal vectors are bounded. Passing to a common
subsequence, let $z_s=\lim_{t\to0}\diag X_s(t)$. Then
$U(\widetilde B)=\sum_s z_s z_s^*$.

If some $z_s$ has $q=2r+1$ nonzero entries on one track with
distinct component indices, take
the corresponding principal submatrix in track order and set
its strictly upper triangular entries to zero, obtaining $Y_t$.
We have $\|Y_t\|\le q\sqrt{c/t}$. Its distance in operator norm
to a matrix of rank at most $r$ is at most $q\sqrt{ct}$, by
the bound on the entries removed. Thus all singular values
after the first $r$ are at most $q\sqrt{ct}$, and
\[
       |\det Y_t|\le(q\sqrt c)^q t^{(q-2r)/2}\longrightarrow0.
\]
But the determinant is the product of the chosen diagonal entries,
with nonzero limit. This contradiction bounds each track by
$2r$ active components. Consequently the support of each $z_s$ maps
under $\pi$ to at most $8r\le M_H$ indices. With
$(w_s)_i=\sum_{\pi(u)=i}(z_s)_u$ we have
$z_s^*\widetilde H z_s=w_s^*H w_s\ge0$, giving
$\Tr(\widetilde H U(\widetilde B))=\sum_s z_s^*\widetilde H z_s\ge0$,
contrary to \eqref{eq:track-gap}. Thus every sufficiently small
$t>0$ works. The diagonal normalization of the two maps preserves
the Schmidt number and the stated symmetries.
\end{proof}

\paragraph{A complex variant of the lifting step.}
The lifting and limit arguments work for Hermitian $B,H$ as well.
Place both conjugate entries on each weak edge in the corresponding
order and replace the inner triple by
$(|\widetilde B|,\widetilde B,\overline{\widetilde B})$.
The outer triple $(W,J_d,J_d)$ is unchanged. Here and below the
inner map is applied first. The composition still has principal
block $U(\widetilde B)$ and the other coherence is its conjugate.
The strong-edge cancellations and the Schur argument are unchanged.

\secx{An explicit counterexample in dimension 22,950}\label{sec:time}

\begin{theorem}\label{thm:time}
There exist two PPT DOC channels in a common basis with an
entangled composition in dimension $22\,950$. Consequently
$D_2\le22\,950$.
\end{theorem}

We use a complex matrix positive on certain sets of at most five coordinates. The key to using
such a small set is to put one side of an incidence graph on ordered
paths. Any product vector in a hypothetical separable decomposition
can have substantial diagonal coordinates over at most five vertices
of the original graph.

\paragraph{Guide to the construction.}
The input to the construction is an affine plane with phases on its
incidences. We first build a matrix $H$ that tests small sets of
points and lines. Subdivision of the incidences produces a positive
matrix $B$ whose associated matrix $U(B)$ pairs negatively with the
lift of $H$. The remaining task is to ensure that a hypothetical
separable decomposition uses only the small sets on which the test
is valid. We achieve this by ordering copies of the points and lines
on paths.

\begin{center}
\small
\begin{tabular}{@{}lrl@{}}
\toprule
Object & Number & Role in the construction\\
\midrule
Retained points & $160$ & Index the point paths\\
Lines & $182$ & Index the line paths\\
Incidences & $2\,240$ & One midpoint and one point port per incidence\\
Point ports & $2\,240$ & Copies of point coordinates\\
Midpoints & $2\,240$ & Each represents a point and a line\\
Line coordinates & $18\,470$ & Copies of line coordinates at integer times\\
\midrule
Local dimension & $22\,950$ & Sum of the last three coordinate counts\\
\bottomrule
\end{tabular}
\end{center}

Only the last three types of vertices are channel coordinates.
The orders in Appendix~\ref{sec:list} specify the two families of
paths. To avoid ambiguity, point and line \emph{ranks} start at zero,
whereas times on each line start at one. The coefficients and all
terminating decimals in the finite estimates are exact.

\subsection{A complex incidence matrix}
Put $q=13$, $N=q(q+1)=182$ and $\mathbb K=\mathbb F_q$.
Use $q^2$ points $(x,u)$, $q^2$ ordinary lines $(y,v)$ and $q$
vertical lines $V_x$. A point $(x,u)$ lies on $(y,v)$ if $u+v=xy$
and on exactly one vertical line, $V_x$. Each point lies on $14$
lines and each line contains $13$ points. Any pair on one side of
this bipartite graph has at most one common neighbor. In particular
there is no four-cycle.

Let $\chi$ be a nontrivial additive character of $\mathbb K$.
Form the Hermitian adjacency matrix $S$ with point-line entries
$\chi(x^2y)$ on ordinary incidences, $\chi(2xu)$ on vertical
incidences, zero on nonincidences and complex conjugates on reversal.
We claim $\|S\|\le\sqrt{26}$. Write the point-line block as
$[A\ C]$, separating ordinary and vertical lines.
On the Fourier mode $g(y)\chi(\omega v)$ the block $A$ acts by
\[
   \chi(-\omega u)\sum_{y\in\mathbb K}
       \chi\big((x^2+\omega x)y\big)g(y).
\]
In the corresponding point mode, $AA^*$ is thus the Gram matrix
of rows $y\mapsto\chi((x^2+\omega x)y)$ of squared norm $q$.
Distinct characters are orthogonal and each occurs at most twice.
The row at $x=-\omega/2$ is a singleton, by completing the square.
The column of $C$ at $V_x$ has squared norm $q$, is supported at
abscissa $x$ and belongs to the point mode $\omega=-2x$.
Consequently $CC^*$ adds exactly $q$ at the singleton row in
each mode. The sum $AA^*+CC^*$ is bounded above by $2q I$,
proving the claim.

\paragraph{An exact Gram identity.}
The same norm bound has a useful arithmetic check. For $P=(x,u)$
and $Q=(z,w)$ put $G_{PQ}=\chi((x+z)(u-w))$. If $x\ne z$, the
common ordinary line has slope $(u-w)/(x-z)$, giving precisely
$G_{PQ}$ in the Gram matrix of the rows. For $x=z$, $u\ne w$,
the vertical line gives the same formula. The diagonal of the
Gram matrix is $14$, so $AA^*+CC^*=13I+G$. In $(G^2)_{PQ}$ the
summand indexed by $(y,v)$ is
\[
 \chi\big(xu-zw+y(u-w)+(z-x)v\big).
\]
Summing over $y,v$ gives $G^2=169I$ by character orthogonality.
Thus the Gram matrix squares to $26$ times itself. This identity
concerns the full point set, before deleting any points.

Use $\rho=0.68$, $p=0.1132$ and $b=0.2522$. Put
\[
 H_{\rm full}=I-\rho S+
 \Diag(p\mathbf1_{169},b\mathbf1_{182})\off(S^2).
\]
The diagonal multiplier commutes with the block diagonal matrix
$\off(S^2)$. Keep $m=160$ points and all $N=182$ lines.
Let $H,S_0$ be the principal restrictions of $H_{\rm full},S$
respectively. In particular $H$ retains the distance-two entries
induced by removed points.
\begin{lemma}\label{lem:time-five}
Every principal submatrix of $H$ on at most five vertices, including
at most two points and at most three lines, is positive definite.
\end{lemma}
\begin{proof}
The induced incidence graph is a forest, so conjugation by a diagonal
unitary makes all its incidence weights in $S$ equal to one.
The cross entries of $H$ become $-\rho$ on incidences and zero
otherwise. A pair of points or lines with a common selected neighbor
has entry $p$ or $b$, respectively. Every other off-diagonal
same-side entry has modulus at most the corresponding constant,
since there is at most one common neighbor. Call these entries free.

\paragraph{Real corners.}
For the moment omit three types of order five. These have point
degrees $(1,1)$ with a common selected line, or $(1,2)$ with or
without a common selected line, in either point order. For all other
types check the real corners where each free entry is either its
positive bound or its negative. The minimum determinants for $10^4H$
under these rules are
\[
\begin{array}{c|rrrr}
 s & 2 & 3 & 4 & 5 \\ \hline
 \min\det &53760000&167073120000&625294954929216&9101612131274496
\end{array}
\]
For reproducibility, for each $j=0,1,2$ with $0\le s-j\le3$,
loop over binary matrices $E$ of size $j\times(s-j)$ with no
$2\times2$ all-ones submatrix, omitting the three indicated types. Use $-6800E$ as the upper cross block
and its transpose as the lower one. Put $10000$ on the diagonal.
For each strict upper entry of a diagonal block use $1132$ on points
or $2522$ on lines if the corresponding entry of $EE^{\mathsf T}$
or $E^{\mathsf T}E$ is positive. Otherwise use both signs of that
constant in turn, independently. Reflect across the diagonal and
evaluate the determinant by cofactor expansion. This takes $6,22,85,278$ determinants, respectively. Every principal
submatrix of a corner obeys the same rules, so all these real
corners are positive definite.

\paragraph{Reduction to the real corners.}
We first treat the types retained in the table.
With no points, use diagonal dominance. Otherwise take the Schur
complement of the point block, which is positive definite.
For one point the forced off-diagonals among its incident lines
become $b-\rho^2<0$. Every free line entry still has modulus at
most $b$. Replacing all free entries by $-b$ gives a lower bound
on quadratic forms evaluated on the coordinatewise moduli of the
test vector.

For two points write their block as
$\left(\begin{smallmatrix}1&a\\\overline a&1\end{smallmatrix}\right)$.
If there is no common selected line, each incident line has Schur
diagonal $1-\rho^2/(1-|a|^2)$ and two lines attached to the
same point have Schur entry $b-\rho^2/(1-|a|^2)<0$. A free entry
between lines attached to different points changes by
$\rho^2 a/(1-|a|^2)$ or its conjugate. All other free entries are
unchanged. Thus setting $a=-p$ and all free line entries to $-b$
simultaneously minimizes the diagonals and realizes negative
off-diagonals of maximum modulus. The same quadratic-form comparison
applies.

Finally, if there is a common selected line then $a=p$. Its Schur
entry to a line incident to exactly one point is
$b-\rho^2/(1+p)<0$. If the other selected lines are not attached
to different points, all remaining forced off-diagonals are negative
and all free ones are unchanged, as before. In the only remaining
case there are exactly two other lines, attached to different
points. Only their mutual entry is free. Eliminate the common line
by another Schur complement, whose pivot $1-2\rho^2/(1+p)$ is
positive. The resulting two-by-two matrix has fixed real diagonal
and its off-diagonal is a fixed real number plus a complex number
of modulus at most $b$. Its largest possible modulus is attained at
one of the real choices $\pm b$. This proves the reduction for those types.

\paragraph{Phase information.}
Write $G(P,Q)=(S^2)_{PQ}$ for distinct points $P=(x,u)$ and
$Q=(z,w)$. Their unique common line gives
\[
 G(P,Q)=\chi(xu-zw+zu-xw),
\]
including when $x=z$. Thus $G(P,Q)G(Q,R)G(R,P)$ is the character
of a signed doubled area. It differs from one for noncollinear
points, since $q=13$ is prime. For fixed $P,Q$, the phases for $R\ne Q$
on a line through $Q$ missing $P$ are distinct, since the area
is affine with nonzero slope there. These cyclic products are
unchanged by diagonal unitary conjugation. Likewise the product
of the three corresponding entries of $\off(S^2)$ around three
pairwise intersecting lines equals the phase for their triangle
of intersection points, up to conjugation, or one if concurrent.
This follows by grouping the six incidence factors by line.

Put $U=0.886$, $V=0.569$, $W=0.971$. We have
$\cos(2\pi/13)<U$, $\cos(4\pi/13)<V$, $\cos(\pi/13)<W$,
for example by using $\pi>3.14159$ and the degree-eight Taylor
upper bound for cosine. For the three omitted types use the
Schur complement of the point block, making the point entry
$p$ even in the disconnected case by a relative phase between
the components. Set
\[
 h=\frac{\rho^2}{1-p^2},\quad D=1-h,\quad s=ph,\quad t=h-b,
 \qquad A=1-\frac{2\rho^2}{1+p},\quad e=\frac{\rho^2}{1+p}-b.
\]
All these quantities are positive. It suffices to check the Schur
determinant, since all smaller orders have already been checked.

\begin{enumerate}
\item For degrees $(1,1)$ with a common selected line $X$, the
Schur diagonal is $(A,1,1)$. Each off-diagonal entry is zero
or $b$ times a thirteenth root of unity, using thirteenth roots
for the diagonal unitary. The real part of any such root is
at least $-W$. The determinant is therefore at least
\[
 A(1-b^2)-2b^2-2Wb^3.
\]

\item For degrees $(1,2)$ with a common line $X$, write $Y$ for
the other attached line and $Z$ for the isolated line.
The Schur diagonal is $(A,D,1)$ and the $XY$ entry is $-e$.
When both remaining entries are nonzero, their relative phase
is the triangle phase of $X,Y,Z$, up to conjugation, since the
original $XY$ entry was $b$. The lines are nonconcurrent because
$Z$ misses the selected point $X\cap Y$. This bounds the
determinant below by
\[
 AD-e^2-b^2(A+D+2eU).
\]

\item For degrees $(2,1)$ without a common line, denote the lines
through $P$ by $X,Y$ and the line through $Q$ by $Z$. The Schur
diagonal is $(D,D,D)$, the $XY$ entry is $-t$ and the $XZ,YZ$
entries are $s+b\zeta_1,s+b\zeta_2$. For $R=X\cap Z$ the
phase $\zeta_1$ equals $G(P,R)G(R,Q)G(Q,P)$ in the original
gauge, with value zero assigned if the lines are parallel.
The analogous description holds for $Y$. Thus the nonzero
phases are distinct nontrivial thirteenth roots.
We have
\[
  \Re(\zeta_1+\zeta_2)\le 2c_0,\qquad
  \Re(\zeta_1\overline{\zeta_2})\le k_0
\]
with $(c_0,k_0)=(U,V)$ if both phases are among
$\exp(\pm 2\pi i/13)$, and $((U+V)/2,U)$ otherwise.
The determinant is at least
\[
 D(D^2-t^2)-2D(s^2+b^2+2sb c_0)
             -2t(s^2+b^2k_0+2sb c_0).
\]
\end{enumerate}
All four lower bounds, counting both pairs in the last case,
exceed $0.00008$ by rational substitution.
\end{proof}

\subsection{Subdividing the incidences}
Write $d_i$ for the remaining degree of line $i$. There are
$E=14m=2240$ incidences. The sum of squared line degrees is
\[
 Z=\sum_i d_i^2=14m+m(m-1)=27680,
\]
since every two remaining points share a unique line.
Put $R=Z/m=173$ and
$\lambda_P=\sqrt{26R}$, $\lambda_L=\sqrt{26/R}$.
By the norm bound,
\[
 \Diag(\lambda_P\mathbf1_m,\lambda_L\mathbf1_N)+S_0\succeq0.
\]
Scale each line row and column by $d_i$. This gives a positive
semidefinite matrix with line diagonals $\lambda_Ld_i^2$ and
point-line entries $d_i(S_0)_{ai}$.

For each incidence $a\sim i$, write $\sigma=(S_0)_{ai}$ and
insert a midpoint $z=z_{ai}$. Put
\[
 c=\sqrt{(1+\rho)/2},\qquad w_*=4c-2.
\]
On the subdivided graph take the Hermitian matrix $B$ with
diagonals $\lambda_P+\sum_{i\sim a}d_i$ at point $a$,
$(\lambda_L+1)d_i^2$ at line $i$, and $d_i w_*^2$ at $z_{ai}$.
Its only off-diagonal entries are
\[
 B_{az}=-d_iw_*,\qquad B_{zi}=d_iw_*\sigma
\]
and their conjugates. Eliminating the midpoint diagonals recovers
the scaled matrix above, so $B\succeq0$.

Set $H'=L^*HL$ where $L$ keeps the coordinate vectors of the
original labels and
\[
 Le_z=(e_a-\bar\sigma e_i)/(2c).
\]
Then $H'$ has diagonal one, $H'_{az}=c$ and $H'_{zi}=-c\sigma$.
Since $m\lambda_P=Z\lambda_L$ and
$\sum_{(a,i):\,a\sim i}d_i=Z$, we have
\begin{align}
 \Tr(H'U(B))
 &= 2m\lambda_P+Z(2+w_*^2+4w_*-8cw_*)\notag\\
 &= 2m\big(\lambda_P-R(w_*^2/2-1)\big)<0.
 \label{eq:time-gap}
\end{align}
Indeed $w_*>1.66605$ and
$\lambda_P<67.08<R(1.66605^2/2-1)$.

\subsection{Placing the incidences along paths}
Use the point and line orders in Appendix~\ref{sec:list}, both
starting at zero. For each incidence $a\sim i$ the appendix specifies
a time $T_{ai}\in\{1,\ldots,L_i\}$. These times increase strictly
along each line in point order. Different incidences at one point
may have different times.

Replace each point by a path of $14$ ports, one per incidence in
order of line rank. Replace line $i$ by a path with one ordinary
coordinate at each integer time from $1$ through $L_i$.
All path edges are strong. For each $a\sim i$ retain the midpoint,
give it time $T_{ai}$ and join it by weak edges to its port and to
the ordinary coordinate on line $i$ at time $T_{ai}$, as in
Figure~\ref{fig:incidence}. The dimension is
\[
                    d=2E+\sum_i L_i=4480+18\,470=22\,950.
\]
Lift $H'$ by replication and $B$ by the strong Laplacian construction
from Theorem~\ref{thm:track}, adding a small positive diagonal
perturbation before lifting. The strong components are the point
paths, the line paths and singleton midpoints. Thus
$\widetilde B\succ0$, $\widetilde H$ has diagonal one and
$\Tr(\widetilde H U(\widetilde B))<0$.

Write $\mathcal P_a$ for the ports and midpoints of point $a$,
and $\mathcal L_i$ for the ordinary coordinates and midpoints of
line $i$. In particular a midpoint represents \emph{both} labels,
as required by the columns of $L$. Let $s(u)$ denote the time
of any line representative $u$, and let $N[v]$ be the closed
neighborhood of $v$ in the expanded graph.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 strong/.style={line width=.95pt,color=ink},
 weak/.style={densely dashed,line width=1pt,color=orange!70!black},
 place/.style={circle,draw=ink,fill=white,inner sep=2.6pt,line width=.8pt},
 active/.style={circle,draw=sea,fill=sea!12,inner sep=3pt,line width=.8pt}]
 \foreach \y in {0,2.65}{
   \draw[strong] (3.35,\y)--(12.05,\y);
   \foreach \x in {3.8,5.2,6.6,8,9.4,10.8,11.6}
     \node[place] at (\x,\y) {};
   \node at (3,\y) {$\cdots$};
   \node at (12.4,\y) {$\cdots$};
 }
 \node[anchor=east] at (2.72,2.65) {Point path $a$};
 \node[anchor=east] at (2.72,0) {Line path $i$};
 \draw[weak] (6.6,2.65)--(7.3,1.33)--(8,0);
 \node[active] at (6.6,2.65) {};
 \node[active] at (8,0) {};
 \node[draw=orange!65!black,fill=white,circle,inner sep=1.7pt] at (7.3,1.33) {$z$};
 \node[anchor=south] at (6.6,2.82) {Port of $(a,i)$};
 \node[anchor=north] at (8,-.16) {Time $T_{ai}$};
 \node[anchor=west] at (7.83,1.33) {Midpoint $z_{ai}$};
 \node[anchor=east,text=orange!65!black,font=\footnotesize] at (6.57,1.33) {Weak edges};
\end{tikzpicture}
\caption{The two representatives of an incidence are connected through
a single midpoint. Horizontal edges belong to the strong paths. The
point order along a line is recorded by the times $T_{ai}$, while the
ports on a point path are ordered by line rank.}
\label{fig:incidence}
\end{figure}

\subsection{Comparing representatives on different lines}
For $i<j$ we use nondecreasing integer functions
\[
 f_{ij}\colon\{0,\ldots,L_i+1\}\longrightarrow
                      \{-1,0,\ldots,L_j+1\}.
\]
The extra positions at the ends are auxiliary indices only.
For $x\in\mathcal L_i$ at time $s$ and $y\in\mathcal L_j$
at time $t$, prescribe two possible directions by
\begin{equation}\label{eq:time-order}
 x\to y\quad\Longleftrightarrow\quad t>f_{ij}(s)+1,\qquad
 y\to x\quad\Longleftrightarrow\quad t\le f_{ij}(s-1).
\end{equation}
The directions are mutually exclusive, and neither need hold.
Write $x\rightsquigarrow y$ if $y\to x$ does not hold.

\paragraph{Constructing the functions.}
Proceed by increasing $k-i$ for all pairs $i<k$. For the current
pair, start an array $c(s)=L_k+1$ on $0\le s\le L_i+1$.
Whenever the rules below supply an upper bound on an entry, replace
it by the minimum of its current value and this bound.
\begin{enumerate}
\item For $a\sim i$, $b\sim k$ with $a<b$, impose
$c(T_{ai}-1)\le T_{bk}-1$.
\item For each $i<j<k$ and each index $s$, put
$z=f_{ij}(\max\{0,s-1\})$. If $z=L_j+1$ skip this test.
Otherwise put $v=f_{jk}(\max\{0,z\})$. If $v=L_k+1$ skip
this test. In every other case impose $c(s)\le\max\{-1,v-1\}$.
\end{enumerate}
Finally set $f_{ik}(s)=\min_{s\le u\le L_i+1} c(u)$.
The only additional check required of the incidence times is
\begin{equation}\label{eq:time-check}
 f_{ik}(T_{ai})\ge T_{bk}-1
      \qquad(i<k,\ a\sim i,\ b\sim k,\ a>b).
\end{equation}
The arrays in Appendix~\ref{sec:list} pass this finite integer
check, which is included in the accompanying verifier.
By the first rule and \eqref{eq:time-check}, representatives on
different lines at the times of two incidences never have an
arrow from the later point's incidence to the earlier one's.

\begin{lemma}\label{lem:time-order}
For representatives $x,y,z'$ on lines of respective ranks $i<j<k$,
\[
      x\rightsquigarrow y,\quad y\rightsquigarrow z'
                 \quad\Longrightarrow\quad x\to z'.
\]
\end{lemma}
\begin{proof}
Let their times be $s,t,r$. The hypotheses say
$z=f_{ij}(s-1)<t$ and $f_{jk}(t-1)<r$.
Since $t\ge1$, we have $\max\{0,z\}\le t-1$. Monotonicity then
gives $v=f_{jk}(\max\{0,z\})<r$. Neither test in the second
rule is skipped. Therefore
$f_{ik}(s)+1\le\max\{0,v\}<r$, where the last inequality uses
$r\ge1$. This gives $x\to z'$.
\end{proof}

\paragraph{Two kinds of prescribed entries.}
We prescribe $w^0_{uz}=+1$ for all $z\in N[v]$ in either of the
following two cases.
\begin{enumerate}
 \item $u\in\mathcal P_a$, $v\in\mathcal P_b$ and $a<b$.
 \item $u,v$ represent different lines and $u\to v$.
\end{enumerate}
Extend by antisymmetry and set all remaining entries to zero.
These rules avoid the diagonal and all edges. Indeed the closed
neighborhoods of two different point sets are disjoint, since the
only additional vertices in such a neighborhood are ordinary line
coordinates at the corresponding incidence times. These times are
distinct on each line. The closed neighborhoods of different line
sets are also disjoint, since the only additional vertices are their
dedicated ports.

We verify that two rules never prescribe opposite directions.
For two point prescriptions this follows from the point order.
For two line prescriptions suppose the sources are on $i<j$ at
times $s,t$. Each target must be on the other source's line
within one step of that source. Thus for some $|s'-s|\le1$ and
$|t'-t|\le1$ the arrows would require
\[
  t'>f_{ij}(s)+1,\qquad t\le f_{ij}(s'-1)\le f_{ij}(s).
\]
This is impossible since $t'\le t+1$.

For a mixed conflict take the point prescription from
$u\in\mathcal P_a$ towards $v\in\mathcal P_b$, $a<b$.
A reverse prescription would require an arrow from a line
representative in $N[v]$ to one in $N[u]$. Every line
representative in the closed neighborhood of a port or a midpoint
has the line and time of that incidence. This would be an arrow
from the later point's incidence to the earlier one's, already
excluded.

\paragraph{A perturbation on ordered pairs.}
Set $f_u=i+1$ at every $u\in\mathcal L_i$ and also at each port
dedicated to an incidence with $i$. Thus every member of the
closed neighborhood of a line representative has the same number.
For the one-based numbers $1\le i,j\le N$ put
\[
 g(i,j)=\frac12\left[
   \mathbf1_{i>j}\left(1+\frac{i-j}{2N}\right)+\frac{ij}{4N^3}\right].
\]
This function is directed and $0<g<1$. Put $w_{uv}=1+\epsilon
g(f_u,f_v)$ for $w^0_{uv}=1$, where $\epsilon=1/100$. Extend
by antisymmetry for $w^0_{uv}=-1$ and set all remaining entries
to zero.
Define $p^0_{uv}=\min_{z\in N[v]}w^0_{uz}$ and
$p_{uv}=\min_{z\in N[v]}w_{uz}$. Thus $|p_{uv}-p^0_{uv}|\le\epsilon$.

\begin{lemma}\label{lem:time-potential}
Suppose a set of coordinates $T$ admits real numbers $r_u$ satisfying
\begin{equation}\label{eq:time-potential}
                  r_u-r_v\ge p_{uv}\qquad (u,v\in T,\ u\ne v).
\end{equation}
Then $T$ projects onto at most two points and at most three lines.
\end{lemma}
\begin{proof}
It suffices to rule out projection onto three points or onto four
lines. In either test keep one coordinate per tested label, counting
midpoints as point representatives for the first test and as line
representatives for the second. We first obtain integral potentials for $p^0$.
Every directed simple cycle has nonpositive $p$-sum. Its $p^0$-sum
is an integer at most $4\epsilon<1$, hence also nonpositive.
Let $h_u$ be the largest $p^0$-sum along a directed walk starting
at $u$, allowing the empty walk. These maxima exist since cycles
can be removed. Prepending an edge gives $h_u-h_v\ge p^0_{uv}$.
All $p^0_{uv}$ are at least $-1$, so the integers $h_u$ have
at most two levels.

\paragraph{The two level bounds.}
Point representatives of distinct points cannot have the same
level, since the first prescription forces $p^0$ equal to one
from the earlier point to the later one. Thus there are at
most two point labels.

Line representatives in the same level cannot have an arrow
between them, since an arrow forces $p^0=1$ in that direction.
Consequently three distinct lines in one level are impossible by
Lemma~\ref{lem:time-order} applied in increasing order of rank.

\paragraph{Excluding four lines.}
If there are four line coordinates, two lie in each integer level.
Write $u_1,u_2$ in the higher level and $v_1,v_2$ in the lower,
with line numbers $b_1<b_2$ and $c_1<c_2$ in the respective pairs.
In particular $u_i\rightsquigarrow v_j$ for all $i,j$, since an
arrow in the reverse direction would contradict the levels.
Set
\[
 R_{ij}=r_{u_i}-r_{v_j},\qquad A_{ij}=1+\epsilon g(b_i,c_j).
\]
We have $R_{ij}\le A_{ij}$ by the reverse inequality in
\eqref{eq:time-potential}. Indeed any negative value in that
minimum is exactly $-A_{ij}$, since each line coordinate has
constant line number throughout its closed neighborhood.
If $u_i\to v_j$ then $p^0_{u_i v_j}=1$, so the forward inequality
forces equality.

For a two-by-two matrix put $\Delta Z=Z_{11}+Z_{22}-Z_{12}-Z_{21}$.
We have $\Delta R=0$. The six possible orders of the four numbers,
denoting a $b_i$ by B and a $c_j$ by C, give the following table.
\[
\begin{array}{c|c|c}
 \text{order}&\operatorname{sgn}(\Delta A)&
 \text{entries necessarily equal to their upper bounds}\\ \hline
 \mathrm{BBCC}&+&11,22,12\\
 \mathrm{BCBC},\ \mathrm{BCCB},\ \mathrm{CBBC}&-&12,21\\
 \mathrm{CBCB},\ \mathrm{CCBB}&+&11,22
\end{array}
\]
The last column follows from Lemma~\ref{lem:time-order}. For
BBCC apply it to successive triples along
$u_1\rightsquigarrow u_2\rightsquigarrow v_1\rightsquigarrow v_2$
and then to $u_1,u_2,v_2$.
In the middle three cases there is an increasing triple
$u_1,v_1,v_2$ or $u_1,u_2,v_2$, giving $u_1\to v_2$.
If $v_1\rightsquigarrow u_2$, then in the first two of these
cases the increasing triple $u_1,v_1,u_2$ would give
$u_1\to u_2$, and in the third the triple $v_1,u_2,v_2$
would give $v_1\to v_2$. Thus $u_2\to v_1$.
For CBCB, $v_1\rightsquigarrow u_1$ would imply $v_1\to v_2$
via $u_1$, and $v_2\rightsquigarrow u_2$ would imply
$u_1\to u_2$ via $v_2$. Finally for CCBB either
$v_1\rightsquigarrow u_1$ or $v_2\rightsquigarrow u_2$ would
imply $v_1\to u_2$ via $u_1$ or $v_2$, respectively.
Each of these implications contradicts the levels.

For the signs, the term $ij/(4N^3)$ contributes a strictly positive
mixed difference below $1/(4N)$ before the factor $1/2$.
For BBCC and CCBB the other terms have zero mixed difference.
For BCBC only position $21$ contributes to the indicator part.
For BCCB and CBBC its mixed difference is respectively
$-(c_2-c_1)/(2N)$ and $-(b_2-b_1)/(2N)$. For CBCB it equals
$1+(b_1-c_2)/(2N)>0$. This proves the signs.
In the positive cases $\Delta R\ge\Delta A>0$. In the negative
cases $\Delta R\le\Delta A<0$. Both contradict $\Delta R=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:time}]
Use the complex variant following Theorem~\ref{thm:track}, with
inner triple $(|\widetilde B|,\widetilde B,\overline{\widetilde B})$
and outer triple $(W,J_d,J_d)$, where $W_{uv}=t^{w_{uv}}$
for $0<t<1$. Here $w$ is antisymmetric and vanishes on edges. This preserves the PPT
conditions and the product block $U(\widetilde B)$. The product
population obeys
\[
               (W|\widetilde B|)_{uv}\le c\,t^{p_{uv}},
 \qquad c=\max_v U(\widetilde B)_{vv}.
\]
If separability holds for arbitrarily small $t$, take the same
sequence and bounded number of pure terms as in the proof of
Theorem~\ref{thm:track}, now with rank one or zero. For any one
term write $X(t)=x(t)y(t)^{\mathsf T}$ and let
$z=\lim\diag X(t)$. On the support of $z$ the numbers
$r_u(t)=\log_t(|x_u(t)|/|y_u(t)|)$ are eventually defined and satisfy
\[
 t^{r_u(t)-r_v(t)}
   =\frac{|x_u(t)y_v(t)|^2}{|X(t)_{uu}X(t)_{vv}|}
   \le \frac{c\,t^{p_{uv}}}{|X(t)_{uu}X(t)_{vv}|}.
\]
Taking base-$t$ logarithms gives $r_u(t)-r_v(t)\ge p_{uv}-o(1)$.
By the reverse bounds all differences are bounded. Subtracting a
common value and passing to a subsequence yields
\eqref{eq:time-potential}. The empty support needs no argument.
By Lemma~\ref{lem:time-potential}, projecting the support through
the strong components and then through $L$ gives at most two points
and three lines. Lemma~\ref{lem:time-five} thus gives
$z^*\widetilde H z\ge0$. Summing over the
terms contradicts the strict negative pairing. The diagonal
normalization gives the required channels.
\end{proof}

\subsection{Explicit parameters and a separating witness}\label{sec:fixed-witness}

The following gives a second proof of the last step of
Theorem~\ref{thm:time}. All parameters are specified exactly,
so no limiting decomposition is needed.

\begin{proposition}\label{prop:fixed-witness}
Take $\chi(v)=\exp(2\pi\ii v/13)$ and the orders and incidence times
of Appendix~\ref{sec:list}. Use the preceding construction with
\[
 \eta=2^{-10},\qquad K=2^{90},\qquad t=2^{-2^{44}},
\]
where $\eta I$ is added to $B$ before lifting, and $K$ multiplies
the unweighted strong-edge Laplacian. Put each perturbed diagonal at
the first coordinate of its component. The unnormalized composite
Choi matrix $Y$ has a block-positive witness $\mathcal W$ satisfying
$\Tr(\mathcal W Y)<-3$. The diagonal normalization in
Section~\ref{bas:notation} gives two PPT DOC channels with an
entangled product.
\end{proposition}

\begin{proof}
\emph{Positivity of the lifted matrix.}
Let $E_0 e_u=e_{\pi(u)}$ collapse each strong component to its old
vertex. There are $n_0=160+182+2240=2582$ such vertices.
Write $R_0$ for the weak entries with the specified diagonals and
$\mathcal L$ for the strong Laplacian, so
$\widetilde B=R_0+K\mathcal L$ and
$\widetilde H=(LE_0)^*H(LE_0)$.
Absolute row sums bound $\|R_0\|$ by $2^{10}$. Indeed, the respective
bounds for ports, ordinary line coordinates and midpoints are
\[
 68+14\cdot13+1+14\cdot26,\qquad
 2\cdot13^2+1+13\cdot26,\qquad 13\cdot4+1+52.
\]
Here $d_i\le13$, $\lambda_L<1$ and $w_*<2$.
On the kernel of $\mathcal L$ the compression of $R_0$ is bounded
below by $\eta/d>2^{-25}$. In fact for a vector $E_0^*v$ its
quadratic form is $v^*(B+\eta I)v$, while
$\|E_0^*v\|^2\le d\|v\|^2$.
On the orthogonal complement $\mathcal L\succeq d^{-2}I$.
For a mean-zero vector on a path of $\ell$ vertices,
each entry is the mean of its differences from the other entries.
Cauchy--Schwarz along the path bounds its squared modulus by
$\ell$ times the sum of squared edge differences. Summation proves
the assertion, including singleton components.
The complementary block of $\widetilde B$ is therefore at least
$(K/d^2-2^{10})I\succ 2^{59}I$. The Schur correction has norm
at most $2^{20}/2^{59}<2^{-25}$, proving $\widetilde B\succ0$.

\emph{Quantitative pairing.}
The strong edges cancel in the pairing, since both endpoints
represent the same column of $LE_0$. By \eqref{eq:time-gap},
\begin{align*}
 \Tr(\widetilde H U(\widetilde B))
 &<320\big(67.08-173(1.66605^2/2-1)\big)+2582/1024\\
 &=-155206113/40000000.
\end{align*}
Write $U=U(\widetilde B)$, $P=W|\widetilde B|$ and $T_0=\Tr U$.
Since the maximum strong degree is two,
\[
 T_0\le d(4K+2^{10})<2^{108},\qquad
 P_{uv}\le U_{vv}\,t^{p_{uv}} .
\]
The second estimate uses the support of column $v$ and its
absolute sum. Each pair of columns of $LE_0$ uses at most two
points and two lines. By Lemma~\ref{lem:time-five} each two-coordinate
restriction of $\widetilde H$ is positive semidefinite. Its diagonal
is one, so $|\widetilde H_{uv}|\le1$ and $\|\widetilde H\|\le d$.

\emph{Allowing slack in the potentials.}
With $N=182$ put
\[
  Q_0=800N^3=4\,822\,854\,400,\qquad \theta=(5Q_0)^{-1}.
\]
The formula for $g$ and $\epsilon=1/100$ give
$p_{uv}\in Q_0^{-1}\mathbb Z$. Suppose a set admits differences
$r_u-r_v\ge p_{uv}-\theta$ for all its distinct ordered pairs.
On any subset of at most four coordinates each simple cycle has
$p$-sum at most $4\theta<1/Q_0$, hence at most zero.
Maximal walk sums starting at each vertex give exact potentials
on that subset. Empty walks are allowed, and deleting a cycle
never decreases a walk sum. Three point labels or four line labels
could each be witnessed on such a subset, contradicting
Lemma~\ref{lem:time-potential}. Thus the whole set projects to at
most two points and three lines. The form of $\widetilde H$ is
nonnegative on vectors supported there, by Lemma~\ref{lem:time-five}
applied after $LE_0$. We have used the cycle length bound only on
the small subsets.

\emph{The witness.}
Let $V_0e_u=|uu\rangle$ and $\alpha=2^{-112}$. Define
\begin{equation}\label{eq:fixed-witness}
 \mathcal W= V_0(\widetilde H+\alpha I)V_0^*
 +\frac{d^2}{\alpha}\sum_{u\ne v}
            t^{-p_{uv}+\theta}|uv\rangle\langle uv|.
\end{equation}
For a product vector $x\otimes y$ put $z_u=x_u y_u$ and
$r_u=\log_t(|x_u|/|y_u|)$ on the support of $z$.
For every distinct ordered pair in that support violating
$r_u-r_v\ge p_{uv}-\theta$, mark an endpoint with smaller
$|z|$, breaking ties arbitrarily. Since $0<t<1$, on such a pair
\[
  \min(|z_u|^2,|z_v|^2)\le |z_u z_v|
   =t^{-(r_u-r_v)}|x_u y_v|^2
   \le t^{-p_{uv}+\theta}|x_u y_v|^2 .
\]
Zero the marked entries to obtain $z'$. The unmarked support
satisfies the relaxed inequalities. Thus $(z')^*\widetilde H z'\ge0$
and, counting repeated marks only once on the left,
\[
 \|z-z'\|^2\le\sum_{u\ne v}t^{-p_{uv}+\theta}|x_u y_v|^2.
\]
It follows that
\[
 z^*\widetilde H z\ge-2d\|z\|\|z-z'\|
 \ge-\alpha\|z\|^2-(d^2/\alpha)\|z-z'\|^2 .
\]
This proves nonnegativity of \eqref{eq:fixed-witness} on all
product vectors, including those with $z=0$.

Finally $2^{44}>700\cdot5Q_0$, so $t^\theta<2^{-700}$. Summing
the population bound by columns gives
\[
 \Tr(\mathcal W Y)
 \le \Tr(\widetilde H U)+
        \big(\alpha+d^3t^\theta/\alpha\big)T_0
 <-155206113/40000000+1/8<-3 .
\]
The PPT conditions for the two triples were verified above.
\end{proof}

\subsection{The two channels and their witness}\label{sec:channels}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:intro-pair}]
We collect the formulas for the pair in Theorem~\ref{thm:time}.
Fix the parameters of Proposition~\ref{prop:fixed-witness} and let
$d=22\,950$. With $W_{uv}=t^{w_{uv}}$ and $J_d$ the all-ones matrix,
define the two maps by their triples
\[
 \Phi_0=(|\widetilde B|,\widetilde B,\overline{\widetilde B}),
 \qquad \Psi_0=(W,J_d,J_d).
\]
Set $b_v=\sum_x W_{xv}$, $s_i=\sum_v b_v|\widetilde B_{vi}|$,
$R=\Diag(b_v^{-1/2})$ and $Q=\Diag(s_i^{-1/2})$.
All $b_v$ and $s_i$ are positive. The required channels are
\begin{equation}\label{eq:channels}
 \Phi=\Ad_{R^{-1}}\circ\Phi_0\circ\Ad_Q,\qquad
 \Psi=\Psi_0\circ\Ad_R .
\end{equation}
Their population matrices have entries $b_v|\widetilde B_{vi}|/s_i$
and $W_{xv}/b_v$, respectively. Both have column sums one and the
filters preserve PPT and DOC. In the composition the two intermediate
filters cancel. Thus $J(\Psi\circ\Phi)=(I\otimes Q)Y(I\otimes Q)$.
For the witness in \eqref{eq:fixed-witness} put
\[
 \widehat{\mathcal W}=(I\otimes Q^{-1})\mathcal W(I\otimes Q^{-1}).
\]
This local congruence preserves block positivity. On the Choi
\emph{state} of the composition we obtain
\[
 \Tr(\widehat{\mathcal W}\,\omega_{\Psi\circ\Phi})
 =d^{-1}\Tr(\mathcal W Y)<-3/d .
\]
Finally, Proposition~\ref{gr:bistoch} applied
to this pair gives two bistochastic channels in dimension
$3\cdot22\,950=68\,850$ with the same product Schmidt number.
\end{proof}

\secx{Stability of the counterexamples}\label{sec:stability}

A strict separation from the separable cone is stable in a fixed
dimension. Its numerical size can depend strongly on the diagonal
normalization. We first give a general observation, then bound the
tolerance of the specific pair in Proposition~\ref{prop:fixed-witness}.
Write $\mathcal R(X)=\Tr(X)I_d/d$ for the completely depolarizing
channel. We use the diamond norm without a factor of $1/2$.

\begin{proposition}\label{prop:open}
Suppose $\Phi,\Psi$ are PPT DOC channels and
$\SN(J(\Psi\circ\Phi))>r$. There are channels arbitrarily close to
this pair with the same strict inequality and with both Choi matrices
positive definite before and after partial transpose. Such pairs
contain a nonempty relatively open subset of the affine space of
trace-preserving Hermiticity-preserving DOC maps taken in pairs.
\end{proposition}
\begin{proof}
The normalized Choi state has positive trace distance from the compact
set of states of Schmidt number at most $r$. The change in that state
in trace norm is bounded by
\[
 \|\Psi'\circ\Phi'-\Psi\circ\Phi\|_\diamond
 \le\|\Phi'-\Phi\|_\diamond+\|\Psi'-\Psi\|_\diamond
\]
for channels $\Phi',\Psi'$. This follows by inserting
$\Psi'\circ\Phi$ and using that each channel has diamond norm one.
Replacing both factors $\Lambda$ by $(1-\epsilon)\Lambda+\epsilon\mathcal R$
for sufficiently small $\epsilon>0$ preserves the inequality and
makes all four positivity constraints strict, since
$J(\mathcal R)=I_{d^2}/d$. These conditions persist on an open
neighborhood in the stated affine space.
\end{proof}

\subsection{A two-sided estimate for the explicit example}

Let $\Phi,\Psi$ be the channels in \eqref{eq:channels}. Set
$\Lambda_\epsilon=(1-\epsilon)\Lambda+\epsilon\mathcal R$
for $0\le\epsilon\le1$. The same parameter is used independently
at the two steps.

\begin{proposition}\label{prop:noise}
For $d=22\,950$ and $t=2^{-2^{44}}$ one has
\[
 \begin{array}{ll}
 \Psi_\epsilon\circ\Phi_\epsilon\ \text{is not EB}
       &\text{if }\epsilon\le t^4,\\[2pt]
 \Psi_\epsilon\circ\Phi_\epsilon\ \text{is EB}
       &\text{if }\epsilon\ge 4dt/(1+4dt).
 \end{array}
\]
The first conclusion also holds for arbitrary channel perturbations
of diamond norm at most $2t^4$ in each factor.
\end{proposition}

\begin{proof}
Write $B=\widetilde B$ in this proof only. Before normalization the
outer population is $W$ and the product population is $W|B|$. Put
\[
 b_v=\sum_x W_{xv},\qquad s_i=\sum_v b_v|B_{vi}|,\qquad
 Q=\Diag(s_i^{-1/2}).
\]
The normalized inner population has entries $b_v|B_{vi}|/s_i$.
In the normalized product the two coherences on a pair $i\ne j$ have
common modulus
\[
                     m_{ij}=\frac{2|B_{ij}|}{\sqrt{s_i s_j}}.
\]
These formulas follow directly from the filters of Section~\ref{bas:notation}.

\paragraph{Persistence of the witness.}
Put $a=101/100$. All population exponents have modulus at most $a$.
Using $T_0<2^{108}$, $\alpha=2^{-112}$ and $t^\theta<2^{-700}$
from Proposition~\ref{prop:fixed-witness}, we obtain
\[
 \sum_i s_i\le d\,2^{108} t^{-a}<2^{123}t^{-a},\qquad
 \|\mathcal W\|_\infty
 \le\max\{d+\alpha,d^2\alpha^{-1}t^{-a+\theta}\}
 <2^{-558}t^{-a}.
\]
The witness for the normalized channels is the congruence of
$\mathcal W$ by $I\otimes Q^{-1}$. For a change $\Delta$ of the
composite channel the corresponding change in its pairing is at most
\[
 \|\mathcal W\|_\infty
 \big\|(\Delta\otimes\id)(\proj{\xi})\big\|_1
 \le 2^{-435}t^{-2a}\|\Delta\|_\diamond,
 \qquad \ket{\xi}=\sum_i\sqrt{s_i}\ket{ii}.
\]
If each factor changes by at most $2t^4$, the last quantity is at
most $2^{-433}t^{4-2a}<3$. The pairing therefore stays negative.
The diamond distance between two channels is at most two, giving
the first assertion for depolarizing noise.

\paragraph{A separable decomposition after adding noise.}
Pinch the input of $\Psi\circ\Phi$ by putting each midpoint of a point
other than the last into a singleton and putting all remaining
coordinates in a single group. This removes precisely the coherences
incident to the isolated midpoints. It preserves the population and
PPT property. The remaining coherence graph is a forest. In fact,
the last point path connects to each of its incident line paths via
one midpoint, and every other point path is isolated from the lines.

For clarity, any PPT DOC matrix whose two coherences have equal
moduli and whose coherence graph is a forest is separable. To prove
this, remove a leaf $i$ with neighbor $j$ and common modulus $m>0$.
Let $p_i$ be the entry of its principal Choi block at $ii$, necessarily
positive. Take the two coherences of the edge, the entire populations
at $ij,ji$, and the return populations $p_i,m^2/p_i$ at $ii,jj$.
This two-qubit block is PPT by the original population inequalities,
hence separable \cite{HHH96}. On both coherence matrices the
remainder is the Schur complement at $i$, because $i$ has just one
neighbor and the moduli agree. The remaining pair inequalities stay
valid. Continuing until only diagonal terms remain proves the claim.

We now restore the removed coherences using diagonal entries supplied
by $\lambda\mathcal R\circ\Phi$, with $\lambda\ge4dt$.
Each removed edge $\{v,u\}$ belongs to a unique isolated midpoint $v$,
which has two incident edges. Put $b=|B_{vu}|$. The midpoint
construction gives $B_{vv}=d_iw_*^2+\eta\ge d_iw_*=b$.
The point order against the last point gives $b_v\ge t^{-1}$,
since the column of $W$ at $v$ contains an entry at least $t^{-1}$.

For each of the two edges reserve $1/(2d)$ in rows $v,u$ of column
$v$ of the depolarizing population. These reservations fit, even
in the repeated row $v$. The available population on this pair is
therefore at least the following rectangle, in output-by-input order,
\[
 \frac{\lambda b_v}{2d}
 \begin{pmatrix}
 B_{vv}/s_v&b/s_u\\ B_{vv}/s_v&b/s_u
 \end{pmatrix}.
\]
The geometric means of the diagonal and of the opposite off-diagonal
entries both equal
$\lambda b_v\sqrt{B_{vv}b/(s_v s_u)}/(2d)\ge m_{vu}$.
Together with the two removed coherences this is a separable
two-qubit block. The reservations use disjoint portions of the
noise, and any unused population is classical. Adding these blocks
to the pinched matrix proves that
$(\Psi+\lambda\mathcal R)\circ\Phi$ is EB. Taking
$\lambda=\epsilon/(1-\epsilon)$ yields the upper estimate for the
outer channel. Adding the inner noise gives a convex combination
with the replacement channel $\Psi_\epsilon\circ\mathcal R$, which
is EB. The case $\epsilon=1$ is immediate.
\end{proof}

The two probabilities in Proposition~\ref{prop:noise} are one-sided
bounds. The example is stable under sufficiently small perturbations
but very sensitive to the specified noise. In particular the unfiltered
value in Proposition~\ref{prop:fixed-witness} should not be interpreted
as a dimension-independent estimate of noise tolerance.

\secx{Lower bounds from signed graphs and subdivision}\label{sec:growth}

Set
\begin{equation}\label{eq:growth-constants}
 \varphi=\arccos(2\sqrt 2/3),\qquad
 \rho_\infty=\cos(\varphi/\sqrt 2),\qquad
 x_\infty=\frac{3\rho_\infty+\sqrt{9\rho_\infty^2-8}}4,
 \qquad \gamma_\infty=-\log_2 x_\infty .
\end{equation}
Thus $\gamma_\infty=0.1464193658\ldots$.

\begin{theorem}\label{thm:growth}
For each fixed $0<\beta<\gamma_\infty$ we have $F(d)>d^\beta$
for all sufficiently large $d$. The two channels may be taken real
and invariant under input and output transposition separately.
\end{theorem}

The main step is to separate two lengths in the walk construction. For a small set of coordinates we build a
subgraph using short paths. The witness uses longer paths. We estimate
the discrepancy on the selected coordinates by counting paths that
leave the subgraph. This gives the exponent $0.1455665291\ldots$
before subdivision. Replacing edges by paths then gives the small
further gain in Theorem~\ref{thm:growth}.

\subsection{Short path estimates in the pairing model}
We first construct a graph with controlled short paths.
\begin{lemma}\label{lem:sparse-cubic}
Let $a,b>0$ with $a+b<1$, and put
$M=\lfloor n^a\rfloor$, $L=\lfloor b\log_2 n\rfloor$.
For all sufficiently large even $n$ there is a simple graph $G$ on
$n$ vertices of maximum degree at most three, with
$|E(G)|=3n/2-o(n)$ and girth greater than $L+1$, satisfying the
following properties. The constants depend only on $a,b$.
\begin{enumerate}
\item Between any two distinct vertices there are $O(1)$ simple paths
of length at most $L$, counted over all such lengths.
\item For any set $T$ of at most $M$ vertices, the union of $T$ and
all simple paths of length at most $L$ joining vertices of $T$ has
$O(M L)$ vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
Give each of the $n$ vertices three labeled half-edges and pair all
$3n$ half-edges uniformly. At first this graph may have loops and
parallel edges. The probability of containing any $e=o(n)$ prescribed
disjoint pairs is
\[
 \prod_{j=1}^e(3n-2j+1)^{-1}
   \le (3n)^{-e}\exp\bigl(O(e^2/n)\bigr).
\]
For a cycle of length $k\le L+1$, there are at most $n^k6^k$
choices of cyclically listed vertices and ordered incoming and
outgoing half-edges at each vertex. This overcount also covers loops
and double edges as cycles of lengths one and two. Thus the expected
number of cycles of length at most $L+1$ is $O(2^L)=o(n)$.
With probability tending to one, deleting one edge from each such
cycle costs $o(n)$ edges.

We establish a second property before deleting edges.
Start with $s$ specified vertices, called seeds. An extension adds a
simple path of length one through $L$ between distinct vertices already
present. All of its edges and all of its internal vertices must be
new. We bound the probability of finding \emph{any} $s$ seeds
admitting $m$ successive extensions. Here we will take either
$s=M$, $m=\lceil C M\rceil$ for a fixed $C$, or $s=2$, $m$ a fixed
integer. In either case $mL^2=o(n)$.

After the extensions, let $t\le m(L-1)$ be the number of additional
vertices. There are $t+m$ edges in this subgraph, since each
extension adds one more edge than new vertices. Every additional
vertex has degree at least two, and at most $2m$ of them have degree
three by the degree sum. For a fixed $t$, there are at most
$n^s n^t/t!$ choices of vertices. The sets of half-edges used
at the seeds and the additional vertices can be chosen in at most
\[
 8^s 3^t\sum_{j=0}^{2m}\binom{t}{j}
 \le 8^s 3^t L^{2m}(1+1/L)^t
 \le 8^s 3^t L^{2m}\exp(m)
\]
ways. There are at most
\[
 (2(t+m)-1)!!\le 2^t t!\,[2(t+m)]^m
\]
pairings. Each occurs with probability at most $(3n)^{-t-m}\exp(o(m))$, uniformly in $t$.
As $2^t\le 2^{mL}$, the union bound over $t$ gives a failure
probability at most
\begin{equation}\label{eq:extension-prob}
 (mL+1)(8n)^s
       \left(\frac{C_0 m L^3 2^L}{n}\right)^m
\end{equation}
for an absolute constant $C_0$. For $s=M$, choose
$C>1/(1-a-b)$. Then the logarithm of \eqref{eq:extension-prob}
is at most $(1-C(1-a-b)+o(1))M\log n$, which tends to
$-\infty$. For $s=2$ choose any fixed $m>2/(1-b)$, and the same
bound tends to zero.

Fix a pairing satisfying both extension bounds and the cycle bound.
Delete the short cycles as above, keeping all vertices. Deletion
preserves the absence of the specified extension sequences.
From any seed set of size $M$, extend until no extension is possible.
The final graph has at most $M+\lceil CM\rceil L$ vertices and
contains every simple path of length at most $L$ between seeds.
Indeed, if any edge of such a path were missing, split the path
at all its vertices already present. The segment with that edge
would be an extension. Padding a smaller set of seeds proves the
second assertion.

For the first assertion start instead with two seeds $u,v$.
If there is no short path we are done. Otherwise the final graph
of the extension process is connected, contains every short
$u,v$ path, and has cycle rank (edges minus vertices plus one)
bounded by a constant. Indeed, each extension adds one to the
difference between the numbers of edges and vertices, and there
are fewer than $m$ extensions. In a connected graph of cycle rank
$k$ the number of simple paths between any fixed endpoints is at
most $2^k$. To see this, fix a spanning tree and record which of
the $k$ remaining edges a path uses. Two paths with the same
record have symmetric difference of even degree at every vertex
inside the tree, so this difference must be empty.
This proves the first assertion.
\end{proof}

\subsection{Counting paths outside a small subgraph}

Fix $0<a<1/5$ and $0<\varepsilon<1/10$. Throughout this subsection
$n$ tends to infinity through even integers. Put
\[
 w=\log_2 n,\qquad M=\lfloor n^a\rfloor,\qquad
 h=\lfloor(1-a-\varepsilon)w/2\rfloor,\qquad
 L=\lfloor(1-\varepsilon)w\rfloor,\qquad D=L-2h .
\]
In particular $D\le aw+2$ and $2D<L$ for large $n$.

\begin{lemma}\label{lem:growth-paths}
There exist simple graphs $G$ on $n$ vertices with maximum degree at
most three, $3n/2-o(n)$ edges and girth greater than $L+1$ satisfying
the following properties. Between any two vertices there are at most
$P_0=O(1)$ simple paths of length at most $L$. For each set $T$ of at
most $M$ vertices there is a subgraph $K$ containing $T$, with at most
$N=\lceil C M w\rceil$ vertices for a fixed constant $C$, such that
every simple path of length at most $2h$ between vertices of $K$
lies in $K$. For $2h<l\le L$, the number of simple paths of length
$l$ between vertices of $T$ that do not lie in $K$ is at most
\begin{equation}\label{eq:growth-out}
                       O(N w^4 2^{l-2h}).
\end{equation}
All constants may depend on $a,\varepsilon$.
\end{lemma}

\begin{proof}
Use the uniform pairing of three labeled half-edges at each vertex.
By the proof of Lemma~\ref{lem:sparse-cubic} above, with probability tending to
one we can delete $o(n)$ edges to achieve the girth and multiplicity
requirements and the stated closure property. More explicitly, the
two-seed estimate there uses length $L$. The $M$-seed estimate uses
length $2h$ and applies since $a+(1-a-\varepsilon)<1$.
The expected number of cycles of length at most $L+1$, including
loops and double edges, is $O(2^L)=o(n)$. Delete one edge per such
cycle. For $T$ padded to $M$ vertices, repeatedly add paths of length
at most $2h$ between distinct current vertices, with all edges and
interior vertices new. The $M$-seed estimate bounds the number of
additions by $O(M)$ uniformly, so a sufficiently large $C$ works.
At termination, splitting a path at every current vertex gives the
closure property.

\paragraph{Two uniform counting estimates.}
We first work in the original pairing, before any deletion.
Fix a set of at most $N$ roots. An endpoint of a length-$h$
nonbacktracking walk from the roots can be specified by one of at most
\[
                            Z=3N2^{h-1}
\]
codes. Each code specifies a root, its first half-edge and the
successive binary choices in a fixed ordering of the two half-edges
other than the arrival half-edge.

Consider the following two kinds of trees. Their designated vertices
are endpoints of such coded walks.
\begin{enumerate}
\item A path of length $1\le\delta\le D$ with its two ends designated.
\item A tree joining three distinct designated vertices by three paths
from a center, of total length at most $2D$, disjoint except at the
center. One of the paths may have length zero, so the center can be
one of the three designated vertices. We call this a tripod.
\end{enumerate}
In each family of trees considered below we require the trees to be
pairwise vertex-disjoint. Every tree must avoid the edges of every
walk coding a designated vertex anywhere in the family, including
walks for the other trees. The walks may overlap one another. We claim that simultaneously for all choices of roots
and $\delta$, with probability tending to one, every such family
contains at most $O(N2^\delta)$ paths of a given length $\delta$
and at most $O(N)$ tripods.

To prove the claim, first prescribe all codes for an ordered list
of $m$ trees of one type and expose only the corresponding walks.
Discard outcomes in which the designated vertices are not distinct.
The unexposed half-edges remain uniformly paired. For $m=O(N2^D)$
the number of exposed pairs and the total number $e$ of edges sought
are $O(mw)=o(\sqrt n)$, since $2a<1/2$. The conditional probability
of finding any prescribed $e$ new disjoint pairs is at most
$2(3n)^{-e}$, by the pairing product formula.

For a path with fixed ends the count of remaining vertices and
half-edges is at most $n^{\delta-1}6^{\delta-1}3^2$.
For a tripod with $j$ edges there are $j-2$ vertices other than the
three designated ones. Given its three arm lengths, a bound on the
number of choices is $n^{j-2}6^{j-2}6^3$, as there are at most six
ordered choices of half-edges at any vertex of positive degree.
There are $O(w^3)$ choices of arm lengths. Multiplying these counts
by the pairing probabilities, and dividing by $m!$ for the possible
orderings of the trees with their codes, bounds the probabilities of
existence of the respective families by
\begin{equation}\label{eq:growth-count}
 \frac{2}{m!}\left(\frac{2Z^2 2^\delta}{n}\right)^m,
 \qquad
 \frac{2}{m!}\left(\frac{C_1 w^3 Z^3 2^{2D}}{n^2}\right)^m
\end{equation}
for an absolute $C_1$. Counting ordered families with a choice of
codes gives at least $m!$ whenever an admissible family exists.

We have
\[
 \frac{Z^2}{nN}\le n^{-\varepsilon+o(1)},\qquad
 \frac{w^3 Z^3 2^{2D}}{n^2 N}
 \le n^{-1/2+5a/2-3\varepsilon/2+o(1)}.
\]
Both powers are negative. In \eqref{eq:growth-count} take
$m=\lceil C_2 N2^\delta\rceil$ for paths and $m=\lceil C_2 N\rceil$
for tripods. Using $m!\ge(m/\exp(1))^m$ and a sufficiently large
constant $C_2$, each bound is below $n^{-3N}$. There are at most
$(N+1)n^N$ choices of roots and $D$ lengths, proving the claim.
This count remains applicable after deleting edges. Each retained
walk can still be described by the code of the same walk in the
original pairing.

\paragraph{Using the estimates.}
Fix a graph with all these properties, choose $T,K$ as above, and
use the vertices of $K$ as roots. In the graph obtained by removing
the edges of $K$, the balls of radius $h$ about the roots are disjoint
trees. Indeed, an intersection would give a path of length at most
$2h$ outside $K$ between distinct roots, and a cycle in a ball would
give a cycle of length at most $2h+1$. Call the vertices at depth $h$
the leaves for this argument. Each leaf has a unique path of length
$h$ to its root in the tree.

An excursion is a simple path with distinct endpoints in $K$, all
edges outside $K$ and all internal vertices outside $K$. An excursion
of length $p\le L$ has $p>2h$. Its first and last $h$ steps are in
the respective trees. To pass between trees it must contain a segment
of positive length $\delta\le p-2h$ between leaves with all edges
outside the trees and all interior vertices outside the balls.
Call any such segment of length at most $D$ a connector. We identify
the two orientations of a connector.

Choose a maximal vertex-disjoint family of tripods of total length at
most $2D$ each, with designated vertices among the leaves and edges
outside the trees. Their union $B$ has $O(Nw)$ vertices by the
count just proved. The connectors disjoint from $B$ are pairwise
vertex-disjoint. Indeed if two distinct ones intersect, their union
is a tree since $2D<L$ and the girth is greater than $L+1$. Their
endpoints include at least three distinct leaves by uniqueness of
paths in this union. The minimal subtree joining three of them gives
a further tripod, a contradiction. Consequently at most $O(N2^\delta)$
connectors of length $\delta$ avoid $B$.

For a fixed vertex and a distance $u\ge h$, there are at most
$3\cdot 2^{u-h}$ possibilities for a simple path of length $u$ from
that vertex to a root outside the edges of $K$, with no internal
roots. Indeed, the first $u-h$ steps leave a unique possible final
segment, since the last $h$ steps must follow the tree of the root.
For each excursion pick a connector contained in it. If the connector
meets $B$, split the excursion at an intersection vertex. Each of
the two pieces has length at least $h$. Thus at most
$O(|B|w2^{p-2h})$ excursions of length $p$ are counted this way.
For a fixed connector of length $\delta$ avoiding $B$, splitting off
the connector gives at most $O(w2^{p-2h-\delta})$ choices of the two
remaining pieces. Summing over connectors and lengths gives
$O(Nw^2 2^{p-2h})$ excursions.

Finally, a path of length $l$ between vertices of $T$ that leaves $K$
contains such an excursion. A fixed excursion of length $p$ can be
extended at its ends in $O(w2^{l-p})$ ways by the degree bound.
Summing over $p$ proves \eqref{eq:growth-out}.
\end{proof}

\subsection{The walk witness at the longer cutoff}

Fix $0<\beta<\gamma_\infty$ and choose parameters
\[
 x_\infty<x<1,\qquad
 \beta<a<(1-\varepsilon)g,\qquad g=-\log_2 x,
 \qquad 0<\varepsilon<1/10 .
\]
This is possible by continuity, and $g<1/5$.
Let $G$ be as in Lemma~\ref{lem:growth-paths}. Choose a signed
adjacency matrix $S$ satisfying $S\succeq-2\sqrt 2 I$, by negating
the signing in \cite[Theorem 5.3]{MSS}, applied componentwise.
The universal covering trees have adjacency norm at most $2\sqrt2$
by orienting edges away from a root and using
$2|uv|\le |u|^2/\sqrt2+\sqrt2|v|^2$ on parent-child edges. For a subgraph
$K$ with inherited signs let $S_K$ be its signed adjacency matrix,
$D_K$ its diagonal degree matrix and $B_j(K)$ its signed matrix of
nonbacktracking walks of length $j$. Define
\[
 T_K(z)=\sum_{j=0}^L(-z)^j B_j(K),\qquad
 Q_K(z)=\frac{I+zS_K+z^2(D_K-I)}{1-z^2}.
\]
All walks in this sum are simple by the girth bound.

Consider any set $T$ of at most $M$ coordinates and its subgraph $K$
in Lemma~\ref{lem:growth-paths}. The nonbacktracking recurrence gives
\[
 \|Q_K(z)T_K(z)-I\|\le
 e_n:=\frac{7x^{L+1}P_0 N}{1-x^2}=o(1),\qquad 0\le z\le x .
\]
In detail, $B_0=I$, $B_1=S_K$, $B_2=S_K^2-D_K$, and
$B_j=S_K B_{j-1}-(D_K-I)B_{j-2}$ for $j\ge3$, by excluding an
initial reversal. Its two edge signs multiply to one and there
are $\deg(v)-1$ choices when a nonempty continuation is fixed.
Thus multiplication leaves only the terms of degrees $L+1,L+2$
after subtraction of the identity, and the absolute row sums of
$B_j(K)$ for $j\le L$ are at most $P_0 N$. Before applying the
recurrence at the cutoff the two residual coefficients have norms
at most $(3+2)P_0 N$ and $2P_0 N$, respectively. Here $N=O(n^a w)$ and
$x^{L+1}\le n^{-g(1-\varepsilon)}$. By continuity from $Q_K(0)=I$
and invertibility, $Q_K(z)$ stays positive definite. Conjugating the
product to the symmetric matrix $Q_K(z)^{1/2}T_K(z)Q_K(z)^{1/2}$
gives
\begin{equation}\label{eq:growth-sandwich}
 (1-e_n)Q_K(z)^{-1}\preceq T_K(z)\preceq(1+e_n)Q_K(z)^{-1}.
\end{equation}

We claim that on the selected coordinates
\begin{equation}\label{eq:growth-approx}
 \|T_G(z)[T,T]-T_K(z)[T,T]\|=o(1)
\end{equation}
uniformly for $0\le z\le x$. The terms up to $2h$ agree. For
$l>2h$, the squared Frobenius norm of the difference of the two
restricted walk matrices is at most $P_0$ times the number of
omitted oriented paths of length $l$. By \eqref{eq:growth-out},
the left side of \eqref{eq:growth-approx} is bounded by
\[
 O\left(\sqrt N\, w^2\sum_{l=2h+1}^{L} x^l 2^{(l-2h)/2}\right)
 =O\left(\sqrt N\, w^2 x^L 2^{(L-2h)/2}\right)
 =n^{a-g(1-\varepsilon)+o(1)}=o(1).
\]
We used $\sqrt 2 x>1$ and $L-2h\le aw+2$.

Set $y=1/(2x)$ and $\xi=y(1-x^2)/(x(1-y^2))$. Then
\[
 Q_K(y)-\xi Q_K(x)=\frac{y(x-y)}{1-y^2}(3I-D_K)\succeq0.
\]
Choose $0<\xi'<\xi$ so close to $\xi$ that
\[
 \rho=\frac{x-\xi' y}{1-\xi'}>\rho_\infty .
\]
At $\xi'=\xi$ the fraction equals $(2x+1/x)/3>\rho_\infty$
by \eqref{eq:growth-constants}, and this fraction is strictly below
one. By \eqref{eq:growth-sandwich},
\[
 T_K(x)-\xi' T_K(y)
  \succeq \big((1-e_n)\xi-(1+e_n)\xi'\big) Q_K(y)^{-1}
  \succeq c I
\]
for some fixed $c>0$ and all large $n$, since $\|Q_K(y)\|$ is
bounded by the degree bound. Equation~\eqref{eq:growth-approx}
therefore shows that
\begin{equation}\label{eq:growth-witness}
 H=\frac{T_G(x)-\xi' T_G(y)}{1-\xi'}
 \quad\text{satisfies}\quad H[T,T]\succeq0\qquad (|T|\le M).
\end{equation}
By girth, $H_{uu}=1$ and $H_{uv}=-\rho S_{uv}$ on the edges.

\subsection{Subdivision and the Schmidt number estimate}

Let $\theta=\arccos\rho$. Since $\theta<\varphi/\sqrt2$, fix an
integer $t\ge2$ so large that
\begin{equation}\label{eq:growth-angle}
              2\cos(\theta/t)>1+\cos(\varphi/t).
\end{equation}
Indeed the difference times $t^2$ tends to
$\varphi^2/2-\theta^2>0$. Replace each edge of $G$ by a path of
length $t$. Denote the resulting graph by $G'$ and its number of
vertices by $b=n+(t-1)m$, where $m=|E(G)|$.

Define a real symmetric matrix $B$ on $G'$ with diagonal
$3\cos(\varphi/t)$ at original vertices and $2\cos(\varphi/t)$
at inserted vertices. On a path replacing an edge $uv$ of sign
$s=S_{uv}$, put $-1$ on the first $t-1$ edges and $s$ on the last
edge, orienting each base edge arbitrarily. Other off-diagonal
entries vanish. We have $B\succeq0$. Indeed, writing
$\omega=\varphi/t$, the internal block of each path is tridiagonal
with diagonal $2\cos\omega$ and off-diagonal $-1$. Its leading
minors of orders $j=1,\dots,t-1$ equal
$\sin((j+1)\omega)/\sin\omega>0$ by the determinant recurrence.
The two endpoint diagonal entries of the inverse are
$\sin((t-1)\omega)/\sin\varphi$ and the corner entry is
$\sin\omega/\sin\varphi$, by cofactors. Eliminating the internal
blocks gives the Schur complement
\[
 3\cos\omega\,I-\frac{\sin((t-1)\omega)}{\sin\varphi}D_G
       +\frac{\sin\omega}{\sin\varphi} S
 \succeq \frac{\sin\omega}{\sin\varphi}(3\cos\varphi\,I+S)
 \succeq0.
\]

Lift $H$ to $H'=J^{\mathsf T}HJ$ by giving $J$ a column $e_u$
at each original vertex $u$, and at step $j=1,\ldots,t-1$ along
the path from $u$ to $v$ the column
\[
 \frac{\sin((t-j)\theta/t)e_u-s\sin(j\theta/t)e_v}{\sin\theta}.
\]
In the Gram matrix of $e_u,-s e_v$ for the form $H$ the diagonal
is one and the inner product is $\cos\theta$. The displayed formula
interpolates these unit vectors at angular intervals $\theta/t$.
It follows that $H'$ has diagonal one and
$H'_{ij}=-B_{ij}\cos(\theta/t)$ on each edge of $G'$.
Each column uses at most two original coordinates, so \eqref{eq:growth-witness}
implies that every principal submatrix of $H'$ of order at most
$\lfloor M/2\rfloor$ is positive semidefinite.

For this $B$ we have
\begin{align*}
 \Tr(H'U(B))
  &=\big(3n+2(t-1)m\big)\cos(\varphi/t)+2tm-4tm\cos(\theta/t)\\
  &=2tm\big(1+\cos(\varphi/t)-2\cos(\theta/t)\big)+o(n).
\end{align*}
By \eqref{eq:growth-angle} this is strictly negative for large $n$.
Apply Theorem~\ref{thm:track} with $r=\lfloor M/16\rfloor$,
so $8r\le\lfloor M/2\rfloor$. This gives Schmidt number greater
than $r$ in dimension $O(n\log n)$, since $t$ is fixed. For each
large $d$ take $n$ the largest even integer at most $c_0d/\log d$
for a sufficiently small fixed $c_0>0$. Extend by dephasing to $d$.
Since $a>\beta$, we have $r\ge d^\beta$ eventually. This proves
Theorem~\ref{thm:growth}.

If one omits subdivision, the angle condition becomes
$2\rho>1+2\sqrt2/3$. Thus the same proof with
$\rho_\infty$ in \eqref{eq:growth-constants} replaced by
$(3+2\sqrt2)/6$ gives every exponent below $0.1455665291\ldots$.

\secx{The lower exponent from random signs}\label{sec:long}

\begin{theorem}\label{thm:long}
Let $a=0.14737=14737/100000$. For all sufficiently large $d$ we have
\[
             F(d)\ge c(d/\log d)^a,\qquad
             D_k=O(k^{100000/14737}\log k).
\]
The construction uses real channels invariant under input and output
transposition separately.
\end{theorem}

We extend the walk polynomial slightly beyond $\log_2 n$.
For each test set we keep a subgraph containing paths that share too
many edges for a direct random sign estimate. An estimate on how
walks merge inside this subgraph allows an even longer cutoff there.

\subsection{The graph and the two walk cutoffs}
Write $w=\log_2 n$ for large even $n$ and set
\[
 b=0.1493,\quad g=0.146419,\quad x=2^{-g},\quad
 M=\lfloor n^a\rfloor,\quad
 L=\lfloor 1.0066 w\rfloor,\qquad J=\lfloor 1.0197 w\rfloor.
\]
Thus $g<\gamma_\infty$, $1.0066g>a$ and $1.0197g>b$.
For the first comparison, $\varphi=\arcsin(1/3)>0.3398369$
by the sine Taylor upper bound of degree nine. The degree-eight
cosine upper bound at $0.3398369/\sqrt2$ is less than
$(2x+1/x)/3$ using $x>0.90349028$. For this last bound use
the first ten terms of $2\operatorname{arctanh}(1/3)$ plus
$10^{-10}$ as an upper bound on $\log 2$, and the degree-seven
lower bound for $\exp(-g\log 2)$.
Take the graph of Lemma~\ref{lem:growth-paths} with exponent $a$
and $\varepsilon=0.000001$. Denote the cutoff and radius of that
lemma by $L_0$ and $h_0$. Thus $L_0=\lfloor0.999999w\rfloor$,
$2h_0=(1-a-0.000001)w+O(1)$, and the girth exceeds $L_0+1$.
We will also require the following property for
$h=\lfloor0.42534w\rfloor$.
For each set of $s\le n^b$ vertices, all paths of length at most
$2h$ between its vertices have union of size $O(sw)$.
Indeed the bound \eqref{eq:extension-prob} with $s$ roots and
$\lceil C s\rceil$ extensions at length $2h$ is at most $n^{-2s}$
for large $n$ and sufficiently large fixed $C$, since
$b+0.85068<1$. Summing over $s$ gives the property simultaneously,
by the same closure argument before deleting short cycles.
This high probability event can be imposed in the proof of the lemma.

In what follows all walks are nonbacktracking and are counted with
orientation. The multiplicity per ordered pair of endpoints for fixed
length $l$ is at most
\begin{equation}\label{eq:long-mult}
              O(2^{(l-L_0)_+}).
\end{equation}
Indeed, prescribe the first $(l-L_0)_+$ steps, then use the bounded
multiplicity up to $L_0$ and girth. We use $n^{o(1)}$ for factors
bounded by fixed powers of $w$ in the estimates below.

\paragraph{A bound for walks in small subgraphs.}
For any subgraph $K$ on at most $n^b$ vertices and any
$T\subseteq V(K)$ with $|T|\le n^c$, $c\in\{a,b\}$, we claim
\begin{equation}\label{eq:long-restrict}
      \|B_l(K)[T,T]\|\le n^{c+o(1)}
                  \qquad(L\le l\le J+1)
\end{equation}
for every signing. We bound the unsigned counts, which dominate
the signed ones entrywise in absolute value.

First fix $X\subseteq V(K)$. At a vertex $v$ and depth
$1\le s\le h$, count walks of length $s$ from $X$ entering $v$
through each of two distinct incident edges, obtaining counts
$r_1,r_2$. Then
\begin{equation}\label{eq:merge}
       \sum_{v,\ \text{pairs of incident edges}}\min(r_1,r_2)
                    \le |X| n^{o(1)}.
\end{equation}
All these prefixes are simple and for fixed $v$ their initial
vertices are distinct by girth. For a dyadic $R\ge1$ retain each
vertex of $X$ independently with probability $1/R$.
Whenever both counts are at least $R$, with probability at least
$(1-e^{-1})^2$ there is a retained start on both sides.
The prefixes meet only at $v$ by girth, so $v$ belongs to a path
of length $2s$ between retained vertices. The expected size of
the union of all such paths is $O(w|X|/R)$ by the property above.
There are at most three pairs per vertex. Summing the resulting bound
over dyadic classes proves \eqref{eq:merge}.

For nonempty $X,Y\subseteq T$ consider walks from $X$ to $Y$ of
length $l$. We describe their prefixes from $X$, and use the same
procedure from $Y$ in reverse. Count all prefixes without requiring a continuation to the other set.
A prefix entering a vertex after
$s$ steps has count $r$ equal to the number of prefixes entering
by its last edge. For a prescribed next edge the count after
extension is $r+r'$, where $r'$ is the count from the other
possible incoming edge, zero if absent. Call the extension a merge
when $r'\ge r/w$. The total number of prefixes extended by merges
at a fixed depth $s\le h$ is at most $|X|n^{o(1)}$ by
\eqref{eq:merge}, since $r\le w\min(r,r')$ at a merge.

Put $p=0.01971$ and $t=\lceil pw\rceil$.
Walks having a merge from the $X$ side at depth $t\le s<h$
number at most $|X||Y|n^{o(1)}$, since the remaining length is
below $L_0$. This also holds from the $Y$ side.
Discard these walks. For prefixes through depth $h$ that survive
the test from their own side, each last edge now has at most
$n^{p+o(1)}$ prefixes. Indeed the full count at depth $t$ is
$O(2^t)$ and it grows by factors less than $1+1/w$ along a
surviving prefix. The full count here includes prefixes that might
themselves have failed the test.

Continue separately from each side up to a common middle edge
(number $\lceil l/2\rceil$ from $X$), including that edge in both
prefixes. Each side uses at most $uw+O(1)$ additional steps, where
$u=1.0197/2-0.42534=0.08451$. We estimate the sum of squares
of the prefix counts by their last oriented edge.

On the $X$ side let $R_s(e)$ count prefixes of length $s$ ending
with oriented edge $e$ that survived through depth $h$ from their
own side. For $s>h$ count all subsequent continuations. Choose
$A=n^{p+o(1)}$ bounding each count at depth $h$. For $h\le s$
up to the middle edge the addition rule gives
$\max_e R_s(e)\le A2^{s-h}$. We also have
\[
 \sum_{v,\ \text{pairs entering }v}
     \min(R_s(e_1),R_s(e_2))\le A n^{b+o(1)}.
\]
At $s=h$ this follows directly. For $s>h$, each count is bounded
by $3A$ times the corresponding count at length $s-h$ with all
vertices of $K$ as initial vertices, by splitting at depth $h$.
Apply \eqref{eq:merge} to these fresh starts since $s-h\le h$.

Write $E_s=\sum_e R_s(e)^2$. Each incoming term contributes its
square to at most two outgoing squares. Each pair entering the same
vertex contributes a cross term to at most one outgoing square,
and its product is at most $A2^{s-h}$ times its minimum. Thus
\[
 E_h\le 3n^b A^2,\qquad
 E_{s+1}\le2E_s+2^{s-h} n^{b+2p+o(1)}.
\]
Iteration gives $E_s\le2^{s-h} n^{b+2p+o(1)}$. The same bound
holds from $Y$. Put $i=\lceil l/2\rceil$, $j=l+1-i$.
Each remaining walk determines a pair of prefixes traversing the
common edge in opposite directions, and that pair determines the walk.
Writing $\bar e$ for the reverse of $e$, their number is bounded by
\[
 \sum_e R_i^X(e)R_j^Y(\bar e)\le(E_i^X E_j^Y)^{1/2}
 \le 2^{(l+1-2h)/2} n^{b+2p+o(1)}.
\]
Thus the count is at most $n^{b+2p+u+o(1)}\le n^{2a-p+o(1)}$ since
$b+3p+u=0.29294<2a$.
Their count matrix on $X\times Y$ has Frobenius norm
at most $n^{a+o(1)}$ by \eqref{eq:long-mult}, whose bound is
$O(n^p)$ here. Including the discarded walks, the sum of counts
on $X\times Y$ is at most $n^{c+o(1)}\sqrt{|X||Y|}$.
This proves \eqref{eq:long-restrict} by integrating over level
sets of the absolute values of two unit vectors. Indeed for a
nonnegative unit vector $f$ on $T$,
$\int_0^1\sqrt{|\{f\ge z\}|}\,dz=O(1+\log n)$ by bounding the
integrand by $\min(\sqrt{|T|},1/z)$.

We will also use a second instance of this argument for a larger
subgraph but shorter walks. In addition to the earlier closure
property impose it for sets of at most $n^{b'}$ vertices with
$b'=0.164$ and radius $h'=\lfloor0.4179w\rfloor$. This is possible
because $0.164+2(0.4179)<1$. For every graph $K'$ on at most
$n^{b'}$ vertices inside $G$, every $X,Y\subseteq V(K')$ of size
at most $M$, and $0.997w<l\le L$, the number of walks inside
$K'$ between $X$ and $Y$ is bounded by
\begin{equation}\label{eq:rough-count}
 n^{o(1)}\big(|X||Y|+n^{0.2628}\big).
\end{equation}
Indeed replace $(b,h,p,u)$ in the preceding merge argument by
$(b',h',0.0067,0.0854)$. The remaining length after a merge at
depth at least $\lceil0.0067w\rceil$ is less than $L_0$, and the
number of steps on either side after $h'$ is at most
$(1.0066/2-0.4179)w+O(1)$. Thus the estimate just before taking
Frobenius norms gives the claimed bound since
$0.164+2(0.0067)+0.0854=0.2628$.

\subsection{Choosing the subgraph in two stages}
Fix $T$ of size at most $M$ and let $K_0$ be its subgraph from
Lemma~\ref{lem:growth-paths}. For each integer $0.997w<l\le L$
start with all oriented simple paths of length $l$ from $T$ to $T$
that do not lie in $K_0$. Given a threshold $R$, whenever some
edge occurs in at least one and at most $R$ paths remaining on
the list, assign all these paths to it and remove them from the
list. Repeat until no such edge exists. Every edge of the surviving
paths then lies in more than $R$ of them. In particular the
number of such edges is at most $l$ times the initial list size
divided by $R$.

First use $R_0=\lceil n^{0.138}\rceil$. By \eqref{eq:long-mult}
the initial number of paths is at most $n^{2a+0.006601+o(1)}$.
Let $K'$ be $K_0$ together with the surviving paths for all these
lengths. The preceding edge bound shows that $|V(K')|\le n^{b'}$
since $2a+0.006601-0.138=0.163341<0.164$.
The advantage is that \eqref{eq:rough-count} now applies to
the surviving paths.

For each length, run the procedure again on the survivors with
\[
 \delta_l=(1-l/w)_+,\qquad
 R_1(l)=\left\lceil n^{0.14545-\delta_l/2}\right\rceil .
\]
The second list starts with at most
$n^{2a-\delta_l+0.000001+o(1)}$ paths. For $l>L_0$ this follows
from \eqref{eq:rough-count} with $X=Y=T$, since $2a>0.2628$
and $\delta_l\le0.000001$. For $l\le L_0$ it follows from
\eqref{eq:growth-out} applied to $K_0$, since all these paths
were omitted by $K_0$. Let $K$ be $K_0$ together with the final
survivors over all lengths. Now $|V(K)|\le n^b$ because
\[
 2a-0.14545+0.000001-\delta_l/2\le0.149291<b.
\]
The graphs are fixed without using any signs. Each simple path
omitted by $K$ in the specified range has an assigned edge at one
of the two stages. Restrict each assignment to paths actually
omitted by $K$. Its bound per edge and length still holds.

\subsection{Cancellation outside the subgraph}
Give each edge of $G$ an independent uniform sign and use the
inherited signs on all subgraphs. We claim that with probability
tending to one, simultaneously for all $T$, and uniformly on
$0\le z\le x$,
\begin{equation}\label{eq:long-diff}
   \|T_{G,L}(z)[T,T]-T_{K,J}(z)[T,T]\|=o(1),
   \qquad T_{K,j}(z)=\sum_{i=0}^j(-z)^i B_i(K).
\end{equation}
For lengths beyond $L$ on $K$, the bound follows from
\eqref{eq:long-restrict} with $c=a$, since $1.0066 g>a$.
For $l\le0.997w$ the omitted counts are bounded by those for
$K_0$. The squared Frobenius estimate in the proof of
\eqref{eq:growth-approx} gives total norm at most
\[
        n^{a-g+0.000001/2-0.003(1/2-g)+o(1)}=o(1).
\]
In the remaining range, a walk that repeats a vertex contains a
closed segment of length greater than $L_0$. There are at most
$O(w^2 M n^{0.013202})$ such walks starting in $T$. Indeed the
parts before and after the segment have combined length at most
$0.006601w+O(1)$, and \eqref{eq:long-mult} bounds the choices of
the closed segment given its base vertex. Their count matrix has
Frobenius norm at most $n^{(a+0.019803)/2+o(1)}$, negligible after
multiplication by $x^l$.

It remains to estimate the signed sums on simple paths omitted
by $K$. Fix a length $l$ in the remaining range and one of the two assignment stages. Write $R$ for its threshold. Partition these
paths into at most $R$ lists with distinct assigned edges on each
list. Within one list make two paths adjacent if either uses the
assigned edge of the other. Every induced subgraph has at most $l$
times as many edges as vertices, by counting from each path the
assigned edges it uses. Hence $2l+1$ colors suffice by removing
a vertex of degree at most $2l$ repeatedly. Fix all partitions and colorings before
sampling the signs. Distinct classes can be dependent. Within each color class
the path signs are independent uniform signs, by conditioning on all
edges except their assigned edges. Simplicity ensures that each
such edge occurs once in its own path.

For fixed nonempty $X,Y\subseteq T$, intersect each class with the
paths from $X$ to $Y$. If a class has $q$ such paths, its signed sum
has absolute value at most $C\sqrt{q M w}$ except with probability
at most $2\exp(-C^2 M w/2)$ by the elementary random sign tail bound.
A union bound with a sufficiently large constant $C$ gives this
simultaneously for all $T,X,Y,l$ and classes, since their total
number is at most $\exp(O(M w))$. If $N_{XY}$ is the number
of paths from $X$ to $Y$ under consideration in the stage, the
absolute signed sum is therefore bounded by
\[
             n^{o(1)}\sqrt{R M N_{XY}}
\]
by Cauchy--Schwarz over the classes. We check that after multiplication
by $x^l$ this is $O(n^{-\zeta})\sqrt{|X||Y|}$ for some fixed
$\zeta>0$, allowing a deterministic estimate for small sets.

For the first stage use $N_{XY}\le n^{0.006601+o(1)}|X||Y|$
by \eqref{eq:long-mult}. At lengths $l\le w$ one may replace
$0.006601$ by $0.000001$. The needed inequalities are
\[
 (0.138+a+0.006601)/2<g,\qquad
 (0.138+a+0.000001)/2<0.997g.
\]
For the second stage all paths lie inside $K'$. If
$|X||Y|\ge n^{0.2628}$, use \eqref{eq:rough-count} to give
$N_{XY}\le n^{o(1)}|X||Y|$. We have
\[
 (0.14545+a-\delta_l/2)/2 < g(1-\delta_l)
\]
with a uniform gap, since $g<1/4$ and $(0.14545+a)/2=0.14641<g$.
If $|X||Y|<n^{0.2628}$ use the unsigned multiplicity bound instead.
The absolute sum divided by $\sqrt{|X||Y|}$ is at most
$n^{0.006601+0.2628/2+o(1)}$, with exponent below $0.997g$.
This proves the assertion. Integrating over level sets as before,
separating positive and negative parts, gives the operator norm
bound $O(n^{-\zeta}w^2)$ per length. This proves \eqref{eq:long-diff}.

\subsection{The global signing bound}
For any fixed $\epsilon>0$ these independent signs also satisfy
$S\succeq-(2\sqrt2+\epsilon)I$ with probability tending to one.
We include the short argument for this girth regime.
For $m=\lceil Cw\rceil$ and also the preceding length, with $C$
any fixed constant, we have
\[
                  \mathbb E\|B_m(G)\|_F^2\le n2^m n^{o(1)} .
\]
The expectation counts ordered pairs of walks with the same ends
and even combined edge multiplicities. Their union uses at most
$m$ edges. Split each walk into $O_C(1)$ segments of length at
most $\lfloor L_0/3\rfloor$. Each is simple and the intersection
of any two is empty or connected, since their union has fewer
edges than the girth. Hence the union of all segments has only
$O_C(1)$ vertices of degree three. Indeed these are endpoints of
segments or of pairwise intersections. To see this for a vertex
internal to all segments visiting it, two segments must use different
pairs of incident edges. They share exactly one incident edge there,
so this vertex ends their connected intersection. Each such vertex and each
endpoint is visited only $O_C(1)$ times.

Encode the two walks consecutively, restarting at the same initial
vertex. Mark every departure from a degree-three vertex or an
endpoint, recording its position and outgoing edge in a fixed local
ordering. This costs $m^{O_C(1)}$ possibilities. At every other
first visit there are at most two choices for the outgoing edge.
On an unmarked revisit the first traversal has revealed both
incident edges in the union, so nonbacktracking forces continuation.
The initial vertex and the marked departures together with one bit
per unmarked first visit therefore decode the ordered pair. There are at most $m+1$
vertices in the union, hence at most $n2^{m+1}m^{O_C(1)}$
encodings, proving the estimate.

Choose $z_0<1/\sqrt2$ so close to $1/\sqrt2$ that
$1/z_0+2z_0<2\sqrt2+\epsilon$. With high probability the two
walk matrices have norm at most $n2^{m/2}$ by Markov's inequality.
The recurrence gives
\[
 T_{G,m-1}(z)Q_G(z)-I
 =\frac{(-z)^{m-1}}{1-z^2}
 \big(zB_m(G)+z^2B_{m-1}(G)(D_G-I)\big).
\]
For $C$ sufficiently large this gives
$\|T_{G,m-1}(z)Q_G(z)-I\|=o(1)$ uniformly for $0\le z\le z_0$,
since $n(\sqrt2 z_0)^m=o(1)$. Thus $Q_G(z_0)\succ0$ by continuity.
The degree bound now gives the asserted lower bound on $S$.

\paragraph{Finishing the proof.}
Since $x>x_\infty$, first fix $y,\xi,\xi'$ as in the proof of
\eqref{eq:growth-witness}, with $\rho>\rho_\infty$. Choose
$\epsilon>0$ small enough that $\arccos\rho<\varphi'/\sqrt2$,
where $\varphi'=\arccos((2\sqrt2+\epsilon)/3)$. For each sufficiently
large $n$ choose signs satisfying both \eqref{eq:long-diff}
and $S\succeq-(2\sqrt2+\epsilon)I$. For $K$ as above,
\eqref{eq:long-restrict} with $c=b$ bounds the product error
$\|T_{K,J}(z)Q_K(z)-I\|$ by $n^{b-1.0197g+o(1)}=o(1)$
uniformly for $0\le z\le x$, by the recurrence. Thus the
sandwich \eqref{eq:growth-sandwich} holds for $T_{K,J}$ with
an $o(1)$ error. By \eqref{eq:long-diff} we obtain
\[
   H=\frac{T_{G,L}(x)-\xi'T_{G,L}(y)}{1-\xi'}
               \qquad\text{positive on all sets of size at most } M.
\]
Its diagonal is $1+o(1)$ and its edge entries are
$-\rho S_{ij}+o(1)$ uniformly, since only lengths beyond $L_0$
can add further terms there and \eqref{eq:long-mult} applies.
Normalize the diagonal to one by positive diagonal congruence.

Apply the subdivision construction of Section~\ref{sec:growth}
with $\varphi'$ in place of $\varphi$ and a sufficiently large
fixed $t$. In the interpolation on each edge use its own angle
$\arccos(-S_{ij}H_{ij})=\arccos\rho+o(1)$ for the normalized
matrix. The strict angular inequality and hence the strictly
negative trace persist by the uniform error. This gives Schmidt
number greater than $\lfloor M/16\rfloor$ in dimension $O(n\log n)$
by Theorem~\ref{thm:track}. Taking $n$ proportional to $d/\log d$
with a sufficiently small constant and extending by dephasing
proves Theorem~\ref{thm:long}. Indeed $d=\lceil C k^{1/a}\log k\rceil$
suffices for a large fixed $C$ since $\log d\sim(\log k)/a$.

\secx{A dimension bound from matchings}\label{sec:matching}

\begin{theorem}\label{thm:matching}
For every $d\ge2$ one has $F(d)\le\lfloor d/2\rfloor$.
Consequently $D_k\ge2k$ for every $k\ge2$.
\end{theorem}

\begin{lemma}\label{lem:match-axis}
Let $\Psi$ be PPT DOC and let $W$ be the isometry with columns
$u,e_j$, where $u$ is a unit vector orthogonal to $e_j$.
Then the map $X\mapsto\Psi(WXW^*)$ is entanglement breaking.
\end{lemma}
\begin{proof}
Group the input coordinates first and split the output as
$e_j^\perp\oplus\C e_j$. Covariance under the sign change at $j$
forces the Choi matrix to have the form
\[
 \begin{pmatrix}
   P&0&0&x\\
   0&t&y^*&0\\
   0&y&Q&0\\
   x^*&0&0&v
 \end{pmatrix},
 \qquad x,y\in e_j^\perp .
\]
Indeed the diagonal input blocks are fixed by this sign change and
the other blocks change sign. The matrix is positive semidefinite
and stays so when input transposition exchanges $x$ and $y$.

Let $L=\operatorname{span}\{x,y\}$. For each of $R=P,Q$, use the
decomposition $L\oplus(e_j^\perp\ominus L)$ and replace $R$ by
$(R_{11}-R_{12}R_{22}^{\dagger}R_{21})\oplus0$, where the dagger
denotes the Moore--Penrose inverse. Both positivity conditions
survive this Schur complement because the eliminated coordinates
have no coupling to $x$ or $y$. Each subtracted term is positive
and supported on a single input coordinate, hence separable.
The remaining PPT matrix has input dimension two and output
dimension at most three, so is separable by \cite{HHH96}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matching}]
Write the inner map as $\Phi=(A,B,C)$ and the outer map as $\Psi$.
We decompose $\Phi$ into Kraus operators using a distribution on
matchings of the $d$ coordinates. A matching is a set of disjoint
unordered pairs.

\paragraph{Choosing the matchings.}
For $i\ne j$ let $m_{ij}=|B_{ij}|/\sqrt{B_{ii}B_{jj}}$, taken as zero
when the denominator vanishes. Among probability distributions on
matchings $M$ subject to
\[
                  p_{ij}=\Pr(\{i,j\}\in M)\le m_{ij},
\]
maximize $\mathbb E|M|$. A maximizer exists by compactness, with
the empty matching giving feasibility. For each $M$ of positive
probability let $S$ be its unmatched vertices. If $i,j\in S$ are
distinct, then $p_{ij}=m_{ij}$. Otherwise moving a small positive
mass from $M$ to $M\cup\{\{i,j\}\}$ increases the objective.
In particular $\sum_{j\in S\setminus\{i\}}m_{ij}\le1$ for $i\in S$,
since the marginal probabilities at any vertex sum to at most one.

\paragraph{A decomposition for each matching.}
For this $M$, the matrix $B[S,S]$ is diagonally dominant after
normalizing its positive diagonal entries to one by congruence.
Zero diagonal entries have zero rows. The normalized matrix is a
sum of rank-one matrices supported on at most two coordinates.
Indeed, for each pair with entry $b\ne0$ take the positive block
$\left(\begin{smallmatrix}|b|&b\\\bar b&|b|\end{smallmatrix}\right)$
and fill the remaining nonnegative diagonal separately.
Undo the normalization and extend this decomposition by Schur
completion to
\[
                 B=\sum_z zz^*,\qquad
                 |\operatorname{supp}(z)\cap S|\le2 .
\]
The decomposition may depend on $M$. For $S=\varnothing$ any
decomposition works. Put
\[
 c_{ij}=\mathbb E_M\left[
     \mathbf 1_{\{i,j\}\in M}\sum_z |z_i z_j|\right].
\]
Cauchy--Schwarz in each separate decomposition gives
$c_{ij}\le p_{ij}\sqrt{B_{ii}B_{jj}}\le |B_{ij}|$.

\paragraph{Completing the Kraus operators.}
For each $M,z$ begin with $K=\Diag(z)$.
For $\{i,j\}\in M$ put $a=\sqrt{A_{ij}A_{ji}}$ and $s=|z_i z_j|$.
If $s=0$ leave this block unchanged. Otherwise $a>0$ by the cost
bound and PPT. Set
\[
       |K_{ij}|^2=s A_{ij}/a,\qquad K_{ji}=z_i z_j/K_{ij}.
\]
The block has rank one and $|K_{ji}|^2=s A_{ji}/a$.
Choose the phase of $K_{ij}$ so that
$\mathbb E[K_{ij}\overline{K_{ji}}]=s C_{ij}/a$.
This is possible using two phases since the product runs around
the circle of radius $s$ and $|C_{ij}|\le a$.

Average the Kraus map of $K$ over conjugating $K$ by diagonal
sign matrices. Its DOC parameters have population $|K_{ij}|^2$,
first coherence $zz^*$, and second coherence
$K_{ij}\overline{K_{ji}}$ entrywise, since each index must occur
an even number of times to survive the average.
Sum over $z$ and average over the phases and $M$.
The first coherence is exactly $B$. Each remaining Choi block is
\[
 \left(1-\frac{c_{ij}}{\sqrt{A_{ij}A_{ji}}}\right)
 \begin{pmatrix} A_{ij}&C_{ij}\\ \overline{C_{ij}}&A_{ji}\end{pmatrix}
 \succeq0 ,
\]
where a zero denominator gives ratio zero. Such blocks give Kraus
operators with range inside a coordinate pair, so their compositions
with $\Psi$ are entanglement breaking by Lemma~\ref{lem:match-axis}.

\paragraph{Counting dimensions.}
Each constructed $K$, including its sign conjugates, has range
inside a subspace with one direction per matched pair and at most
two unmatched coordinate directions. Enlarge this subspace if
needed to have one unit vector per pair and exactly
$\min(2,|S|)$ unmatched axes. These directions are orthonormal.
Writing $K=WR$ for an isometry $W$ onto the subspace, it suffices
to bound the Schmidt number of $X\mapsto\Psi(WXW^*)$, since
precomposition by $X\mapsto RXR^*$ acts by a local filter.

If $S$ is empty, the input dimension is $|M|=d/2$.
Otherwise the enlarged subspace has dimension
$q=|M|+\min(2,|S|)\ge2$ and contains a coordinate axis.
Compression to this axis and one other basis vector is entanglement
breaking by Lemma~\ref{lem:match-axis}. Restoring the other $q-2$
input coordinates raises the Schmidt number by at most $q-2$ by
Schur completion. Thus the bound is
\[
             q-1=|M|+\min(2,|S|)-1\le \lfloor d/2\rfloor
\]
because $2|M|+|S|=d$. Summing the Kraus contributions proves the
theorem.
\end{proof}

\secx{Local positivity and necessary dimensions}\label{sec:necessary}

For $d\ge2$ let $L_d$ be the largest integer $L$ satisfying
\[
 \begin{cases}
 L(L-1)\le d(d-1)/2, & d<10,\\
 L(L-1)(L-2)\le d(d-1)(d-4)/2,& d\ge10.
 \end{cases}
\]
Set $r_d=2+d-L_d$.

\begin{theorem}\label{thm:necessary}
For any two PPT DOC maps in a common basis on $M_d(\C)$, the
Schmidt number of their nonzero composite Choi matrix is at most
$r_d$. In particular,
\[
 F(d)\le\min\{d,r_d\},\qquad
 F(d)\ge k\ \Longrightarrow\ d\ge 2+\frac{k-4}{1-2^{-1/3}} .
\]
\end{theorem}

The proof uses only one of the two coherence matrices of the product.
A Hermitian matrix $W$ is called $r$-locally positive if all its
principal submatrices of order at most $r$ are positive semidefinite.
For $G\succeq0$ and $W$ of the same order put
\[
 \Delta(G)=\sum_{i\ne j}|G_{ij}|-\Tr G,\qquad
 e(G,W)=-\Tr(GW).
\]
If $W$ is $2$-locally positive with diagonal one, then $|W_{ij}|\le1$
and $e(G,W)\le\Delta(G)$.

\begin{lemma}\label{lem:drop}
Let $3\le r\le n$ and $0<c<1$. Suppose $W$ of order $n$ is
$r$-locally positive with diagonal one, and some $G\succeq0$ satisfies
$e(G,W)>c\Delta(G)$. Then in order $n-1$ there exist
$G'\succeq0$ and an $(r-1)$-locally positive $W'$ with diagonal one
such that
\[
             e(G',W')>\frac{cn}{n-2}\Delta(G') .
\]
\end{lemma}
\begin{proof}
First replace $G$ by a diagonal congruence so that
\[
 s_j=\sum_{l\ne j}|G_{jl}|,\qquad t_j=G_{jj},\qquad
 b_j=s_j-t_j\ge0\qquad(1\le j\le n).
\]
Indeed, minimize $c\Delta(G_x)-e(G_x,W)$ with
$G_x=\Diag(x)G\Diag(x)$ over real $x\ge0$ of Euclidean norm one.
The minimum is negative by taking a constant vector. Write $G$ for
the resulting matrix and $\lambda<0$ for the minimum. At every
coordinate with $x_j>0$, stationarity on the positive support of $x$
and homogeneity of degree two give
\[
      c b_j+\operatorname{Re}(GW)_{jj}=\lambda x_j^2<0 .
\]
But $-\operatorname{Re}(GW)_{jj}\le b_j$ by $|W_{jl}|\le1$.
Thus $b_j>0$ there. At a zero coordinate the corresponding row of
$G$ is zero. We still have $e(G,W)>c\Delta(G)$ and
$\Delta(G)=\sum_j b_j>0$.

For each candidate pivot $i$ let $w=W[:,i]$ denote column $i$, set
$Z=W-ww^*$, and write $u_j=\sqrt{Z_{jj}}=\sqrt{1-|W_{ji}|^2}$.
The $i$th row of $Z$ is zero. Schur complementation at $i$ shows
that $Z$ on the remaining coordinates is $(r-1)$-locally positive.
Normalize its positive diagonal entries to one by diagonal congruence.
Each zero diagonal entry has a zero row by two-coordinate positivity,
so we may replace the corresponding zero block by an identity.
After deleting $i$ call the result $W'_i$. Let $G'_i$ be
$\Diag(u)G\Diag(u)$ with the same index deleted. Then
\[
 e(G'_i,W'_i)=-\Tr(GZ)=e(G,W)+w^*Gw\ge e(G,W).
\]
The loss in $\Delta$ has the exact expression
\[
 B_i=\Delta(G)-\Delta(G'_i)
    =\sum_j b_j|W_{ji}|^2
        +\sum_{j<l}|G_{jl}|(u_j-u_l)^2 .
\]
This follows by expanding $2(1-u_ju_l)=(1-u_j^2)+(1-u_l^2)
+(u_j-u_l)^2$. As $u_i=0$, retaining just the edges at $i$ in the
second sum gives
\[
 \sum_i B_i\ge\Delta(G)+\sum_j\left[
 b_j\sum_{i\ne j}|W_{ji}|^2+
 \sum_{i\ne j}|G_{ji}|(1-|W_{ji}|^2)\right].
\]
With $m_j=\max_{i\ne j}|W_{ji}|^2$, each bracket is at least
$b_jm_j+s_j(1-m_j)\ge b_j$. Thus some pivot has
$B_i\ge 2\Delta(G)/n$. For this pivot,
\[
 e(G'_i,W'_i)\ge e(G,W)>c\Delta(G)
      \ge \frac{cn}{n-2}\Delta(G'_i),
\]
as required.
\end{proof}

\begin{lemma}[A stronger pivot estimate]\label{lem:triplepivot}
In Lemma~\ref{lem:drop}, let $n>3$,
$c'=\min\{1,cn/(n-3)\}$ and suppose $a=2c/\sqrt{c'}\ge\sqrt2$.
Then one can use the coefficient $c'$ in the conclusion.
\end{lemma}
\begin{proof}
Keep the scaling and notation of that lemma. In particular
$c\ge 1/2$ when this estimate is used, $0<c<1$, and with
$g_{ji}=|G_{ji}|$ and $p_{ji}=|W_{ji}|$ one has
\begin{equation}\label{eq:budgets}
 \sum_{i\ne j}(1-p_{ji})g_{ji}\le (1-c)b_j .
\end{equation}
Indeed $-\operatorname{Re}(GW)_{jj}\ge c b_j$.
The assertion $c\ge1/2$ also follows from $c'\ge c$ and $a\ge\sqrt2$.
Write $Q_j=W[:,j]^*GW[:,j]$. By Cauchy--Schwarz,
$Q_j/c'\ge a^2 b_j^2/(4t_j)$, with $0/0$ treated as zero.
We prove $\sum_j(B_j+Q_j/c')\ge3\Delta(G)$.

For each $j$ choose a partner $l=l(j)\ne j$ maximizing $p_{jl}$.
In expressions local to $j$ abbreviate
\[
 p=p_{jl},\quad u=\sqrt{1-p^2},\quad
 z=z_j=\max_{i\ne j,l}p_{ji},\quad
 g=g_{jl},\quad L_j=\sum_{i\ne j,l}g_{ji},\quad d_j=p^2-z^2.
\]
By the lower bound on $\sum_j B_j$ in the preceding proof, retaining
the gain $g_{ji}(p^2-p_{ji}^2)\ge g_{ji}d_j$ for $i\ne j,l$ gives
\[
 \sum_j(B_j+Q_j/c')-3\Delta(G)\ge\sum_j R_j,\qquad
 R_j=b_j(z^2-1)+t_j u^2+\frac{a^2 b_j^2}{4t_j}+L_j d_j .
\]
In particular
\begin{align}
 R_j&\ge (z^2+a u-1)b_j+L_j d_j,\label{eq:first-row}\\
 R_j&=A b_j+(t_j-g)d_j+E_j,\qquad
 A=u(a-u),\qquad E_j=t_j u^2+\frac{a^2 b_j^2}{4t_j}-a u b_j\ge0 .
 \label{eq:second-row}
\end{align}
The following estimates account for every negative term using
\eqref{eq:budgets}. All decimal constants below are exact.

\paragraph{Partners that do not choose each other.}
Suppose $l(l(j))\ne j$ and $R_j<0$, so $b_j>0$,
$z^2+a u<1$, and $u<1/a\le1/\sqrt2$.
Write $\alpha=\arcsin u$, $\beta=\arccos z$. The three-coordinate
positivity of $W$ implies, for any $i\ne j,l$,
\[
 p_{li}\le p\,p_{ji}+u\sqrt{1-p_{ji}^2}\le\cos(\beta-\alpha).
\]
Here $\beta\ge\alpha$, and the first inequality follows by a Schur
complement at $j$. Since $l$ has another partner, $\beta\le2\alpha$.
Consequently $z^2\ge(1-2u^2)^2$. With
$C=\max_{v\in[0,1]}4v(1-v^2)=8/(3\sqrt3)$ we get
\[
 0<1-z^2-a u\le u(4u(1-u^2)-a)\le (C-\sqrt2)u<0.126u.
\]
Thus $u>0.4$, since $4u(1-u^2)\le1.344$ for $u\le0.4$.
Also $d_j>A>0.7u$, $L_j<0.18 b_j$ by \eqref{eq:first-row},
and $t_j>b_j/2$ by the formula for $R_j$. Hence
$g=t_j+b_j-L_j>1.32 b_j$. Put $q_{jl}=(1-p)g/(1-c)$.
By $1-c\le1/2$, we have $q_{jl}\ge u^2g$. This proves
\begin{equation}\label{eq:charge}
             -R_j<0.126u b_j\le 0.26 q_{jl}.
\end{equation}

The receiving row $l$ satisfies $z_l\ge p$, while
$u_l=\sqrt{1-p_{l,l(l)}^2}\ge\sin(\beta-\alpha)$.
We claim $z_l^2+a u_l-1\ge0.26$. In fact, putting
$v=\sqrt2 u\in(0.56,1)$ and using $z^2<1-v$ gives
\[
 z_l^2+a u_l-1\ge\sqrt2\sin(\beta-\alpha)-u^2
 \ge\sqrt{2v-v^3}-v\sqrt{1-v}-v^2/2>0.26 .
\]
The first radical exceeds $0.97$ by concavity of $2v-v^3$ and
evaluation at the endpoints. The subtracted terms sum to less
than $0.71$. For $v\le3/4$ use $v\sqrt{1-v}\le2/(3\sqrt3)$,
and for $v\ge3/4$ use
$v\sqrt{1-v}+v^2/2\le0.7v^2+1.25(1-v)$ and convexity.
Thus \eqref{eq:first-row} gives $R_l\ge0.26 b_l$.
By \eqref{eq:budgets}, all charges \eqref{eq:charge} at $l$
cost at most $0.26 b_l$. This already handles every vertex
outside a mutual pair.

\paragraph{Mutual pairs.}
Consider a mutual pair $j,l$, relabeled so that $z=z_j\le z_l$.
Then $p,u,g,A$ agree for both endpoints and $d_j\ge d_l$.
As $t_j+t_l\ge2g$, \eqref{eq:second-row} implies
\[
 R_j+R_l\ge A(b_j+b_l)+E_j-(z_l^2-z^2)(g-t_j).
\]
If $R_j,R_l\ge0$, each pays any incoming charges as above.
Otherwise $z^2+a u<1$, so $j$ receives no charges.
If $l$ receives any, then $A\ge z_l^2+a u-1\ge0.26$.
It suffices in both cases to show
\[
 \delta=(z_l^2-z^2)(g-t_j)-A b_j-E_j\le A q_{jl},
\]
because $q_{jl}$ and all the incoming $q$'s at $l$ sum to
at most $b_l$ by \eqref{eq:budgets}.

Assume $\delta>0$. With $\alpha,\beta$ as above,
$z_l\le\cos(\beta-\alpha)$ and
\[
 z_l^2-z^2\le u\sin(2\beta-\alpha)\le u.
\]
As $g-t_j\le b_j$, it follows that $u>a-1>0.41$ and
$g-t_j>(a-u)b_j>0.7 b_j$. Moreover $u<1/\sqrt2<0.71$.
We claim $\delta\le0.126u b_j$.
For $\beta\le 2\alpha$ use
$z_l^2-z^2-A\le1-z^2-a u\le (C-\sqrt2)u$ as before.
For $\beta>2\alpha$, we have
$u+\sin(2\beta-\alpha)\le C$. Indeed when $\alpha\le\pi/6$
the sum is at most $1.5$, and otherwise
$\sin(2\beta-\alpha)\le\sin(3\alpha)$ and
$u+\sin(3\alpha)=4u(1-u^2)$. This proves the claim.

Finally $\delta>0$ gives
$t_j u^2+a^2 b_j^2/(4t_j)<(u+u^2)b_j$, so
$t_j>b_j/(2u(1+u))>0.4b_j$ and $g>1.1b_j$. Thus
\[
 A q_{jl}\ge 0.7u\cdot u^2g
 >0.7\cdot0.41^2\cdot1.1\,u b_j>0.126 u b_j .
\]
The mutual pairs can therefore pay all remaining charges.
This proves $\sum_j R_j\ge0$.

Choose a pivot $i$ with $B_i+Q_i/c'\ge3\Delta(G)/n$.
Then $e(G'_i,W'_i)=e(G,W)+Q_i>c\Delta(G)+Q_i
\ge c'\Delta(G'_i)$ since $c\ge c'(1-3/n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:necessary}]
The result is immediate if $r_d\ge d$. Otherwise we first claim that
for every $G\succeq0$ and every $r_d$-locally positive $W$ with
diagonal one,
\begin{equation}\label{eq:half-delta}
                   e(G,W)\le\tfrac12\Delta(G).
\end{equation}
A strict violation would allow us to start Lemma~\ref{lem:drop}
with $c=1/2$. At each step reduce the order and local positivity level by one.
For $d<10$ use that lemma throughout, which at remaining order $m$
gives the coefficient $d(d-1)/(2m(m-1))$.

For $d\ge10$ first apply that lemma twice. At order $n=d-2$,
$c=d(d-1)/(2(d-2)(d-3))$ satisfies $2c(1-3/n)\ge1$ since
$d^2-11d+12\ge0$. Thus $c'=\min(1,cn/(n-3))$ satisfies
$2c/\sqrt{c'}\ge\sqrt2$, allowing us to use
Lemma~\ref{lem:triplepivot}. As long as $c'<1$, the condition
$2c(1-3/n)\ge1$ persists at the next step since
$n^2(n-4)>(n-1)(n-3)^2$ for $n\ge5$. At remaining order
$m\le d-2$ the coefficient is therefore
\[
          \min\left\{1,\frac{d(d-1)(d-4)}{2m(m-1)(m-2)}\right\}.
\]
Here $4\le L_d\le d-2$, by substituting $4$ and $d-1$ into
the defining inequality.

In either case the coefficient reaches at least one no later than
order $L_d$, while the local positivity level is still at least two.
At the first step reaching a coefficient at least one we have
$\Delta(G')\ge e(G',W')>0$ by two-coordinate positivity and the
positive initial value of $e$. This contradicts the strict inequality
of the lemma.

For the inner map $\Phi=(A,B,C)$ and outer map $\Psi=(D,E,F)$,
write $\Psi\circ\Phi=(P,U,V)$. Define
\[
 G=\tfrac12(E\odot B+F\odot\overline C)\succeq0,
 \qquad a_{ij}=D_{ij}A_{ji}.
\]
Positivity follows from the Schur product theorem. We have
$G_{ii}=a_{ii}$, $U_{ii}=\sum_j a_{ij}$ and
$\off(U)=2\off(G)$. The two PPT inequalities imply
$|G_{ij}|\le\sqrt{a_{ij}a_{ji}}$.

Let $W$ be any $r_d$-locally positive Hermitian matrix. We may take
its diagonal strictly positive by adding a small multiple of $I$ and
passing to the limit. Normalize $W$ to diagonal one by inverse diagonal
congruence, applying the opposite congruence to $U,G$ and multiplying
row $i$ of $a$ by the old $W_{ii}$. This preserves the pairing and
all the preceding relations. In this normalization,
\[
 \Tr(WU)=\sum_{i\ne j}a_{ij}-\Tr G-2e(G,W)
       \ge\Delta(G)-2e(G,W)\ge0 ,
\]
using AM--GM and \eqref{eq:half-delta}.

By duality $U$ is a sum of positive semidefinite matrices supported
on at most $r_d$ coordinates each. Indeed this cone has the
$r_d$-locally positive matrices as its dual and is closed, since
its trace-one base is the convex hull of finitely many compact
trace-one bases. The spectral decompositions of these summands on
the $|ii\rangle$ block give pure vectors of Schmidt rank at most
$r_d$. Every other Choi block is positive on the span of
$|ij\rangle,|ji\rangle$, where every vector has Schmidt rank at most
two. This proves the first bound. Finally, if $d\ge10$, write
$x=(d(d-1)(d-4)/2)^{1/3}$. Then $L_d\ge\lfloor x\rfloor+1>x$
since $m(m-1)(m-2)\le(m-1)^3$, and
$x\ge2^{-1/3}(d-2)$ since $d^2-8d+8\ge0$.
Substitution gives the stated necessary dimension, which is also
verified directly from $\min\{d,r_d\}$ for $2\le d<10$.
\end{proof}

\secx{Schmidt number at most two in dimension eleven}\label{sec:nine}

\begin{theorem}\label{thm:nine}
The nonzero Choi matrix of a product of two PPT DOC maps in a common basis on $M_{11}(\C)$
has Schmidt number at most two. Consequently $D_3\ge12$, and
$D_k\ge k+9$ for $k\ge3$ by Proposition~\ref{prop:interlace}.
\end{theorem}

The key is a Gram approximation for a Hermitian matrix satisfying
approximate three-coordinate positivity. We first give the scalar
estimate behind the approximation, including a finite certificate
using only integers.

\subsection{A scalar approximation}
\begin{lemma}\label{lem:nine-scalar}
Put
\[
 f(t)=(182-39t^2+941t^4-1462t^6+878t^8)/500 .
\]
Suppose $|w|=r\le1$, $x,y\in[0,1]$,
$|z|=a=xy$ and $|w-z|\le u+c/2$, where
$u=\sqrt{(1-x^2)(1-y^2)}$ and $c\ge0$.
Set $h=f(x)f(y)$ and
\[
 T_0=1+r^2f(r)^2+9ah,\qquad
 T_1=1+r^2f(r)^2+9\big(x^2f(x)^2+y^2f(y)^2\big)/2 .
\]
Then for $T_0\le T\le T_1$,
\begin{equation}\label{eq:nine-scalar}
              |2(T-f(r))w-9hz|\le (1+c)T.
\end{equation}
\end{lemma}

\begin{proof}
We have $0<f(t)\le1$ for $0\le t\le1$. Indeed, with $X=t^2$,
\begin{align*}
 500 f(t)&=182-39X+X^2(941-1462X+878X^2),\\
 500(1-f(t))&=(1-X)\big(318+X(357-584X+878X^2)\big).
\end{align*}
Both quadratics inside parentheses with leading coefficient $878$
are positive by their discriminants.

It suffices by convexity to check both endpoints. Let
$b=x^2+y^2=1+a^2-u^2$ and $q=|w-z|$. Thus $0\le u\le1-a$,
$|r-a|\le q\le r+a$, and we can use $c=2(q-u)_+$.
The difference of squares, right side minus left side in
\eqref{eq:nine-scalar}, equals
\[
 (1+c)^2 T^2-4r^2(T-f(r))^2-81a^2h^2
                +18h(T-f(r))(r^2+a^2-q^2).
\]
This expression is nonincreasing up to $q=u$ and nondecreasing
thereafter. Indeed $T\ge f(r)$. For $q\ge u$ the derivative divided
by four is
\[
 J(q)=T^2(1+2(q-u))-9h(T-f(r))q.
\]
This affine function is nonnegative at $q=u$ and at $q=1+a\ge r+a$,
as verified in the last two rows of the certificate below.
\paragraph{Three ranges for the minimizing distance.}
For $|r-a|\le u\le r+a$ take $q=u$. We must check
\[
 G=T^2-4r^2(T-f(r))^2-81a^2h^2
                 +18h(T-f(r))(r^2+b-1)\ge0.
\]
For $u\ge r+a$ take $q=r+a$, so $w,z$ may be taken to be
$r,-a$. It suffices to check
$G=(1-2r)T+2rf(r)-9ah\ge0$.
For $u\le |r-a|$ take $q=|r-a|$, so $w,z$ may be taken to
be $r,a$. We must check
$G=(1-2r+2(q-u))T+2rf(r)+9ah\ge0$.
The opposite sign is immediate since $9ah\le T$ and $T\ge f(r)$.

\paragraph{Polynomial certificate.}
For each range we give substitutions using $r,s,t\in[0,1]$.
Put $l_{\pm}=1-r^2\pm2ra$ and
$[v,w]_t=(1-t)v+tw$.
\[
\begin{array}{c|c|c|l}
 &\text{range}&a&\text{remaining parameter}\\ \hline
 1&|r-a|\le u\le r+a &(1-r)s/2 & b=[l_-,l_+]_t\\
 2&|r-a|\le u\le r+a &(1-r)/2+rs & b=[2a,l_+]_t\\
 3&u\ge r+a &(1-r)s/2 & b=[2a,l_-]_t\\
 4&u\le r-a & rs & u=r(1-s)t\\
 5&u\le a-r & r+u+(1-r-2u)t & u=(1-r)s/2\\
 6&J(u) & s & u=(1-s)t\\
 7&J(1+a) & s & u=(1-s)t
\end{array}
\]
These cover the ranges by $0\le u\le1-a$ and $b=1+a^2-u^2$.
For the first two rows the lower bound for $b$ is
$\max(2a,l_-)$, with the switch at $a=(1-r)/2$.
In rows 6 and 7 take $G=J(u)$ and $G=J(1+a)$ respectively.
To evaluate both endpoints by polynomials let
$\alpha=(182,-39,941,-1462,878)$, indexed from zero, and set
$S_j=x^{2j}+y^{2j}$. Then $S_0=2$, $S_1=b$ and
$S_j=bS_{j-1}-a^2 S_{j-2}$ for $j\ge 2$. In particular
\begin{align*}
 500^2h&=\sum_i\alpha_i^2a^{2i}
        +\sum_{i>j}\alpha_i\alpha_j a^{2j} S_{i-j},\\
 500^2\big(x^2f(x)^2+y^2f(y)^2\big)
       &=\sum_{i,j}\alpha_i\alpha_j S_{i+j+1}.
\end{align*}

For a reproducible integer check, set $Q=2$ and $K=2\cdot500^2 Q^{18}$.
Multiply $G$ by $(QK)^2$ in rows 1 and 2, by $QK$ in rows 3 to 5,
and by $QK^2$ in rows 6 and 7. These multipliers clear denominators.
For the resulting polynomial $P$ of degrees $(N_1,N_2,N_3)$ form
\[
 (1+X)^{N_1}(1+Y)^{N_2}(1+Z)^{N_3}
 P\left(\frac{X}{1+X},\frac{Y}{1+Y},\frac{Z}{1+Z}\right).
\]
If all coefficients are nonnegative the check is complete on this
box by continuity. Otherwise bisect in cyclic order $r,s,t,r,\ldots$,
starting with $r$. In the corresponding transformed variable, say
$X$ with degree bound $N_1$, replace $X^p$ by
\[
 X^p(2+X)^{N_1-p}\quad\text{or}\quad(1+2X)^p
\]
in the lower and upper child respectively. These are the same
transforms on the two halves up to positive factors, obtained by
substituting $X/(2+X)$ or $1+2X$ into the current polynomial and
clearing denominators. Recurse until all coefficients are nonnegative.
Here are the leaf counts and greatest depths for the entire check,
also implemented in the accompanying verifier.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{T_0}&\multicolumn{2}{c}{T_1}\\
 &\text{leaves}&\text{depth}&\text{leaves}&\text{depth}\\ \hline
1&8&7&12&7\\
2&8&7&17&10\\
3&14&7&21&10\\
4&1&0&12&11\\
5&1&0&1&0\\
6&1&0&1&0\\
7&1&0&1&0
\end{array}
\]
Thus $G\ge0$ throughout the stated ranges.
\end{proof}

\subsection{The Gram matrix estimate}
\begin{lemma}\label{lem:nine-gram}
Suppose $W$ is Hermitian of order eleven with diagonal one and
$|W_{ij}|\le1$. Let $c_{ij}\ge0$ for distinct indices. Assume
that for distinct $i,j,k$,
\begin{equation}\label{eq:nine-pivot}
 |W_{ij}-W_{ik}W_{kj}|
 \le\sqrt{(1-|W_{ik}|^2)(1-|W_{kj}|^2)}+c_{ij}/2 .
\end{equation}
There is a positive semidefinite matrix $Z$ with diagonal one and
$|2W_{ij}-Z_{ij}|\le1+c_{ij}$ for $i\ne j$.
\end{lemma}
\begin{proof}
Normalize the rows of $(f(|W_{ij}|) W_{ij})_{ij}$ to norm one
and let $Z$ be their Gram matrix. Fix $i,j$, put $w=W_{ij}$,
$r=|w|$, and for each of the nine other indices $k$ use
Lemma~\ref{lem:nine-scalar} with $x_k=|W_{ik}|$, $y_k=|W_{jk}|$,
$z_k=W_{ik}W_{kj}$ and $c=c_{ij}$.
The product of the two original row norms is
\[
 D=\sqrt{\left(1+r^2f(r)^2+\sum_k x_k^2 f(x_k)^2\right)
          \left(1+r^2f(r)^2+\sum_k y_k^2 f(y_k)^2\right)} .
\]
By Cauchy--Schwarz and AM--GM this lies between the averages of
the nine respective lower and upper endpoints for $T$.
Choose $T_k$ in the indicated intervals with average $D$.
Averaging \eqref{eq:nine-scalar} gives
\[
      |2(D-f(r))w-\sum_k f(x_k)f(y_k)z_k|\le(1+c_{ij})D .
\]
Dividing by $D$ gives the desired inequality.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:nine}]
Use the inner triple $(A,B,C)$, outer triple $(D,E,F)$, and
composite triple $(P,U,V)$. By adding small positive multiples
of the completely depolarizing map and passing to the limit
we may assume all populations positive. Write
\[
 G=(E\odot B+F\odot\overline C)/2,\qquad
 a_{ij}=D_{ij}A_{ji},\qquad m_{ij}=\sqrt{P_{ij}P_{ji}} .
\]
Then $G\succeq0$, $G_{ii}=a_{ii}$, $U_{ii}=\sum_j a_{ij}$,
$U_{ij}=2G_{ij}$ for $i\ne j$, and $|G_{ij}|\le\sqrt{a_{ij}a_{ji}}$.
Moreover, retaining the two intermediate indices $i,j$ and using
Cauchy--Schwarz gives
\[
 m_{ij}\ge\sqrt{D_{ii}D_{jj}A_{ij}A_{ji}}
             +\sqrt{A_{ii}A_{jj}D_{ij}D_{ji}}\ge 2|G_{ij}|.
\]
Each of the two summands bounds $|G_{ij}|$ by PPT and positivity
of the coherence matrices.

Test the composite Choi matrix against any Hermitian witness
nonnegative on all vectors of Schmidt rank at most two.
Average it over simultaneous diagonal sign changes, which leave
the Choi matrix invariant. Let $W$ denote its block on $|ii\rangle$
and $L_{ij}$ the block on $|ij\rangle,|ji\rangle$ for $i<j$.
Each $L_{ij}$ and each two-coordinate compression of $W$ is positive
semidefinite. We may assume $W$ has diagonal one by first adding
an arbitrarily small positive multiple of the identity and then
using a positive diagonal filter on the output, with the inverse
filter on the Choi matrix. The latter simply changes the outer
PPT DOC map, so the displayed relations still hold.
Define
\[
 c_{ij}=c_{ji}=\frac{1}{m_{ij}}\Tr\left(L_{ij}
      \begin{pmatrix}P_{ij}&V_{ij}\\\overline{V_{ij}}&P_{ji}\end{pmatrix}
                                \right)\ge0 .
\]

For any $z$ supported on $i,j,k$, a matrix with diagonal $z$
can be completed to rank at most two by adding entries $b,d$
in positions $(i,j),(j,i)$ with $bd=z_i z_j$ and
$|b|^2=|z_i z_j|P_{ij}/m_{ij}$,
$|d|^2=|z_i z_j|P_{ji}/m_{ij}$.
Choose their phases so that
$\mathbb E[b\bar d]=|z_i z_j|V_{ij}/m_{ij}$, possible since
$|V_{ij}|\le m_{ij}$. Indeed for $\theta=\arg(z_i z_j)$ choose
arguments $(\theta+\omega)/2,(\theta-\omega)/2$ for $b,d$, with
$\E e^{\ii\omega}=V_{ij}/m_{ij}$. Mix two opposite phases to
realize this mean. If $z_i z_j=0$ take both entries zero.
Testing the witness on these vectors and averaging gives
$z^*Wz+c_{ij}|z_i z_j|\ge0$. Minimizing in $z_k$ and varying
the other two phases and moduli proves \eqref{eq:nine-pivot}.

Apply Lemma~\ref{lem:nine-gram}. The witness pairing satisfies
\begin{align*}
 \Tr(WU)+\sum_{i<j}c_{ij}m_{ij}
 &=\Tr(ZG)+\sum_{i\ne j}a_{ij}
   +\sum_{i\ne j}(2W_{ij}-Z_{ij})G_{ji}+\sum_{i<j}c_{ij}m_{ij}\\
 &\ge \Tr(ZG)+\sum_{i<j}
    \big(a_{ij}+a_{ji}-2|G_{ij}|+c_{ij}(m_{ij}-2|G_{ij}|)\big)\ge0.
\end{align*}
By separation of the closed cone of matrices of Schmidt number at
most two, this proves the result.
\end{proof}

\subsection{Combining the approximation with successive pivots}
\begin{theorem}\label{thm:extended-pivot}
We have $D_4\ge14$. If $F(d)\ge k\ge5$ and $n=d-k+3$, then
\begin{equation}\label{eq:extended-pivot}
 d(d-1)(d-4)<n(n-1)(2n-13).
\end{equation}
In particular, for every $k\ge3$,
\[
 D_k>\frac53+\frac{k-13/6}{1-2^{-1/3}} .
\]
\end{theorem}
\begin{proof}
First extend Lemma~\ref{lem:nine-gram} to every order $n\ge11$,
under the same hypotheses. With $m=n-2$, $t=m/9$ and
$\beta=1/(2t)$, the conclusion becomes
\begin{equation}\label{eq:extended-gram}
 |W_{ij}-\beta Z_{ij}|\le 1-\beta+c_{ij}/2 .
\end{equation}
Indeed, keep the same row normalization. In the scalar estimate
put $B=1+r^2f(r)^2$ and
\[
 ah\le s\le(x^2f(x)^2+y^2f(y)^2)/2,\qquad
 T=B+ms,\qquad \widehat T=B+9s .
\]
Then
\[
 Tw-\beta(2f(r)w+mhz)=
 \tfrac12\big(2(\widehat T-f(r))w-9hz\big)
 +\big(T-\widehat T+(1-1/t)f(r)\big)w .
\]
By Lemma~\ref{lem:nine-scalar} the modulus is at most
$(1+c)\widehat T/2+r(T-\widehat T+(1-1/t)f(r))$.
Subtracting this bound from $(1-\beta+c/2)T$ gives
\[
 (1-r+c/2)(T-\widehat T)+(1-1/t)(1-rf(r))^2/2\ge0.
\]
Averaging over the $m$ remaining indices as in
Lemma~\ref{lem:nine-gram} proves \eqref{eq:extended-gram}.
In particular every $G\succeq0$ satisfies
\begin{equation}\label{eq:extended-cost}
 e(G,W)\le(1-\beta)\Delta(G)+H(G),\qquad
 H(G)=\sum_{i<j}c_{ij}|G_{ij}|,
\end{equation}
by expanding $-\Tr(G(W-\beta Z))$ and using $\Tr(GZ)\ge0$.

Now take $F(d)\ge k\ge4$, so $n=d-k+3\ge12$ by
Theorem~\ref{thm:nine}. Use a strictly separating witness
nonnegative on vectors of Schmidt rank at most $k-1$.
Repeat the perturbation, averaging and normalization in the proof of
Theorem~\ref{thm:nine}, keeping strict separation by continuity.
At the initial local positivity level $p=k-1$, the matrix $W$ is
$p$-locally positive. For every pair $i,j$ and every coordinate set
of size at most $p+1$ containing the pair, we have
\begin{equation}\label{eq:extended-pair}
             z^*Wz+c_{ij}|z_i z_j|\ge0
\end{equation}
for $z$ supported on that set. Indeed the same two added entries
compress the pair to rank at most one, with at most $p-1$ other
diagonal entries. The strict witness inequality gives
\[
 0>\Tr(WU)+\sum_{i<j}c_{ij}m_{ij}
   \ge \Delta(G)-2e(G,W)+2H(G).
\]

We can therefore run the pivots from the proof of
Theorem~\ref{thm:necessary}, keeping both \eqref{eq:extended-pair}
and the strict inequality
\begin{equation}\label{eq:extended-strict}
              e(G,W)>\gamma\Delta(G)+H(G)
\end{equation}
at the current level $p$, starting with $\gamma=1/2$.
Here are the details justifying the extra terms.
In Lemma~\ref{lem:drop}, minimize
$\gamma\Delta(G_x)+H(G_x)-e(G_x,W)$ instead.
The stationarity identity has the additional nonnegative term
$\tfrac12\sum_{l\ne j}c_{jl}|G_{jl}|$ on the left.
Thus $b_j\ge0$ and $-\operatorname{Re}(GW)_{jj}\ge\gamma b_j$
as needed in both pivot estimates.

At each pivot $i$ made with $p\ge3$, use the same $G'_i,W'_i,u$
as in Lemma~\ref{lem:drop}. On remaining pairs set
$c'_{jl}=c_{jl}/(u_j u_l)$ for $u_j u_l>0$, and zero otherwise.
Then $H'(G'_i)\le H(G)$. Hence the chosen pivot in either lemma
gives \eqref{eq:extended-strict} with the corresponding new
coefficient, since the bounds on $B_i$ and $Q_i$ are unchanged.
To check \eqref{eq:extended-pair} at level $p-1$, adjoin $i$ to
the coordinate set and minimize the old inequality in $z_i$.
On positive diagonal entries this gives the claim by the same
diagonal normalization. Replaced zero rows contribute nonnegative
squares. If an endpoint is replaced, the other coordinates are
at most $p-1$ in number and ordinary local positivity suffices.

At order $n$ the level is two, so \eqref{eq:extended-pair} implies
\eqref{eq:nine-pivot}. The coefficient is
\[
 \gamma=\begin{cases}
 d/(2(d-2)),&k=4,\\
 d(d-1)(d-4)/(2n(n-1)(n-2)),&k\ge5 .
 \end{cases}
\]
A coefficient reaching one earlier is impossible because
$0<e(G,W)\le\Delta(G)$ after every pivot.
Comparing \eqref{eq:extended-strict} and \eqref{eq:extended-cost}
requires $\gamma<1-9/(2(n-2))$.
For $k=4$ this means $d^2-16d+30>0$, giving $d\ge14$.
For $k\ge5$ it gives \eqref{eq:extended-pivot}.

Finally put $x=n-5/2$, $y=d-5/3$ and $h=2^{-1/3}$.
For $k\ge5$, inequality \eqref{eq:extended-pivot} becomes
\[
 x^3-\tfrac{49}4 x-15>y^3/2-\tfrac{13}6 y-\tfrac{35}{27}.
\]
It forces $x>hy$, since the left side is increasing for $x\ge9$
and at $x=hy$ it is smaller than the right side. Rearranging proves
the displayed lower bound, which holds also for $k=3,4$ by the
bounds already obtained.
\end{proof}

\secx{The polynomial upper bound for Schmidt number}\label{sec:heat}

\begin{theorem}\label{thm:heat}
For absolute constants $C,c>0$,
\[
   F(d)\le C d^{1/5}(\log d)^{4/5}\quad(d\ge2),\qquad
   D_k\ge c k^5/(\log k)^4\quad(k\ge2).
\]
\end{theorem}

All unmarked logarithms here are natural. We convert a separating
witness into a walk whose transitions carry complex phases. We
estimate the witness on that walk, treating large rates separately.
Finally a bounded analytic function distinguishes two spectral
intervals. The use of local Gram matrices for sampled walks is
related to the local quadratic estimates of O'Donnell and Schramm
\cite{OS21}. We give the details needed here.

\subsection{From a violation to a signed walk}

Take $d$ large and set $r=\lceil K d^{1/5}(\log d)^{4/5}\rceil$,
where the absolute constant $K$ will be chosen large at the end.
Suppose that a product has Schmidt number greater than $r$.
The duality argument at the end of Section~\ref{sec:necessary}
gives a positive semidefinite $G$ and an $r$-locally positive
Hermitian $W$ of diagonal one such that
$-\Tr(GW)>\Delta(G)/2$. Indeed, all other Choi blocks have
Schmidt number at most two, so the block $U$ must have a
strictly negative pairing with such a witness after diagonal
normalization. Apply the initial diagonal scaling from
Lemma~\ref{lem:drop} with $c=1/2$ and divide $G$ by its
new positive $\Delta$. Write
\[
 g_{ij}=|G_{ij}|\quad(i\ne j),\qquad
 s_i=\sum_{j\ne i}g_{ij},\qquad b_i=s_i-G_{ii}.
\]
Then $b_i\ge0$, $\sum_i b_i=1$, and $\Tr(GW)<-1/2$.

Write $G_{ij}=-g_{ij}\sigma_{ij}$ off the diagonal, with
$|\sigma_{ij}|=1$ and $\sigma_{ji}=\overline{\sigma_{ij}}$.
For zero weights take $\sigma_{ij}=1$. On every set of
at most $r$ indices represent the restriction of $W$ as $VV^*$
with unit row vectors $v_i$. For $|z|=1$ put
\[
 D(i,z,j)^2=\|v_i-zv_j\|^2=2-2\Re(zW_{ji}),\qquad
 \delta_{ij}=D(i,\sigma_{ij},j)^2 .
\]
These quantities are intrinsic to the indicated entries of $W$.
Three-coordinate positivity gives
$D(i,zw,k)\le D(i,z,j)+D(j,w,k)$, which can be iterated over
arbitrarily long paths. The total energy satisfies
\begin{equation}\label{eq:walk-energy}
 \mathcal E=\sum_{i<j}g_{ij}\delta_{ij}=1+\Tr(GW)<1/2 .
\end{equation}

Put $m_i=b_i+d^{-2}$, $M=\Diag(m_i)$, $m=\Tr M=1+1/d$ and
\[
 A=I+M^{-1/2}G M^{-1/2}\succeq I,\qquad
 P_t=M^{-1/2} e^{-tA} M^{1/2},\qquad
 q(t)=\Tr(M P_t W)/m.
\]
Thus $q(0)=1$ and $P_t^* M=M P_t$.
The underlying continuous-time walk jumps from $i$ to $j$ at rate
$g_{ij}/m_i$, multiplying a running phase by $\sigma_{ij}$.
At $i$ there is also a phase flip by $-1$ with rate $d^{-2}/(2m_i)$.
Start at phase one and with the stationary law $\pi_i=m_i/m$.
For initial vertex $i$ the expected final phase times the indicator
of vertex $j$ is $(P_t)_{ij}$. Indeed its generator has
off-diagonal entries $g_{ij}\sigma_{ij}/m_i$ and diagonal
$-(s_i+d^{-2})/m_i$, as does $-M^{-1}(M+G)$.
In particular the absolute row sums of $P_t$ are at most one.
Writing $X_t,\zeta_t$ for the final vertex and phase, we have
\begin{equation}\label{eq:disp}
 \E D(X_0,\zeta_t,X_t)^2=2(1-q(t)).
\end{equation}

\paragraph{Sampling a row.}
For any row $w$ with $\sum_i|w_i|\le1$, sample a single
coordinate vector times the phase $w_i/|w_i|$ with probability
$|w_i|$, taking zero with the remaining probability. Sum $r$
independent samples. Its quadratic form against $W$ is nonnegative
by local positivity. Taking expectations gives
$r+r(r-1)wWw^*\ge0$. By scaling, for every matrix $B$,
\[
 \Tr(M B W B^*)/m\ge-\max_i\left(\sum_j|B_{ij}|\right)^2/(r-1).
\]
If $f(z)=\sum_{j\ge0} f_j z^j$ has real coefficients with
$\|f\|_1=\sum_j |f_j|<\infty$, let
$L(f)=\Tr(M f(P_\tau) W)/m$ for a fixed $\tau>0$.
Since $P_\tau^j=P_{j\tau}$ and $f(P_\tau)$ is self-adjoint
in the $M$ inner product, this proves
\begin{equation}\label{eq:sample}
                 L(f^2)\ge-\|f\|_1^2/(r-1).
\end{equation}
To obtain an error that vanishes at time zero,
sample from each row of $P_t$ as above and subtract
$q(t)$ times the coordinate vector of the starting vertex.
Use $r-1$ samples, subtracting this vector from each one.
The mean diagonal contribution per sample, averaged with $\pi$,
is at most $1-q(t)^2$, and the mean cross contribution is
$q(2t)-q(t)^2$ by $P_t^* M=M P_t$. Hence
\begin{equation}\label{eq:double}
 q(2t)\ge q(t)^2-\frac{1-q(t)^2}{r-2} .
\end{equation}

\subsection{Starting the estimate uniformly in the rates}
We prove, with $\tau=1/\log r$,
\begin{equation}\label{eq:initial}
                  q(\tau)\ge e^{-\tau/2}-o(\tau^3).
\end{equation}
Although the derivative at zero is known from \eqref{eq:walk-energy},
the rates $g_{ij}/m_i$ have no uniform upper bound.
We find a starting time requiring only a power of $\log d$
doublings, using a finite metric estimate.

\begin{lemma}\label{lem:metric}
For any pseudometric $D_0$ on at most $d$ points there is a map $f$
into a Hilbert space with
\[
 D_0(i,j)^2\le\|f(i)-f(j)\|^2
       \le C (\log(2d))^3 D_0(i,j)^2 .
\]
\end{lemma}
\begin{proof}
Identify points at distance zero. For $l=1,\ldots,\lceil\log_2 d\rceil+1$
sample a set by including each point independently with probability
$2^{-l}$. Take as coordinates the distances to these sets in the
direct sum of the probability $L_2$ spaces, setting the distance
function of the empty set to zero. Each coordinate function is
$1$-Lipschitz. For points at distance $D>0$ consider around each
the closed balls of radii $jD/(4J)$, $0\le j\le J$, where
$J=\lceil 3\log_2(2d)\rceil$. For some $j<J$ both ball sizes
grow by a factor at most two from $j$ to $j+1$, since otherwise
the product of their sizes would exceed $d^2$. Let $b$ be the
larger size at step $j$. Choose an inclusion probability in
$[1/(4b),1/(2b)]$. With probability bounded below by an absolute
constant, the sample hits this larger ball and misses the other
ball at step $j+1$. The balls are disjoint and the latter has
size at most $2b$. The distances then differ by at least $D/(4J)$.
Rescale by a constant times $J$ to obtain the claim.
\end{proof}

\paragraph{Choice of scale.}
Write $w=\log d$, and consider the times $t=\tau 2^{-j}$
for $j$ a positive multiple of $\lceil 20\log_2 d\rceil$,
using the first $\lceil w^9\rceil$ such multiples.
Classify the weights into three sets
\[
 \underbrace{g_{ij}<d^{-8}/t}_{\text{low}},\qquad
 \underbrace{d^{-8}/t\le g_{ij}\le d^8/t}_{\text{middle}},\qquad
 \underbrace{g_{ij}>d^8/t}_{\text{high}} .
\]
The middle intervals are pairwise disjoint, so choose a time with
$\mathcal E_{\rm mid}\le w^{-9}$, using \eqref{eq:walk-energy} and
restricting its sum to the indicated edges. In particular
$t\le d^{-20}$ and $j=O(w^{10})$. Call the union
of the high and middle sets fast. We first use the walk with only
fast jumps, omitting the phase flips.

\paragraph{Fast jumps.}
If actual Hilbert vectors $f_i$ are attached to the vertices, the
mean squared displacement $\E\|f_{X_0}-\zeta_u f_{X_u}\|^2$ of
the fast walk at time $u$ is at most
\[
        \frac{2u}{m}\sum_{i<j\ \mathrm{fast}}
                 g_{ij}\|f_i-\sigma_{ij}f_j\|^2.
\]
Indeed the negative generator in the $M$ inner product is the
signed graph Laplacian with this quadratic form, and
$1-e^{-ux}\le ux$ for $x\ge0$ gives the claim coordinatewise.
It applies also with all phases replaced by one, and on individual
components with the original stationary weights.

In each fast component fix an anchor $o$. Each fast edge has
$\delta_{ij}\le t d^8$. Along a simple path of length at most $d$
to the anchor, the triangle inequality shows that every vector is
within $\eta=d\sqrt{td^8}$ of some phase of the anchor, in its
two-coordinate Gram matrix. Change phases of the vectors and of
the edges consistently so that their anchor coordinates
$\alpha_i=W_{io}$ are real and nonnegative. In this gauge
$1\ge\alpha_i\ge1-\eta^2/2\ge1/2$.
Inside each component put $Z=W-\alpha\alpha^*$ in the new gauge.
Every three coordinates of $Z$ are positive semidefinite by Schur
complementation using the anchor. Write $z_i$ for local vectors
representing $Z$, so $\|z_i\|\le\eta$. Thus
\[
 \delta_{ij}=|\alpha_i-\sigma_{ij}\alpha_j|^2+
                       \|z_i-\sigma_{ij}z_j\|^2,
 \quad |1-\sigma_{ij}|^2\le 4\delta_{ij},\quad
 D_1(i,j):=\|z_i-z_j\|\le3\sqrt{\delta_{ij}} .
\]
Only local realizations are used in these identities. In particular
$D_1$ is a pseudometric on the entire component.

Take shortest-path distances $D_0$ on the complete graph of the
component with lengths $D_1$ except that high edges are given
length zero. A shortest path may be taken simple, so
\[
       D_0\le D_1\le D_0+3d\sqrt{t d^{-8}} .
\]
Apply Lemma~\ref{lem:metric} to $D_0$ and then the unsigned Hilbert
space estimate to its embedding. The high edges contribute zero,
and the middle edges have squared displacement in the embedding
at most $C w^3\delta_{ij}$. For $0\le u\le t$ this yields
\[
 \E D_1(X_0,X_u)^2
      \le C u w^3\mathcal E_{\rm mid}+C t d^{-6}.
\]
The mean squared displacement of the residual vectors with the
accumulated phase is at most twice this bound plus
$2\eta^2\E|1-\zeta_u|^2$. The last expectation is
$O(u\mathcal E_{\rm fast})$ by the signed Hilbert space
estimate on the constant scalar function one in the new gauge.
For the anchor coordinates use that estimate directly with
$f_i=\alpha_i$. Combining the two orthogonal parts, the expected
squared displacement of the fast walk satisfies
\begin{equation}\label{eq:fast}
 H(u)\le \frac{2u}{m}\mathcal E_{\rm fast}
                +O(t w^{-6})\qquad(0\le u\le t).
\end{equation}
The displacement itself is unchanged by the gauge change.

\paragraph{Inserting the remaining jumps.}
Include all low jumps and phase flips by independent Poisson
opportunities at rate $R=d^{-5}/t$. This dominates their combined
rate at every vertex because $m_i\ge d^{-2}$ and $t\le d^{-20}$.
At each opportunity choose the indicated moves with probabilities
equal to their rates divided by $R$, staying still otherwise.
This has the desired generator. Each opportunity preserves $\pi$,
as does the fast evolution. Conditional on the number and times
of opportunities, the starting marginal of each segment is thus
$\pi$. The mean squared displacement per opportunity equals
$2(\mathcal E_{\rm low}+d^{-1})/(mR)$, including the flips.

The number $J$ of opportunities has mean $Rt=d^{-5}$. When
$J=0$ use \eqref{eq:fast}. Otherwise use the triangle inequality
for the path of $J$ opportunities and $J+1$ fast segments.
For $\epsilon=w^{-4}$ the squared total is bounded by
$(1+\epsilon)J$ times the sum of squared opportunity
displacements plus $(1+1/\epsilon)(J+1)$ times the sum of squared
fast displacements. This follows from Cauchy--Schwarz, multiplying
phases along the path. Since $\E J^2=Rt+(Rt)^2$ and
$\E[(J+1)^2\mathbf1_{J>0}]=O(Rt)$, we obtain
\[
 2(1-q(t))\le \frac{2t}{m}\mathcal E_{\rm fast}
 +\frac{2t}{m}(1+\epsilon)(1+Rt)(\mathcal E_{\rm low}+d^{-1})
 +O(t w^{-6}+t w^4 d^{-5}).
\]
Thus $1-q(t)\le t(1/2+O(w^{-4}))$.

Finally, with $a_u=1-q(u)$, \eqref{eq:double} gives
$a_{2u}\le 2(1+1/(r-2))a_u$. As $j=O(w^{10})$, all dyadic
times $u$ between $t$ and $\tau$ satisfy $a_u=O(u)$ and hence $q(u)>0$ for large $d$.
The error in the lower bound $q(2u)\ge q(u)^2-O(u/r)$
therefore accumulates to $O(j\tau/r)$, by the $2$-Lipschitz
bound for squaring on $[-1,1]$. We conclude that
\[
 q(\tau)\ge q(t)^{2^j}-O(j\tau/r)
 \ge \exp\big(-\tau/2-O(\tau w^{-4}+\tau t)\big)-O(j\tau/r).
\]
This proves \eqref{eq:initial}.

\subsection{A terminal trace estimate}

Write $T=M^{1/2}WM^{1/2}/m$, an $r$-locally positive matrix of
trace one. For an analytic function $f$ as in \eqref{eq:sample},
similarity gives $L(f)=\Tr(Tf(e^{-\tau A}))$. With $a=e^{-\tau}$,
we claim
\begin{equation}\label{eq:gain-terminal}
   |L(f)|\le\left(1+\sqrt{\frac{d}{r-2}}\right)
                     \max_{0\le x\le a}|f(x)|.
\end{equation}
Start with $T_0=T$. For $0\le j<r-2$, subtract
$T_j[:,i]T_j[i,:]/(T_j)_{ii}$ for a positive diagonal entry $i$
chosen to maximize the trace removed. Stop if the matrix vanishes.
Schur complementation gives an $(r-j-1)$-locally positive remainder
$T_{j+1}$ with the pivot row and column zero. Zero diagonal entries
always have zero rows at these steps. Averaging over pivots with
weights proportional to $(T_j)_{ii}$ gives a trace decrease at least
$\Tr(T_j^2)/\Tr(T_j)\ge\Tr(T_j^2)$.
Since the trace decreases by at most one in total, some remainder,
possibly $T_0$, has Hilbert--Schmidt norm at most $1/\sqrt{r-2}$.
Its trace norm is at most $\sqrt{d/(r-2)}$. All terms removed up
to that stage are positive semidefinite with total trace at most one.
This proves \eqref{eq:gain-terminal} because $A\succeq I$.

\subsection{An analytic test for the Schmidt number bound}

We use a square decomposition on a disk to exploit the full range of
real power series covered by \eqref{eq:sample}.

\begin{lemma}\label{lem:disk-squares}
Suppose $f$ is holomorphic on a neighborhood of $|z|\le R'$,
where $R'>1$, has real Taylor coefficients, and is nonnegative
on $[-R',R']$. Then
\[
 L(f)\ge -\frac{1}{(r-1)(1-(R')^{-2})}
       \int_0^{2\pi}|f(R'e^{\mathrm i t})|\,\frac{dt}{2\pi}.
\]
\end{lemma}
\begin{proof}
First suppose there are no zeros on the boundary circle. Real zeros
have even multiplicity and nonreal zeros occur in conjugate pairs.
Use half the multiplicity of every real zero and one member of each
nonreal pair, with multiplicities, to form a finite Blaschke product
$B$ on the disk of radius $R'$. Each factor at $w$ can be taken as
$R'(z-w)/((R')^2-\bar w z)$. Write
$B^\#(z)=\overline{B(\bar z)}$. Then $f/(BB^\#)$ is zero-free
on the closed disk, real and positive on its real diameter.
Its holomorphic square root $h$, chosen positive on that diameter,
has real Taylor coefficients. Set $g=Bh$. Then $f=gg^\#$ and
$|g|^2=|f|$ on the boundary. Decomposing the Taylor coefficients of
$g$ into real and imaginary parts gives $g=g_1+\mathrm i g_2$
with $f=g_1^2+g_2^2$. By Cauchy--Schwarz and Parseval,
\[
 \sum_{j=1}^2\left(\sum_{k\ge0}|[z^k]g_j|\right)^2
 \le\frac{1}{1-(R')^{-2}}\sum_{k\ge0}(R')^{2k}|[z^k]g|^2
 =\frac{1}{1-(R')^{-2}}
      \int_0^{2\pi}|f(R'e^{\mathrm i t})|\,\frac{dt}{2\pi}.
\]
Apply \eqref{eq:sample} twice. Boundary zeros are handled by taking
smaller radii increasing to $R'$ while avoiding the zeros. The zero
function satisfies the assertion directly.
\end{proof}

\paragraph{Choice of test.}
Recall $\tau=1/\log r$. For a fixed positive constant $C_0$ set
\[
 R=e^{\tau^2},\qquad R'=e^{\tau^2/2},\qquad
 C=\frac{R+a}{R-a},\qquad
 s=\frac3\pi(\log r-\log\log r-C_0),\qquad
 y=e^{-\tau/2}-\tau^3.
\]
In particular $a<y<1$ and $q(\tau)\ge y$ for large $r$
by \eqref{eq:initial}. Define
\[
 x(z)=C\frac{R-z}{R+z},\qquad
 p(z)=\frac{1-a}{1-az}\cosh\big(s\arccos x(z)\big).
\]
For $\Re x>0$ put $w=(1-x)/2$, so $\Re w<1/2$. Either local
square root of $w$ avoids the cuts $(-\infty,-1]\cup[1,\infty)$
of the principal $\arcsin$. The expression
$\cosh(2s\arcsin\sqrt w)$ is independent of the choice by oddness
of $\arcsin$, and is holomorphic at $w=0$ by its even series
in $\sqrt w$. It agrees with $\cosh(s\arccos x)$ on $(0,1)$.
For $u=2\arcsin\sqrt w$ we have $\cos u=x$. Since $|\Re u|<\pi$
and $\Re x=\cos(\Re u)\cosh(\Im u)>0$, in fact $|\Re u|<\pi/2$.
Also $R<1/a$ for large $r$. Thus $p$ is holomorphic on $|z|<R$, has real
Taylor coefficients and satisfies
\[
 |p(z)|\le\frac{1-a}{|1-az|}e^{\pi s/2}\qquad (|z|<R).
\]
On $[0,a]$ we have $x(z)\ge1$, so the hyperbolic cosine becomes
an ordinary cosine, and $|p(z)|\le1$. On the other hand
$x(y)=1/2+O(\tau)$ and $(1-a)/(1-ay)=2/3+O(\tau)$. As
$s\tau\le3/\pi$, this gives
\begin{equation}\label{eq:gain-point}
   p(y)^2\asymp e^{2\pi s/3},\qquad
   \frac{p'(y)}{p(y)}\asymp\frac{s}{\tau}.
\end{equation}
The derivative comparison follows by differentiating at $y$, using
$-x'(y)\asymp1/\tau$. The implicit constants are absolute once
$r$ is sufficiently large for the chosen $C_0$.

\paragraph{Positivity above the tangent.}
The function $p$ is positive, increasing and convex on $[a,R']$.
For the convexity of its hyperbolic cosine factor, write
$u=\arccos x(z)\in(0,\pi/2)$ in the interior. Differentiating twice
shows that the required inequality is
\[
 s\coth(su)\ge -\frac{u''}{(u')^2}
     =\cot u+\frac{2\sin u}{C+\cos u}.
\]
Indeed $s\coth(su)\ge1/u$ and $1/u-\cot u\ge u/3$, the latter by
$\sin u-u\cos u=\int_0^u t\sin t\,dt\ge u^2\sin u/3$.
Since $C\to\infty$, these inequalities suffice. The rational factor
is also positive, increasing and convex there. Hence $p^2$ lies
above its tangent
\[
 \ell(z)=p(y)^2+2p(y)p'(y)(z-y)
\]
on $[a,R']$. Since $y-a\asymp\tau$, \eqref{eq:gain-point} implies
$\ell(a)<0$ for large $r$. Thus $f=p^2-\ell$ is nonnegative on
the entire real diameter $[-R',R']$.

\paragraph{Comparison of the two estimates.}
On the boundary circle the mean of $|p|^2$ is at most
\[
 e^{\pi s}\frac{(1-a)^2}{1-a^2(R')^2}=O(\tau e^{\pi s}).
\]
The maximum of $|\ell|$ there is
$O((s/\tau)e^{2\pi s/3})=o(\tau e^{\pi s})$.
Since $1-(R')^{-2}\asymp\tau^2$, Lemma~\ref{lem:disk-squares}
and $L(\ell)\ge p(y)^2$ give, with absolute constants $c_1,c_2>0$,
\[
 L(p^2)\ge c_1 e^{2\pi s/3}-c_2\frac{e^{\pi s}}{r\tau}.
\]
Here $e^{\pi s/3}=r\tau e^{-C_0}$. Choose $C_0$ so large that
$c_2e^{-C_0}\le c_1/2$. Comparing with \eqref{eq:gain-terminal},
\[
 1+\sqrt{\frac{d}{r-2}}\ge L(p^2)
      \gtrsim\frac{r^2}{(\log r)^2},\qquad
 {\displaystyle d\ge c_*\frac{r^5}{(\log r)^4}}
\]
for an absolute $c_*>0$. This contradicts
$r=\lceil K d^{1/5}(\log d)^{4/5}\rceil$ for sufficiently large
fixed $K$ and all sufficiently large $d$.

Enlarging the constant for bounded $d$ gives the claimed bound on
$F(d)$. For $D_k<k^5$ use $\log D_k\le5\log k$ in
$k\le C D_k^{1/5}(\log D_k)^{4/5}$. For $D_k\ge k^5$ the necessary
bound is immediate after adjusting its constant. This proves
Theorem~\ref{thm:heat}.

\subsection{A stronger power from weighted norms}\label{sec:sector-gain}
\begin{theorem}\label{thm:sector-gain}
There exists $\nu>5.38494$ such that $F(d)\le\lceil d^{1/\nu}\rceil$
for all sufficiently large $d$. In particular $D_k\ge k^{5.38494}$
for all sufficiently large $k$.
\end{theorem}

The proof occupies the rest of this section. In the preceding
argument the estimate on each row used one norm for the whole
analytic test. We now integrate resolvents, choosing a different
weighted norm at each point. The contour will balance the growth
of the test against the cost of the row estimate.

\paragraph{Initial and terminal estimates.}
Fix $\nu>1$, to be chosen below. 
Start the proof of Theorem~\ref{thm:heat} again with
$r=\lceil d^{1/\nu}\rceil$ and suppose that a composition has
Schmidt number greater than $r$. All estimates up to
\eqref{eq:initial} apply unchanged because $r$ is a fixed positive
power of $d$ up to rounding. In fact, for every fixed $T>0$,
\begin{equation}\label{eq:sector-start}
                   q(T)\ge e^{-T/2}-o(1).
\end{equation}
To see this, replace the target time $\tau$ by $T$ in the scale
selection, starting the multiples at the second one so that
$t\le d^{-20}$. The number of doublings is still $O((\log d)^{10})$.
To justify squaring even for large fixed $T$, compare at each step
with $q(t)^{2^i}\ge e^{-T/2}-o(1)$ for $0\le i\le j$.
Up to and including the first nonpositive iterate the one-sided
comparison is valid, and the accumulated error is $O_T(j/r)$ by
the same Lipschitz bound. Thus no such iterate occurs.
The doubling loss is $O_T(j/r)$. Combining it with the starting
estimate $1-q(t)\le t(1/2+O((\log d)^{-4}))$ gives
\[
 q(T)\ge e^{-T/2}-O_T\big((\log d)^{-4}+t+(\log d)^{10}/r\big).
\]
This proves \eqref{eq:sector-start}.

Set $H=M^{-1}(M+G)=M^{-1/2}A M^{1/2}$, and put
\[
 \mathcal L(f)=\Tr(M f(H)W)/m=\Tr(T_0f(A)),\qquad
 T_0=M^{1/2}WM^{1/2}/m .
\]
Since $|q(t)|\le1$, integration of \eqref{eq:sector-start} gives
\begin{equation}\label{eq:resolvent-start}
 \mathcal L(v_0)=\int_0^\infty e^{-t}q(t)\,dt
       \ge \tfrac23-o(1),\qquad v_0(z)=(1+z)^{-1}.
\end{equation}
Here one may apply Fatou's lemma along any sequence of violations.
The trace norm argument for \eqref{eq:gain-terminal} also gives
\begin{equation}\label{eq:sector-terminal}
 |\mathcal L(f)|\le (1+\sqrt{d/(r-2)})\sup_{t\ge1}|f(t)|.
\end{equation}

\paragraph{Sampling with a weighted norm.}
For $0<x<1/2$ put $\phi_x=\arcsin(1-2x)$. Write $p=1/(1-x)$ and $\mu_i=m_i/m$. Suppose $B=f(H)$ for a
function real on the spectrum, so $B^*M=MB$. The original row
sampling argument bounds $\mathcal L(f^2)$ below by
$-(r-1)^{-1}\sum_i\mu_i(\sum_j|B_{ij}|)^2$.
Using the operator norm on $\ell_p(\mu)$ gives
\[
 \sum_j|B_{ij}|=\mu_i^{-1}\sum_j\mu_j|B_{ji}|
      \le\mu_i^{-1}\|Be_i\|_p\le\mu_i^{-x}\|B\|_{p\to p}.
\]
As $\sum_i\mu_i^{1-2x}\le d^{2x}$, we have
\begin{equation}\label{eq:sector-sample}
       \mathcal L(f^2)\ge-\frac{d^{2x}}{r-1}\|f(H)\|_{p\to p}^2 .
\end{equation}

\paragraph{The numerical range.}
Write $\Sigma_\phi=\{z\ne0:|\arg z|<\phi\}$. For every vector
$u$ the number
\[
            \sum_i\mu_i |u_i|^{p-2}\bar u_i (Hu)_i
\]
belongs to $\overline{\Sigma}_{\phi_x}$, with zero terms interpreted
by continuity. Indeed the diagonal killing term is nonnegative, and
each edge contributes a nonnegative multiple of
\[
 (|a|^{p-2}\bar a-|b|^{p-2}\bar b)(a-b),
          \qquad a=u_i,\quad b=\sigma_{ij}u_j .
\]
The case $a=b$ contributes zero. Otherwise integrate the
derivative of $z\mapsto |z|^{p-2}\bar z$ along the
line segment from $b$ to $a$. In the radial and tangential coordinates
$\xi,\eta$ of the increment $a-b$, the integrand after multiplication
by that increment equals
\[
 |z|^{p-2}\big((p-1)\xi^2+\eta^2+
                         \mathrm i(p-2)\xi\eta\big).
\]
Its imaginary part is bounded in modulus by
$(2-p)/(2\sqrt{p-1})=\tan\phi_x$ times its real part. The singularity
at zero is integrable since $p>1$. For $\|u\|_p=1$ the functional
$y\mapsto\sum_i\mu_i|u_i|^{p-2}\bar u_i y_i$ has dual norm one
and takes value one at $u$. Evaluating it at $(H-zI)u$ bounds
$\|(H-zI)u\|_p$ below by the distance from $z$ to the closed
sector. Finite dimensionality now gives invertibility and
\begin{equation}\label{eq:sector-resolvent}
 \|(H-zI)^{-1}\|_{p\to p}
 \le\operatorname{dist}(z,\overline{\Sigma}_{\phi_x})^{-1}
       \quad(z\notin\overline{\Sigma}_{\phi_x}).
\end{equation}

\subsection{A contour adapted to the row estimates}

Continue with $H=M^{-1}(M+G)$ and the functional $\mathcal L$.
We will use different exponents $p$ at different points of one
contour. In particular the dimension cost of the row estimate will
vary along the contour. For any matrix $B$ put
\[
 \mathcal N(B)=\left(\sum_i\mu_i
               \left(\sum_j|B_{ij}|\right)^2\right)^{1/2}.
\]
This norm satisfies the triangle inequality. The sampling calculation
gives \[\mathcal L(f^2)\ge-\mathcal N(f(H))^2/(r-1)\] for any function
real on the spectrum. Even if $B$ is complex, the same column estimate
as before gives
\begin{equation}\label{eq:cost}
 \mathcal N(B)\le d^x\|B^\dagger_M\|_{p\to p},
 \qquad B^\dagger_M=M^{-1}B^*M,\qquad p=(1-x)^{-1}.
\end{equation}
Here $\dagger_M$ denotes the weighted adjoint, and the norm on the
right acts on $\ell_p(\mu)$.

Fix a small $\epsilon\in(0,1)$ and set
\[
 w(z)=\frac{z+\epsilon}{1+\epsilon z},\qquad
 \mathcal R_\xi=(\xi I-w(H))^{-1},\qquad
 \omega(\xi)=1-\sin|\arg\xi|\quad (\Re\xi>0).
\]
For $\xi$ in this half-plane but outside $[\epsilon,1/\epsilon]$,
and any fixed $\eta>0$, there is a neighborhood of $\xi$ on
which
\begin{equation}\label{eq:contour-cost}
 \mathcal N(\mathcal R_{\xi'})\le C d^{(\omega(\xi')+\eta)/2}.
\end{equation}
Indeed, $z=w^{-1}(\xi)$ is outside $[0,\infty)$ and $|\arg z|\ge
|\arg\xi|$. The angle comparison follows by subtracting the
arguments of $\xi-\epsilon$ and $1-\epsilon\xi$ in the upper
half-plane and using conjugation in the lower one. Choose
$0<x<1/2$ with $\phi_x<|\arg z|$ and $2x<\omega(\xi)+\eta$.
These inequalities remain strict near $\xi$. Apply \eqref{eq:cost}
and \eqref{eq:sector-resolvent} to
\[
 (\xi I-w(H))^{-1}
   =\frac{\epsilon I+(1+\epsilon z)(H-zI)^{-1}}{\epsilon\xi-1},
\]
whose weighted adjoint is obtained by conjugating the scalar
parameters. On compact subsets the constant in \eqref{eq:contour-cost}
can be chosen uniformly by a finite cover.
In fact the sharper estimate with
\[
 \omega_\epsilon(\xi)=1-\sin\big(\min\{\pi/2,|\arg w^{-1}(\xi)|\}\big)
 \ \le\ \omega(\xi)
\]
in place of $\omega$ holds by choosing $2x$ just above $\omega_\epsilon$.
This cost vanishes for all sufficiently small or large $|\xi|$ because
$w^{-1}(0)=-\epsilon$ and $w^{-1}(\infty)=-1/\epsilon$.

\paragraph{The conformal map.}
Put $\sigma=0.44014553$, and use the measure
\[
 d\lambda(t)=\frac{\mathbf1_{[0,\sigma]}(t)\,dt}{\sqrt{1-t^2}}
                +\arccos(\sigma)\,\delta_\sigma,\qquad
 \Lambda=\int t\,d\lambda(t)=\sigma\arccos\sigma+1-\sqrt{1-\sigma^2}.
\]
Its mass is $\pi/2$. On $\mathcal D=\C\setminus(-\infty,-\sigma^{-2}]$
define
\[
 J_0(v)=\frac1\pi\int \log(1+t^2v)\,d\lambda(t),\quad
 Z(v)=e^{-J_0(v)},\quad
 U(v)=\frac2\pi\int t\arctan(t\sqrt v)\,d\lambda(t).
\]
Use principal branches away from the negative axis.
On $(-\sigma^{-2},0)$, $U$ alone denotes the boundary value from the
upper half-plane. Set $U(0)=0$. The last function
changes sign across $(-\sigma^{-2},0)$, since $\arctan$ is odd
and analytic on the imaginary segment between $-\ii$ and $\ii$.
Thus $U^2$ and $\cosh(sU)$ are holomorphic on $\mathcal D$, including
zero by the Taylor series. Also $B(v)=|\Re U(v)|$ extends continuously
across the segment. Since $\Re\arctan z$ is between $0$ and $\pi/2$
for $\Re z>0$, we have $0\le B(v)\le\Lambda$.

The map $Z$ is one-to-one, with values in the open right half-plane.
In fact $\Im J_0(v)$ has the sign of $\Im v$ and modulus less than
$\pi/2$. In the upper half-plane $\Im J_0'(v)<0$, so integration of
the derivative over a line segment gives injectivity there. Conjugation
and strict real monotonicity give injectivity on the full domain.
The exponential preserves it on this strip. On $(-\sigma^{-2},\infty)$,
$Z$ decreases from infinity to zero, with $Z(0)=1$. Write $V$ for
its inverse on its image. The disk coordinate and inverse are
\[
 u=\frac{\sqrt{1+\sigma^2v}-1}{\sqrt{1+\sigma^2v}+1},\qquad
 v(u)=\frac{4u}{\sigma^2(1-u)^2}.
\]
Put $\xi(u)=Z(v(u))$. For $\rho<1$ sufficiently close to one the
simple contour $\Gamma_\rho=\xi(\{|u|=\rho\})$ surrounds the entire
interval $[\epsilon,1/\epsilon]$.

\paragraph{Balancing the costs on the boundary.}
Fix $0<\beta<\sigma\arccos\sigma$. For any $\eta>0$, uniformly as
$|u|$ approaches one from below, we have
\begin{equation}\label{eq:balance}
 \omega_\epsilon(\xi(u))+\max\{B(v(u)),\beta\}\le\Lambda+\eta .
\end{equation}
Indeed, at a boundary point other than $\pm1$ the limiting value
of $v$ is $-1/h^2$ for some $0<h<\sigma$. From either side of the cut,
\[
 |\arg Z|\ \longrightarrow\ \int_{(h,\sigma]}d\lambda=\arccos h,
 \qquad B\ \longrightarrow\ \int_{(h,\sigma]}t\,d\lambda
                 =\Lambda-1+\sqrt{1-h^2}.
\]
For the first limit, the absolute argument in the logarithm tends to
$\pi$ for $t>h$ and to zero for $t<h$. For the second, the real
part of the arctangent tends to $\pi/2$ for $t>h$ and to zero for
$t<h$, by the logarithmic formula for $\arctan$. Bounded convergence
applies in both cases. The limiting $B$ is at least
$\sigma\arccos\sigma$, and the limiting sum with $\omega$ is $\Lambda$.

At $u=-1$ the atom at $\sigma$ forces $|Z|\to\infty$ since the
remaining real logarithmic integral is bounded above. At $u=1$
we have $|v|\to\infty$ and $Z\to0$. To see the latter uniformly,
write $a=\sqrt{-1/v}$ and use
\[
 \log|1+t^2v|=\log|v|+\log|t-a|+\log|t+a|.
\]
The integrals of the last two terms are bounded below for $a\to0$.
The atom stays away from zero, the continuous density is bounded,
and the integral of the negative part of $\log|t-c|$ over the real
line is at most two for any complex $c$. Near both endpoints
$\omega_\epsilon=0$ and $B\le\Lambda$. This proves
\eqref{eq:balance} by taking convergent subsequences on the closed disk.

\subsection{The exponent from the contour}

For $p>0$ let $J(p)=J_0(p^{-2})$ and $G_0(p)=U(p^{-2})$.
The tail mass $\lambda([t,\sigma])$ equals $\arccos t$ on
$[0,\sigma]$. Integration by parts therefore gives
\begin{align*}
 J(p)&=\frac2\pi\int_0^\sigma\arccos(t)\frac{t}{p^2+t^2}\,dt,\\
 G_0(p)&=\frac2\pi\int_0^\sigma\arccos(t)
              \left(\arctan(t/p)+\frac{pt}{p^2+t^2}\right)dt.
\end{align*}
In particular $J$ is strictly decreasing from infinity to zero.
The equation $J(p_*)=\log 2$ has a unique solution and
$Z(p_*^{-2})=1/2$.

\paragraph{Verification of the exponent.}
Take $\nu_0=5.38494$, $\beta=0.407148515$ and $q=0.21522969$.
Both $J$ and $G_0$ decrease in their positive argument, since
$u\mapsto\arctan u+u/(1+u^2)$ is increasing. We show
\[
 J(q)<\log2-0.000000019,\qquad
 G_0(q)>0.407148515,\qquad \Lambda<0.592851478 .
\]
Hence the solution of $J(p_*)=\log2$ satisfies $p_*<q$, giving
\begin{equation}\label{eq:strict-integrals}
 G_0(p_*)>\beta>\frac{1-1/\nu_0}{2},\qquad
                  \Lambda-\beta<\frac{1}{\nu_0}.
\end{equation}
Also $\beta<\sigma\arccos\sigma$ since $\sigma<1/2$ and
$\sigma\pi/3>\beta$.

Here are rational bounds for reproducing the calculation. Put
$T=\arctan(\sigma/q)$, $z=(\sigma^2-3q^2)/(\sigma^2+5q^2)$,
and $A_n=\int_0^\sigma t^n/(t^2+q^2)\,dt$. Then
$A_0=T/q$, $A_1=\log2+\operatorname{arctanh}z$ and
$A_{n+2}=\sigma^{n+1}/(n+1)-q^2 A_n$. By integration by parts
\[
 B_n=\int_0^\sigma t^n\left(\arctan(t/q)+\frac{qt}{q^2+t^2}\right)dt
 =\frac{\sigma^{n+1}T+nqA_{n+1}}{n+1}.
\]
For $0\le j<12$ set $n_j=2j+1$ and
$c_j=\binom{2j}{j}/(4^j n_j)$. The polynomial
$\sum_j c_jt^{n_j}$ underestimates $\arcsin t$ on $[0,\sigma]$
by at most $E=\sigma^{25}/(1-\sigma^2)<2\cdot10^{-9}$.
Rational substitution yields
\begin{align*}
 J(q)-\log2&\le\operatorname{arctanh}z
              -\tfrac2\pi\sum_j c_j A_{n_j+1},&
         \sum_j c_j A_{n_j+1}&>0.20334317310,\\
 G_0(q)&\ge\sigma T-\tfrac2\pi\left(\sum_j c_j B_{n_j}+E\sigma T\right),&
         \sum_j c_j B_{n_j}&<0.13202469247,\\
 \Lambda&\le\tfrac{\pi\sigma}2-\sum_j c_j\frac{\sigma^{n_j+1}}{n_j+1},&
         \sum_j c_j\frac{\sigma^{n_j+1}}{n_j+1}&>0.09852750418 .
\end{align*}
Here $\Lambda=\int_0^\sigma\arccos(t)\,dt$. These inequalities
give the stated bounds using
$3.14159265358<\pi<3.14159265360$,
$1.11599008168<T<1.11599008171$ and
$\operatorname{arctanh}z<0.12945226512$.
For the first two use the 20- and 21-term alternating arctangent
sums in Machin's formula and $T=\pi/2-\arctan(q/\sigma)$.
For the last use the first 20 terms of the positive series with
tail bounded by $z^{41}/(41(1-z^2))$.

\paragraph{Choice of the tangent point.}
By \eqref{eq:strict-integrals}, choose $\nu>\nu_0$ sufficiently
close to $\nu_0$ and $\eta>0$ so small that
\begin{equation}\label{eq:contour-slack}
        \beta>\frac{1-1/\nu}{2},\qquad
        \Lambda+2\eta-\beta<\frac1\nu .
\end{equation}
For example, $\nu=5.384941$ and $\eta=10^{-8}$ work.
Direct substitution with $\Lambda<0.592851478$ gives strict
margins larger than $4\cdot10^{-8}$ and $7\cdot10^{-8}$,
respectively. Suppose that along a sequence $d\to\infty$ there are products of
Schmidt number greater than $r=\lceil d^{1/\nu}\rceil$.
Use the preceding walk, sampling and trace arguments with this $r$.
On $v\ge0$, $Z(v)$ decreases from one to zero and $U(v)$ increases
strictly from zero to $\Lambda$. There is a fixed $\xi_*\in(1/2,1)$
such that $U(V(\xi_*))=\beta$, because the corresponding
value at $1/2$ is $G_0(p_*)>\beta$. Fix $\epsilon>0$ small enough
that $w(1/2)<\xi_*$, and set $y=w^{-1}(\xi_*)\in(1/2,1)$.
Fix $\rho<1$ sufficiently close to one that $\Gamma=\Gamma_\rho$
encloses $[\epsilon,1/\epsilon]$ and \eqref{eq:balance} holds on
$|u|=\rho$.

For $s=\tfrac12\log d$ define
\[
 h_s(\xi)=\cosh\big(sU(V(\xi))\big),\qquad
 \mathcal V(\xi)=\frac{1-\epsilon\xi}{(1-\epsilon)(1+\xi)},\qquad
 \mathcal P_s(z)=h_s(w(z)).
\]
Thus $\mathcal V(w(z))=v_0(z)=1/(1+z)$. On $1\le\xi\le1/\epsilon$
the inverse $V(\xi)$ is nonpositive, so $U$ is purely
imaginary there and $|\mathcal P_s(t)|\le1$ for $t\ge1$. At the chosen point
$\mathcal P_s(y)^2=\cosh^2(s\beta)\ge d^\beta/4$.

\paragraph{Convexity on the real interval.}
Let $\ell$ be the affine tangent to $h_s(\xi)^2$ as a function of
$\mathcal V(\xi)$ at $\xi_*$, and set
\[
                       f(\xi)=h_s(\xi)^2-\ell(\mathcal V(\xi)).
\]
We show that $f$ is nonnegative on the real interval in the closed
contour for all large $d$. On its part $\xi\le1$ view
$D=U(V(\xi))^2$ as a function of $\mathcal V(\xi)$. This is a smooth
nonnegative function with strictly positive derivative. Indeed
$U'(v)>0$ for $v>0$, while $Z'(v)<0$ and $\mathcal V'(\xi)<0$.
At $v=0$ we have
\[
 U(v)=c_0\sqrt v+O(v^{3/2}),\quad
 Z(v)=1-c_0v/2+O(v^2),\qquad
 c_0=\frac2\pi\int t^2\,d\lambda(t)>0 ,
\]
so $D'$ remains strictly positive there. Write
$b_s(t)=\cosh^2(s\sqrt t)$ for $t\ge0$. With $u=2s\sqrt t$,
\[
 \frac{b_s''(t)}{b_s'(t)}
   =2s^2\frac{u\coth u-1}{u^2}\gtrsim\frac{s^2}{1+u}.
\]
The bound follows from positivity, continuity at zero and the
asymptotics at infinity. Thus the ratio tends to infinity uniformly
for $0\le t\le\Lambda^2$. Since $D'$ is bounded below and $D''$
bounded on the fixed compact interval, $b_s(D)$ is strictly convex
there for large $s$. It lies above $\ell$. The slope of $\ell$ is
positive and comparable to $s d^\beta$, by evaluating the derivative
at $D=\beta^2$. Its value at $\mathcal V(\xi_*)=v_0(y)>1/2$ is
$\cosh^2(s\beta)=O(d^\beta)$, so $\ell$ is negative for $\mathcal V\le1/2$
when $d$ is large. This proves the claim also for $\xi\ge1$.

\paragraph{Two squares with pointwise boundary control.}
There exist functions $g_1,g_2$ holomorphic inside $\Gamma$ and
continuous up to $\Gamma$, real on the real interval, with
\begin{equation}\label{eq:pointwise-squares}
 f=g_1^2+g_2^2,\qquad |g_j(\xi)|^2\le|f(\xi)|
             \quad(\xi\in\Gamma,\ j=1,2).
\end{equation}
To see this, pull $f$ back to the disk parametrizing $\Gamma$ by
the conjugation-symmetric conformal map, and denote the result by
$F$. It is holomorphic near the closed disk. For
$h^\#(z)=\overline{h(\bar z)}$, form a finite Blaschke product $B_0$
on that disk using half the multiplicity of each real interior zero
and one member of each conjugate pair of nonreal interior zeros
with multiplicity. The quotient $F/(B_0 B_0^\#)$ is zero-free
in the open disk and positive on the real diameter, so its analytic
square root $h$ may be chosen real there. It extends continuously
to the circle, by local continuation at nonzeros and by assigning
value zero at boundary zeros. Now $g=B_0h$ satisfies
$gg^\#=F$ and $|g|^2=|g^\#|^2=|F|$ on the circle. Transporting
$(g+g^\#)/2$ and $(g-g^\#)/(2\ii)$ back gives
\eqref{eq:pointwise-squares}.

For $\xi=Z(v)$ on $\Gamma$ we have $|h_s(\xi)|^2\le d^{B(v)}$,
and $|\ell(\mathcal V(\xi))|\le C(\log d)d^\beta$ by compactness.
Cauchy's formula applied to $w(H)$ now gives
\begin{align*}
 \mathcal N(g_j(w(H)))
 &\le \frac1{2\pi}\int_\Gamma
      |g_j(\xi)|\,\mathcal N(\mathcal R_\xi)\,|d\xi|\\
 &\le C\sqrt{\log d}\,
    \max_{\xi=Z(v)\in\Gamma}
      d^{(\max\{B(v),\beta\}+\omega_\epsilon(\xi)+\eta)/2}
 \le C\sqrt{\log d}\,d^{(\Lambda+2\eta)/2}.
\end{align*}
We used the sharpened \eqref{eq:contour-cost} and \eqref{eq:balance}.
Cauchy's formula for functions continuous up to this contour also
follows by taking the limit from smaller concentric circles in the
parametrizing disk.

\paragraph{Conclusion.}
The functions $g_j\circ w$ are real on the spectrum of $H$. By row
sampling and \eqref{eq:pointwise-squares},
\[
 \mathcal L(\mathcal P_s^2)\ge
   \mathcal L(\ell\circ v_0)
       -C\frac{(\log d)d^{\Lambda+2\eta}}{r-1}.
\]
By \eqref{eq:resolvent-start}, $\mathcal L(v_0)\ge v_0(y)$ for
large $d$, since $y>1/2$. The tangent has positive slope and
$\mathcal L(1)=1$, so $\mathcal L(\ell\circ v_0)\ge d^\beta/4$.
The error is $o(d^\beta)$ by \eqref{eq:contour-slack}. On the
other hand \eqref{eq:sector-terminal} gives
\[
 \mathcal L(\mathcal P_s^2)\le1+\sqrt{d/(r-2)}
        =O\big(d^{(1-1/\nu)/2}\big)=o(d^\beta),
\]
a contradiction. Thus eventually $F(d)\le\lceil d^{1/\nu}\rceil$.
Since $F(D_k)=k$ and $D_k\to\infty$, this yields
$D_k>(k-1)^\nu$ for all sufficiently large $k$. In fact,
$(k-1)^\nu/k^{\nu_0}=k^{\nu-\nu_0}(1-1/k)^\nu\to\infty$.
This proves
\[
                    \boxed{D_k\ge k^{5.38494}}
                 \qquad\text{for all sufficiently large }k.
\]

\secx{An explicit dimension for every target}\label{sec:explicit}
Put $r=k-1\ge1$, $j=\lceil\log_2 r\rceil$ and $M=8r$.
We use either row of the following table. The maximum degree is
$\Delta$, the number of original vertices is $n=2^h$, and $L$ is
the walk cutoff.
\[
\begin{array}{c|cc|ccc|ccc}
 \Delta & h & L & u/M & v & \eta & C & x & \xi'\\ \hline
 5  &128+9j&56+4j& 9+5j/8 &9& 10^{-3} &2.4&0.83&0.1173\\
 33 &110+11j&18+2j& 6+5j/8 &11& 10^{-2} &1.5&0.672&0
\end{array}
\]
We will prove the finite bound
\begin{equation}\label{eq:two-bounds}
 D_k\le\min\left\{
 (6+15h_5/2)2^{h_5},\ (34+99h_{33}/2)2^{h_{33}}\right\},
 \qquad h_\Delta=h\text{ in row }\Delta.
\end{equation}

\subsection{Exploring balls in a random pairing}
Write $a=\Delta-1$. Pair $\Delta n$ half-edges uniformly.
Start at $s$ distinct roots and explore in breadth-first order,
exposing all edges incident to vertices at distance less than $L/2$
from the roots. At most
\[
         R=\frac{\Delta s}{\Delta-2}(a^{L/2}-1)
\]
pairs are exposed. Call a step a collision if the partner is at an
already discovered vertex. After $i$ steps there are at most
$\Delta s+(\Delta-2)i$ unpaired half-edges at discovered vertices.
Thus the sum of deterministic upper bounds on successive conditional
collision probabilities is at most
\[
 \mu=\frac{\Delta s R+(\Delta-2)R^2/2}{\Delta n-2R}
   \le \frac{1.01\Delta}{2(\Delta-2)}\frac{s^2 a^L}{n}.
\]
Indeed $2R/(\Delta n)\le1/101$ in both rows for $s\le M\le8\cdot2^j$,
by substitution. The probability of at least $b$ collisions is at most
$\mu^b/b!$ by summing over $b$ specified steps and iterating the
conditional bounds. The probability for any set of $s$ roots is
therefore at most
\begin{equation}\label{eq:collision}
             n^s\left(\frac{C s^2 a^L}{n b}\right)^b ,
\end{equation}
where $C$ exceeds $1.01\exp(1)\Delta/(2(\Delta-2))$.

Use $(s,b)=(M,u)$. For degree five the base in parentheses in
\eqref{eq:collision} is at most $2^{-16}(19.2/9)<2^{-14.8}$.
The base-two logarithm of the probability is therefore at most
$M(128+9j-14.8(9+5j/8))\le -5M$. For degree $33$ the base
is at most $2^{-19}$ and the logarithm at most
$M(110+11j-19(6+5j/8))\le-4M$.

\paragraph{Deleting excess paths.}
The probability of containing $e\le L+1$ designated pairs of
half-edges is at most $2(\Delta n)^{-e}$, since the logarithm of
the correction is at most $2(L+1)^2/(\Delta n)<\log 2$.
Counting a cycle of length $i$ by at most
$n^i(\Delta a)^i$ choices of vertices and half-edges gives expected
count at most $2a^i$, also covering loops and double edges.
Delete one edge per cycle of length at most $L+1$.

Write $C_{ij}$ for the collision count of the original exploration
from two distinct roots $i,j$. In the graph after cycle deletion
there are at most $C_{ij}$ simple paths between them of length at
most $L$. Indeed all these paths were explored. When they exist,
their union has cycle rank at most $C_{ij}-1$, since identifying
the roots adds one cycle and the exploration with roots identified
has cycle rank $C_{ij}$. To bound the number of paths by one plus
this rank, split each path into two halves of lengths differing by at
most one. Each half is the unique shortest path to the chosen middle
vertex by girth, since $2\lceil L/2\rceil\le L+1$. The unions of
the halves from each root form two trees. Two middle vertices in
one component of their intersection give the same original path.
Indeed, the symmetric difference of their halves in either tree
is the unique path joining those middle vertices in the intersection.
The number of components of the intersection equals one plus the
cycle rank of the union by counting edges and vertices. Put $P=v-1$. Process the unordered pairs in any order,
deleting one edge on a remaining short path whenever the pair still
has more than $P$ such paths. This costs at most $(C_{ij}-P)_+$
deletions at this pair, and cannot create any paths.

We record the probability estimates explicitly. Write
\[
 \mu_s=\frac{1.001\Delta}{2(\Delta-2)}\frac{s^2a^L}{n}.
\]
In both rows $2R/(\Delta n)\le1/1001$, so this sharpens the earlier
bound on $\mu$. As $\mu_2/(v+1)<1/2$,
\[
 \E(C_{ij}-P)_+\le\sum_{l\ge v}\frac{\mu_2^l}{l!}
                     \le2\frac{\mu_2^v}{v!}.
\]
The expected total deletion count divided by $n$ is at most
\begin{equation}\label{eq:discard}
 \frac{2a^{L+2}}{(a-1)n}+\frac{n\mu_2^v}{v!}<\eta/2.
\end{equation}
For the strict inequality substitute $j=0$. The first term then
halves at each step, and the second stays constant since $v$
is the slope of $h$ and $\mu_2$ halves. The bound for $2R/(\Delta n)$
using $s\le8\cdot 2^j$ is also largest at zero.
By Markov's inequality and the collision estimate for $M$ roots,
there is a pairing with all required properties and at most $\eta n$
deletions. The resulting simple graph $G$ has girth greater than
$L+1$, at most $P$ short paths per distinct pair and
$m\ge(\Delta/2-\eta)n$ edges.

\subsection{Controlling the union of short paths}
For any $M$ roots let $K$ be their union with all simple paths of
length at most $L$ between them in $G$. The exploration before
deletion contains all these paths, since each edge has an endpoint
at distance less than $L/2$ from a root. The initial exploration
has $|E|-|V|+M$ equal to its collision count. In passing to $K$
this quantity cannot increase. Indeed, identifying the roots to a
single vertex makes both graphs connected, and the quantity is the
cycle rank after identification. Consequently
$q=|E(K)|-|V(K)|+M<u$. Only roots can have degree below two in $K$.
Writing $d_i$ for the degrees in $K$, the degree sum gives
\[
         \sum_i|d_i-2|
          =2q-2M+2\sum_i(2-d_i)_+\le 2q+2M .
\]
More precisely, after omitting isolated vertices,
\begin{equation}\label{eq:branch-finite}
              \sum_{i:d_i>0}|d_i-2|\le2q ,
\end{equation}
since degree-one and isolated vertices together number at most $M$.

\paragraph{A weighted walk sum.}
Choose a signed adjacency matrix $S\succeq-2\sqrt a I$ as in
Section~\ref{sec:growth}. The same universal cover bound follows
by replacing $\sqrt 2$ by $\sqrt a$ in the parent-child inequality.
Use the walk notation of that section and denote the cutoff-$l$
sum by $T_{K,l}(z)$. For $0<z<1$ set
\[
 \widehat T_K(z)=\frac{1-z^2}{1-z^{2L}}
               \sum_{l=1}^L z^{2(L-l)}T_{K,l}(z).
\]
The weights sum to one. In the product with $Q_K(z)$ these weights
cancel the interior error terms at vertices of degree two.
In fact, abbreviating $B_i=B_i(K)$, the transposed walk recurrence (reversal preserves signs) gives
\begin{align*}
 T_{K,l}(z)Q_K(z)-I
 &=\frac{(-z)^l}{1-z^2}\big(zB_{l+1}+z^2 B_l(D_K-I)\big),\\
 \widehat T_K(z)Q_K(z)-I
 &=\frac{z^{L+1}}{1-z^{2L}}\left(
     (-1)^L B_{L+1}-z^L B_1(D_K-I)
   +\sum_{i=2}^L (-1)^i z^{L+1-i}B_i(D_K-2I)\right).
\end{align*}
By \eqref{eq:branch-finite} the absolute row sums of the last sum
are at most $2uPz$, counting all paths to each terminal vertex
over all permitted lengths. The rows of $B_{L+1}$ have absolute
sum at most $\Delta+2uP$. Indeed from a given starting vertex
there are at most $\Delta$ first steps. At each subsequent step
each current path ending at $i$ has at most $(d_i-2)_+$ choices
beyond its first possible continuation. Over all lengths through $L$
there are at most $P$ paths to $i$, since nonbacktracking walks of
these lengths are simple. This proves the bound.

Consequently the spectral radius of the product error is at most
\begin{equation}\label{eq:weighted-error}
 E(z)=\frac{z^{L+1}}{1-z^{2L}}
       \big(\Delta+\Delta a z^L+2uP(1+z)\big).
\end{equation}
The bound increases on $[0,x]$ and $\widehat T_K(0)=I$ by continuity.
When $E(x)<1$, the product stays invertible, hence $Q_K(z)$ stays
positive definite. The error is similar to the Hermitian matrix
$Q_K(z)^{1/2}\widehat T_K(z)Q_K(z)^{1/2}-I$, whose norm equals
its spectral radius. As in \eqref{eq:growth-sandwich}, this yields
\[
 (1-E(z))Q_K(z)^{-1}\preceq\widehat T_K(z)
                     \preceq(1+E(z))Q_K(z)^{-1}.
\]
The weighted sums on $G$ and $K$ agree on the chosen roots.

\subsection{Checking the two degree bounds}
In the degree-five row set $y=1/(4x)$. The bounds from
\eqref{eq:weighted-error} are
\[
 E(x)<0.054,\quad E(y)<10^{-5}\qquad(\Delta=5),\qquad
 E(x)<0.98\qquad(\Delta=33).
\]
Here are precise finite checks. In the first row substitute
$u=(72+5j)2^j$, an upper bound, and replace $\Delta+\Delta a z^L$
by $6$ and $1-z^{2L}$ by $1-z^{112}$. In the second row substitute
$u=(48+5j)2^j$, $34$ and $1-z^{36}$ respectively.
The maxima of these upper bounds for $0\le j\le64$ occur at
$j=5,0,0$ in the order displayed, as may be checked by rational
arithmetic. They decrease thereafter. Indeed write
$u\le (a_0+a_1j)2^j$ and $L=L_0+lj$. The part proportional to
$uP$ has successive ratio bounded for $j\ge64$ by
\[
 2x^l \left(1+\frac{a_1}{a_0+64a_1}\right)
       <1,
\]
since $P=v-1$ is constant in each row.

For $\Delta=5$ put $\xi=y(1-x^2)/(x(1-y^2))$.
The identity
\[
 Q_K(y)-\xi Q_K(x)=\frac{y(x-y)}{1-y^2}(5I-D_K)\succeq0
\]
follows from $xy=1/4$. Since $(1-0.054)\xi>(1+10^{-5})\xi'$,
the preceding sandwich estimates give
\[
 H=\frac{\widehat T_G(x)-\xi'\widehat T_G(y)}{1-\xi'}
\]
positive on every set of at most $M$ coordinates. Its edge
parameter is $\rho=(x-\xi'y)/(1-\xi')>0.90026$.
For $\Delta=33$ use $H=\widehat T_G(x)$ with $\rho=x$.

In both cases $H$ has diagonal one and edge entries $-\rho S_{ij}$
by girth. Taking $B=2\sqrt a I+S$ gives
\[
      \Tr(HU(B))\le n\big(2\sqrt a+(\Delta/2-\eta)(2-4\rho)\big)<0.
\]
Applying Theorem~\ref{thm:track} yields
$D_k\le n+(2+3h)m\le(1+\Delta+3\Delta h/2)2^h$,
proving \eqref{eq:two-bounds}.

\subsection{Smaller dimensions for the first targets}
For $1\le j\le8$ we can improve further using the table below.
Apply the previous proof at $r=2^j$, so that $M=8\cdot2^j$.
The result then holds for all smaller $r$ as well. Take $\xi'=0$
throughout and use $H=\widehat T_G(x)$.
\[
\begin{array}{c|rrr|rrr|r|r}
 j & \Delta & L & h & 10^4\eta &u&v&10^6x& e_j\\\hline
 1&44&14&103&461&66&4&649346&116\\
 2&41&16&115&777&135&4&654845&128\\
 3&49&18&127&162&350&5&641486&141\\
 4&45&20&139&7&691&5&647411&153\\
 5&43&22&150&60&1448&5&650757&164\\
 6&41&24&161&167&2987&5&654384&175\\
 7&35&28&172&65&7635&6&666661&186\\
 8&34&30&183&20&15412&6&668978&197
\end{array}
\]
Here are the precise substitutions required. In each row
$2R/(\Delta n)<1/1001$, $2(L+1)^2/(\Delta n)<1/2$,
$\mu_2/(v+1)<1/2$ and \eqref{eq:discard} holds. For the $M$-root
event, keep the factorials in the probability estimate. The bound
on the probability that some set has at least $u$ collisions is
\[
          \frac{n^M\mu_M^u}{M!\,u!}<1/4 .
\]
Keep $q\le u-1$ in \eqref{eq:branch-finite}. In the row estimate
for $B_{L+1}$, a walk through length $L$ cannot return to its
starting vertex $i$ by girth. Its initial choices are at most
$2+(d_i-2)_+$, so charging the excess at $i$ as well gives a
row bound $2+2(u-1)P$. Thus the following two rational checks
give local positivity and the strict trace inequality, respectively,
\[
 \frac{x^{L+1}}{1-x^{2L}}\big(2+\Delta a x^L+2(u-1)(v-1)(1+x)\big)<1,
 \qquad
 (\Delta/2-\eta)^2(4x-2)^2>4a .
\]
All the displayed checks are direct integer comparisons after
clearing denominators. The resulting bound for each row is
\[
 D_{2^j+1}\le(1+\Delta+3\Delta h/2)2^h<2^{e_j}.
\]
In particular $D_3\le 6843\cdot 2^{103}<2^{116}$. For arbitrary $r\ge2$ the table
gives $D_{r+1}\le r^{116}$ through $j=8$ since $r\ge2^{j-1}+1$.
For $j\ge9$ the degree-$33$ bound is below $2^{116(j-1)}$ at
$j=9$ and grows by a factor less than $2^{12}$ per step.
Thus for $d\ge2^{116}$, taking $r=\lfloor d^{1/116}\rfloor$
gives $F(d)\ge r+1>d^{1/116}$. For $22\,950\le d<2^{116}$ use
Theorem~\ref{thm:time}.

\paragraph{Small target values.}
For convenience, write $D_k\in[l_k,u_k]$. We obtain
\[
\begin{array}{c|rrrrrrrrr}
 k&2&3&4&5&6&7&8&9&10\\\hline
 l_k&4&12&14&17&22&26&31&36&41\\
 u_k&22\,950&2^{116}&2^{128}&2^{128}&2^{141}&2^{141}&2^{141}&2^{141}&2^{153}
\end{array}
\]
All powers of two in this table are strict upper bounds.
For $k\ge5$ the row of necessary dimensions is obtained by
testing integers $d\ge k+9$ in \eqref{eq:extended-pivot}.
For instance $k=5$ gives $n=d-2$ and the first admissible value
is $d=17$. The sufficient dimensions use monotonicity within
each group of targets. At $k=2$ the proof supplies one entangled
composition in the indicated dimension. It leaves open whether any
composition there has Schmidt number greater than two.

\subsection{Proof of the growth bounds and dimension thresholds}

\begin{proof}[Proof of Theorem~\ref{thm:intro-growth}]
Theorem~\ref{thm:long} gives the lower bound with real channels
invariant under input and output transposition separately. For any
sufficiently large $d$, apply that theorem at $d'=\lfloor d/3\rfloor$.
Proposition~\ref{gr:bistoch} makes both channels bistochastic on
$M_{3d'}$ while preserving the two transpose identities, reality and
the exact product Schmidt number. Extend by complete dephasing as in
Proposition~\ref{prop:interlace}. Since $d'/\log d'$ is comparable to
$d/\log d$, the resulting lower bound has the required form.

Theorem~\ref{thm:sector-gain} gives
$F(d)\le\lceil d^{1/\nu}\rceil$ for some $\nu>5.38494$ and all
sufficiently large $d$. This implies the stated upper bound.
No reality or unitality constraint was used in that estimate.
\end{proof}

\begin{corollary}\label{cor:thresholds}
For every $k\ge2$ the threshold $D_k$ is finite. One has
\[
 4\le D_2\le22\,950,\qquad
 12\le D_3\le6843\cdot2^{103}<2^{116}.
\]
There are absolute constants $c_0,C_0>0$ such that
\[
 c_0 k^{5.38494}\le D_k\le C_0 k^{100000/14737}\log k
 \qquad (k\ge2).
\]
Every $d\ge D_k$ admits a pair with product Schmidt number exactly $k$.
\end{corollary}
\begin{proof}
The first lower bounds follow from Theorems~\ref{thm:matching}
and~\ref{thm:nine}. The upper bounds follow from
Theorem~\ref{thm:time} and the first row of the preceding
small-target construction. For growing $k$, use
$k=F(D_k)$ in the upper estimate of Theorem~\ref{thm:intro-growth}.
For the reverse estimate put $a=14737/100000$ and take
$d=\lceil C k^{1/a}\log k\rceil$. Then
$\log d\sim a^{-1}\log k$, so the lower estimate exceeds $k$
for all sufficiently large $k$ if $C$ is large enough. Adjust both
constants over the remaining finite range, using \eqref{eq:two-bounds}.
The last assertion follows by extension from $D_k$ as in
Proposition~\ref{prop:interlace}.
\end{proof}

\secx{Conclusions and open problems}\label{sec:discussion}
The counterexamples exploit a feature specific to composition. For a
fixed coherence block one can vary the populations far enough to
change which decompositions of the whole Choi matrix are possible.
The graph supplies a negative pairing. The order on the coordinates
turns that pairing into a test of Schmidt rank. Theorem~\ref{thm:intro-ranges}
shows why an argument using the two ranges alone cannot do the same job.

\paragraph{The first dimension.}
The interval $4\le D_2\le22\,950$ is wide. The matching bound
gives $F(4)\le2$. By Theorem~\ref{sq:main} and
Corollary~\ref{mx:cor:dir-real}, an example in dimension four would
require different actions on the diagonal and at least one channel
with nonreal coefficients in the common basis. On the construction
side, the largest contribution to the present dimension is the
$18\,470$ line coordinates. Shorter paths preserving the order
constraints of Section~\ref{sec:time} would directly improve the
upper bound.

\paragraph{The same channel twice.}
Writing $F_{\rm sq}(d)=\max_{\Phi\in\Dcal_d}\SN(J(\Phi^2))$,
Theorem~\ref{sq:main} gives $F_{\rm sq}(d)=1$ for $d\le5$.
The population variation used in Section~\ref{sec:track} changes one
factor while fixing the other. It leaves open whether $F_{\rm sq}(d)$
ever exceeds one.

\paragraph{The growth exponent.}
Our estimates imply
\[
 0.14737\le\liminf_{d\to\infty}\frac{\log F(d)}{\log d}
 \le\limsup_{d\to\infty}\frac{\log F(d)}{\log d}
 \le\frac1{5.38494}.
\]
It would be interesting to decide whether the two limits agree.
The local positivity condition occurs in both directions. A sharper
estimate on the largest order of local positivity compatible with
a negative trace pairing could improve the bounds independently of
the dimension cost of arranging the paths.

\clearpage
\appendix

\secx{Orders and incidence times for the finite counterexample}\label{sec:list}

Use representatives $0,\ldots,12$ of $\mathbb F_{13}$.
Encode a point $(x,u)$ by $13x+u$. Below are the $160$ retained
point codes in order, with the first at position zero.
\begingroup\small
\begin{verbatim}
 40   3 113  73  34  50  70 114  97  93 138  95   4  56  71 155 109
159 139 103 146  27  44  76 147  82  14   1 154  29  38 101  57 112
 61  84  58 160 127 134  36   8  26 119 102 131  67  16 163   6 106
135 142 120  89  48  77  85  10 145  88  68  13 164  62 153  41 133
 52  20  72 141  96 168  17 162  35   5  45  28  81  42  79  53  65
 78  64 137  80  32 151  94   9  99  98 144  55  30 121 149 167 107
104  15  25 122 110 117 111 116   0  31   7  49 118  59  33 158  46
152  12  37 126 105 132 157 123 124  63 143 140  18  21 156  11  86
 87  75  91 100 150 148   2 165  74  43  23  24  19 130 129  90  54
136  47  69 166  60  83  39
\end{verbatim}
\endgroup
Encode a line $(y,v)$ by $13y+v$ and a vertical line $V_x$
by $169+x$. The next array gives the \emph{rank} of each line,
indexed by its code from $0$ to $181$.
\begingroup\small
\begin{verbatim}
144 157 148 152  32 127 125  24  81  13  57 106  37  33  72  87  47
 23 181 115   6 108  27 130 167  61  69  63  18  29   7 129 126 111
 48 179 166  80  19  70  25 176 110 164  26 122 177  82  84  52 147
 49 136 180 133   2 163 172  40  65  59  21  16  51 175 161  53  10
 83  86  68  74  94  44 120  22  78  89  42  79  85 171  91 158 128
 41 151  92  28  99 121 169 102  39  12 149  66 178 123  88  45  67
113 101 145 116 131  30  55  17  90  73 109  43 107  54  14  15 155
 93  35 139 138  11 114 112 153 100 119  95  58  71  31 104 103   3
156 137 132 118  36  64 150   5  96  76 135 140 173 159 174 134   4
124 146 143  60 105 154 170  77  20  97   0 160 142  38  50  56 162
 46 141   9  62 117  75 168  98   8  34   1 165
\end{verbatim}
\endgroup

For each retained point $(x,u)$ at position $a$, look up the
ranks of the lines of codes $13y+((xy-u)\bmod 13)$,
$0\le y\le12$, and $169+x$. This gives the fourteen ranks $i$
for which $a\sim i$.

For each line rank $i$ list its incident positions $a$ in increasing
order. The first incidence has $T_{ai}=1$. The word for rank $i$
on the next page gives the successive positive differences between
times in this list. The last time is $L_i$. For example,
the word of rank zero gives the times
\[
  1, 2, 16, 24, 27, 47, 51, 56, 61, 82, 96.
\]
The orders and differences were found by a search. The displayed
integers suffice for verification without repeating the search.

\clearpage
\subsection*{Successive differences of incidence times}
Read the words from left to right in successive rows, starting at
rank zero. Each symbol denotes its integer position, starting at zero,
in the following alphabet.
\begin{center}
\texttt{0123456789ABCDEFGHIJKLMNOPQRSTUVWXYZabcde}
\end{center}
\begingroup\small
\begin{verbatim}
1E83K455LE   544J5G53F682 6I33634H8B6E 5E42N1C4G45  5G6I4B38E5E7
A47IB5H62I6  D2E65743UAB  2D85D2GB5E65 68Q636641F   4CL893K6I86
BCAH97138H3F D679A9BA8AD3 44MC928H333  239383LG2Q9  1CB644F5B
BF8727G3C32  1L3I43377BCC 6B45J6GB6473 CCB463CR8543 2957AC79H68
8EF453C39O6  3397EJ6H3591 D3F5197L1H7  5D538DD67    5G1AH4976EF6
DPG455597AA  E96I6A87B65  5I4A3JC48AAA 6CS1744D5R4  A653B568C35J
EB686N3DB7C  A3IE2488B638 BCEFCI4A442  6A363N63ABA6 6F753B5BN5E4
AN4CB979B73  A4I47479EG2  F63DM2AC93   E394FIBI93A6 7AB433659J74
54RA3D48H79  7K43KG7F433  797A59K6AEE6 6T3D7355AH9  8365B9C389
63B469JIL8   FC74J2J3A33  5AD9G453OB5A 5978585D253D 777875C7754F
55C8QAE3635  9E36IDAO3353 6OE897I83A5  HBA9B35A75C8 6I867T93D5A2
4ED3C6D794B7 B738F3K829D7 D48E676A3855 34IG8B86E825 39894BKE85
57EF47K55484 91A335DBE8K9 D43I5B48DBG6 44F6M7C6D594 944745379H
1355C4L45B7J A8836F6C3A96 54F5E4P86G54 86A9E8O33M23 88332458DB6
727K44C5HD4  2R9A7H54A5   A4O53J47AL5  5555EF49486M DD439D766455
9D45E544R3B7 745END963C   F4FH3AB777G3 528HKO3367   II39AH647357
39I68771N68A 868EF4J6E8E  B43P95GC5565 43P5GEABB    336899EH8E9H
E56I6I3I3C   347895KA3434 ABDE9K3A76D4 8BJFB759C5H  45E5J5N5C592
C43D5G74F462 6A13D3HE79A  8DF5I954GB57 ANCAB4B45C3  4F7997P95G55
76L5797E8C5  487G45H7M44D CDAB3369675  68CDU3433B   53Q5HE93838
54FEENF2E1B  73C67GCL45A5 I814Q5AD3D8  5F7664DWA    579MAJAB65E5
4B4C3GG58A9  M448698BA7DA 1O4A39H5MC65 3B4DFH937A97 9P4A535P896
54194735859  P3983F8ND8   4B2ED3BDFA9  655MF6936IC  N45N353B42AF
A44E18I3B47  57G866F6168  587G858BU7A  B7B35AOCC945 3HEE856D9G45
55CFA4Q5643  3568B9455678 7F14J7BCL36  8P4984D6CF5C 754634a9ID
893D5C44248A BB8RD8K444   37H6GI3N4E4  361JI378921  6F58DDF9DB6
3KQ3DC44DA3  3554L22MAK93 3357954A8955 BI5K6A8F33   98AA14A65JA
57595584G767 5L68C5F84L3  D7353LF738DA AA63855A3A   94977O359D3C
4784744455A5 E7283M397B55 39EA649789   884R3BCB3A3  F5B1B53D4589
6E7KQ2A364   4J1D6CE856F  3JE5B8CB9993 E5BACKD669   4L54Q48B84D7
5C59ER5F5566 584333B93D33 H62F253SD679 4479I3466P9  4K3I4IAC4984
8B37I8C7A97E 3293R5AGA5I3 49F4CAB48K3  8434A9S43Q1  8F3AQGD4364
4FBG53353MD9 5BC643O47366 9BB69DBE3797 6641H443I5G  733BN53794O9
F8B74HD778A  94PJ4B77343  BA84CII4544  336A9ID43Q1  68DC55JM62
1788A7K6B5I  7745267JK88  934353W3A443 46D47A3H3O87 3543634GA9CC
8ASA57C6D55  6DL3B39G5756 BA2B49X41    5C6C515K55F  6W175E5335D
626FA4T33H2  4I453K33813
\end{verbatim}
\endgroup
There are $182$ words containing $2\,058$ symbols in total.
Their decoded differences sum to $18\,288$. Adding one for
each line gives $\sum_i L_i=18\,470$.

\clearpage
\secx{Equal actions on diagonal matrices}\label{sq:sec:common}

The construction uses two different actions on diagonal matrices.
Here we prove a restriction on possible counterexamples in small
dimensions by pairing two decompositions of the output coherences.

\begin{theorem}[Common populations]\label{sq:main}
Suppose $\Phi=\Phi_{A,B,C}$ and $\Psi=\Phi_{A,E,F}$ are PPT DOC maps
on $M_d(\C)$ in the same basis, with $d\le5$. Then $\Psi\circ\Phi$ is
entanglement breaking. In particular, every PPT DOC map in these
dimensions has an entanglement-breaking square.
\end{theorem}

\subsection{From matching moduli to separability}\label{sq:sec:moduli}
We first give a criterion for a DOC triple $(P,U,V)$. All random
vectors in this proof take finitely many values. Put $M(Z)=\E ZZ^*$.

\begin{lemma}\label{sq:assembly}
Suppose $P=\sum_k p^k(s^k)^{\mathsf T}$ with $p^k,s^k\ge0$. For each
$k$ suppose there are random vectors $Z^k,W^k$ with
\begin{equation}\label{sq:budget}
 |Z^k_i|=|W^k_i|\quad\text{in every outcome},\qquad
 \E|Z_i^k|^2\le p_i^ks_i^k.
\end{equation}
If $\sum_k M(Z^k)$ and $\sum_k M(W^k)$ agree with $U,V$, respectively,
off the diagonal, then $\Phi_{P,U,V}$ is EB.
\end{lemma}
\begin{proof}
Fix $k$ and suppress its superscript. Put
$\rho_i=|Z_i|/\sqrt{p_i s_i}$ if $p_i s_i>0$, and $\rho_i=0$ otherwise.
At a zero denominator, both random entries vanish by \eqref{sq:budget}.
In every outcome choose $\xi,\eta$ satisfying
\[
 |\xi_i|^2=p_i\rho_i,\quad |\eta_i|^2=s_i\rho_i,\qquad
 \xi_i\eta_i=Z_i,\quad \xi_i\overline{\eta_i}=W_i .
\]
Half the sum and half the difference of the two prescribed arguments give
the phases. Average the product projector of $\xi\otimes\eta$ over simultaneous
diagonal sign changes on both factors. The surviving entries are precisely
the population $[p_i s_j\rho_i\rho_j]_{ij}$ and the two coherence matrices
$ZZ^*$ and $WW^*$. This follows by retaining the monomials in which every
sign occurs an even number of times.

The averaged population after expectation is at most $ps^{\mathsf T}$
entrywise, since $\E\rho_i^2\le1$ and $\E\rho_i\rho_j\le1$ by
Cauchy--Schwarz. Sum over $k$ and supply the unused population at each
$(i,j)$ by a nonnegative multiple of $|ij\rangle\langle ij|$.
This also fills the missing common diagonal. The construction is separable.
\end{proof}
For $P=DA$ we use $p_i^k=D_{ik}$ and $s_i^k=A_{ki}$, so the bound in
\eqref{sq:budget} is exactly $D_{ik}A_{ki}$. We will construct the required
vectors without imposing a fixed value of their moduli across outcomes.

\begin{lemma}[Two columns with matching moduli]\label{sq:columns}
Let $g,h\in\C^d$ and $\rho_i=\max\{|g_i|,|h_i|\}$. There are random
vectors $X_g,X_h$ with $|(X_g)_i|=|(X_h)_i|=\rho_i$ in each outcome and
\[
 M(X_g)_{ij}=g_i\bar g_j,\qquad M(X_h)_{ij}=h_i\bar h_j\qquad(i\ne j).
\]
\end{lemma}
\begin{proof}
Choose the coordinates of $X_g$ independently. If $\rho_i=0$ use zero.
Otherwise use the values $\pm\rho_i e^{\ii\arg g_i}$ with probabilities
$(1\pm |g_i|/\rho_i)/2$, taking $\arg 0=0$. Each coordinate then has
mean $g_i$, and independence gives the stated off-diagonal moments.
Use the same construction for $h$.
\end{proof}

\subsection{A weighted transformation of correlations}\label{sq:sec:weighted}
Choose weights $t_i>0$ and put
\begin{equation}\label{sq:weights}
 \alpha_{ij}=\frac{2\sqrt{t_i t_j}}{t_i+t_j},\qquad
 d_i^k=\frac{t_i}{2(t_i+t_k)},\qquad
 \pi_{ij}^k=\alpha_{ij}(d_i^k+d_j^k).
\end{equation}
For a correlation matrix $G$ (positive semidefinite with unit diagonal)
and an index $k$, let $L^k(G)$ be Hermitian with unit diagonal and
\begin{align}
 L^k(G)_{ij}&=\pi_{ij}^k G_{ij} &&(i,j\ne k,\ i\ne j),\label{sq:leaf}\\
 L^k(G)_{ik}&=\alpha_{ik}\left(G_{ik}-
 \sum_{\ell\ne i,k} d_\ell^k G_{i\ell}G_{\ell k}\right) &&(i\ne k).
 \label{sq:center}
\end{align}
The correction in \eqref{sq:center} cancels the contributions in
\eqref{sq:leaf} when we add the two ways of placing $G$ in a product.

\begin{lemma}\label{sq:lift}
For $d\le5$ and any positive weights, $L^k(G)$ is a correlation
matrix whenever $G$ is.
\end{lemma}
\begin{proof}
The case $d=1$ is immediate. Assume $2\le d\le5$.
On $S=[d]\setminus\{k\}$ let $T=G[S,S]$ and $v=G[S,k]$, so $vv^*\preceq T$.
Write
\[
 r_i=t_i/t_k,\quad h_i=\frac{r_i}{1+r_i}=2d_i^k,\quad
 H=\Diag(h),\quad X=H^{1/2}TH^{1/2},\quad
 K_{ij}=\frac{2r_i r_j}{r_i+r_j}.
\]
Multiply rows and columns on $S$ by $\sqrt{1+r_i}$, leaving coordinate
$k$ unscaled. In the order $S,k$ the transformed $L^k(G)$ becomes
\begin{equation}\label{sq:congr}
 \begin{pmatrix}I+X+K\odot X & u\\ u^*&1\end{pmatrix},
 \qquad u=(2I+H-X)H^{1/2}v .
\end{equation}
Indeed the top diagonal is $1+h_i+r_ih_i=1+r_i$. For the other entries,
\[
 \sqrt{(1+r_i)(1+r_j)}\,\pi_{ij}^k
     =\sqrt{h_i h_j}(1+K_{ij}),\qquad
 \sqrt{1+r_i}\,\alpha_{ik}=2\sqrt{h_i}.
\]
The second equality and $XH^{1/2}=H^{1/2}TH$ give the column in
\eqref{sq:congr}.

Put $z_i=1/r_i$, $\sigma=\sum_{i\in S} z_i$, and $\beta=1/\sigma$.
The Cauchy kernel $K_{ij}=2/(z_i+z_j)$ satisfies
\begin{equation}\label{sq:cauchy2}
 K\succeq\beta\one\one^{\mathsf T},\qquad
 K-4hh^{\mathsf T}=(I-2H)K(I-2H).
\end{equation}
For the first inequality assume initially that the $z_i$ are distinct.
We have $K_{ij}=2\int_0^\infty e^{-z_i u}e^{-z_j u}\,du$.
The Gram matrix is positive definite in this case
by linear independence of the functions $u\mapsto e^{-z_i u}$ on
$[0,\infty)$. For $Z=\Diag(z)$,
$ZK+KZ=2\one\one^{\mathsf T}$. Multiply by $K^{-1}$ and take the trace
to get $\one^{\mathsf T}K^{-1}\one=\sigma$. This proves the inequality
by Cauchy--Schwarz, and continuity removes the distinctness assumption.
The second identity follows entrywise from $h_i=1/(1+z_i)$.

By \eqref{sq:cauchy2} and the Schur product theorem the top block
in \eqref{sq:congr} dominates
\[
 I+X+4HXH+\beta(I-2H)X(I-2H).
\]
The inequality $vv^*\preceq T$ gives
$uu^*\preceq(Y+H)X(Y+H)$ for $Y=2I-X$.
Put $c_0=3+4\beta$ and $J_0=Y+2\beta I$. The difference of these
last two bounds factors as
\begin{align*}
 &I+X+4HXH+\beta(I-2H)X(I-2H)-(Y+H)X(Y+H)\\
 &\quad=c_0(H-J_0/c_0)X(H-J_0/c_0)
 + \frac{(I-2X)^2}{c_0}\big[c_0 I-(1+\beta)X\big].
\end{align*}
Indeed, the terms involving $H$ on either side are
$c_0 HXH-HXJ_0-J_0XH$. The remaining polynomial identity follows by
expansion. Since $|S|\le4$,
\[
 \lambda_{\max}(X)\le\Tr X
 =|S|-\sum_{i\in S}\frac{z_i}{1+z_i}
 \le 4-\frac{\sigma}{1+\sigma}
 =\frac{3+4\beta}{1+\beta},
\]
so the difference is positive semidefinite. Taking the Schur
complement of the last diagonal entry in \eqref{sq:congr} proves
the assertion.
\end{proof}

\begin{lemma}[Cancellation]\label{sq:cancel}
For two correlation matrices $G,H$ and $i\ne j$ put
\[
 S_{ij}(G,H)=\sum_k t_k L^k(G)_{ij}H_{ik}H_{kj}.
\]
Then
\begin{equation}\label{sq:cancel-eq}
 S_{ij}(G,H)+S_{ij}(H,G)=4\sqrt{t_i t_j}\,G_{ij}H_{ij}.
\end{equation}
\end{lemma}
\begin{proof}
The terms $k=i,j$ contribute a leading term
$(t_i+t_j)\alpha_{ij}G_{ij}H_{ij}$
and a correction for each $\ell\ne i,j$. In that correction,
\[
 \alpha_{ij}(t_i d_\ell^i+t_j d_\ell^j)=t_\ell \pi_{ij}^\ell
\]
since $t_i d_\ell^i=t_\ell d_i^\ell$. Adding the other terms gives
\begin{align*}
 S_{ij}(G,H)&=2\sqrt{t_i t_j}\,G_{ij}H_{ij}\\
 &\quad+\sum_{\ell\ne i,j}t_\ell \pi_{ij}^\ell
 (G_{ij}H_{i\ell}H_{\ell j}-H_{ij}G_{i\ell}G_{\ell j}).
\end{align*}
Interchanging $G,H$ reverses the sign of every term on the second line.
\end{proof}

\subsection{Pairing the two coherence matrices}
\begin{proof}[Proof of Theorem~\ref{sq:main}]
First suppose $t_i=A_{ii}>0$ for all $i$. Normalize the four
coherence matrices to correlations by dividing their $ij$ entries
by $\sqrt{t_it_j}$. Write $b,c,e,f$ for the resulting matrices.
Write, for any two of them,
\[
 m_{ik}(b,c)=\max\{|b_{ik}|^2,|c_{ik}|^2\},\qquad
 m_{ik}=\tfrac12\big(m_{ik}(b,c)+m_{ik}(e,f)\big).
\]
The letter $m$ without arguments refers to the average of the two maxima.

We construct pairs $(Z^k,W^k)$ with matching coordinate moduli.
Fix $k$. Apply Lemma~\ref{sq:columns} to columns $b_{:k},c_{:k}$ to obtain
$X_b,X_c$. Apply it again to $e_{:k},f_{:k}$ to obtain $X_e,X_f$.
Thus, for example,
\[
 |(X_b)_i|^2=|(X_c)_i|^2=m_{ik}(b,c),\qquad
 M(X_b)_{ij}=b_{ik}b_{kj}\quad(i\ne j).
\]
For each $G$ in $\{b,c,e,f\}$, independently of the column samples, take
$Y_G$ with $M(Y_G)=L^k(G)$. This is possible by Lemma~\ref{sq:lift}. If
$L^k(G)=\sum_{\ell=1}^r y_\ell y_\ell^*$, choose $\sqrt r\,y_\ell$
with probability $1/r$. In particular $\E|(Y_G)_i|^2=1$.

Select uniformly one row of the following table and multiply \emph{both}
vectors in that row by $\sqrt{t_k}$ to obtain $Z^k,W^k$.
\begin{equation}\label{sq:table}
\begin{array}{c|c|c}
 & Z^k/\sqrt{t_k} & W^k/\sqrt{t_k}\\ \hline
 1 & X_b\odot Y_e & X_c\odot Y_e \\
 2 & \overline{X_c}\odot Y_f & \overline{X_b}\odot Y_f \\
 3 & X_e\odot Y_b & X_f\odot\overline{Y_b} \\
 4 & X_f\odot\overline{Y_c} & X_e\odot Y_c
\end{array}
\end{equation}
The moduli agree entrywise in every row. The first two rows each have
expected squared moduli $m_{ik}(b,c)$ before scaling, and the last two
have $m_{ik}(e,f)$. Consequently
\begin{equation}\label{sq:exactdiag}
 \E|Z_i^k|^2=\E|W_i^k|^2=t_km_{ik}.
\end{equation}

For the off-diagonals use $M(X\odot Y)=M(X)\odot M(Y)$ for independent
vectors and $L^k(\overline G)=\overline{L^k(G)}$. For example row 1
contributes $t_k b_{ik}b_{kj}L^k(e)_{ij}/4$ to $M(Z^k)_{ij}$.
Writing $S$ for $S_{ij}$ and adding the four rows over $k$ gives
\begin{align*}
 4\sum_k M(Z^k)_{ij}
 &=S(e,b)+S(f,\bar c)+S(b,e)+S(\bar c,f),\\
 4\sum_k M(W^k)_{ij}
 &=S(e,c)+S(f,\bar b)+S(\bar b,f)+S(c,e).
\end{align*}
By Lemma~\ref{sq:cancel} these identities give
\begin{align}
 \sum_k M(Z^k)_{ij}&=\sqrt{t_i t_j}
       (e_{ij}b_{ij}+f_{ij}\overline{c_{ij}}),\notag\\
 \sum_k M(W^k)_{ij}&=\sqrt{t_i t_j}
       (e_{ij}c_{ij}+f_{ij}\overline{b_{ij}}).\label{sq:target}
\end{align}
Multiply the $i$th coordinate of both random vectors by $\sqrt{t_i}$.
By \eqref{sq:target}, the off-diagonal entries of their summed second
moments are now exactly the two coherences of $\Psi\circ\Phi$. The
squared modulus in expectation for coordinate $i$ in pair $k$ becomes
\[
 t_i t_k m_{ik}=
 \frac{\max\{|B_{ik}|^2,|C_{ik}|^2\}+\max\{|E_{ik}|^2,|F_{ik}|^2\}}2
 \le A_{ik}A_{ki}
\]
by \eqref{sq:exactdiag} and the two PPT inequalities. This is exactly
the bound in \eqref{sq:budget} for $p_i^k=A_{ik}$ and $s_i^k=A_{ki}$.
The population matrix is $A^2=\sum_k p^k(s^k)^{\mathsf T}$, so
Lemma~\ref{sq:assembly} gives separability.
If a diagonal vanishes, add $\epsilon I$ to each of the three matrices
in both triples. This preserves PPT and the common population matrix.
Now let $\epsilon\downarrow0$ and use closedness of the separable cone.
\end{proof}

\secx{Real PPT DOC maps in dimension four}\label{mx:sec:directed}

We can also treat different actions on diagonal matrices in dimension
four when both maps are real. To use Lemma~\ref{sq:assembly}, we will
construct vectors of prescribed coordinate moduli. A \emph{phase
correlation} is a convex combination of $zz^*$ with $|z_i|=1$.
The following result allows the phase correlation to vary with the
intermediate index $k$.

\begin{theorem}\label{mx:directed}
Let $H$ be a correlation matrix of order $n\le4$ that is real after
conjugation by a diagonal unitary. Suppose the nonnegative array $w$
satisfies
\begin{equation}\label{mx:eq:dir-budget}
 w_{ii}=1,\qquad w_{ik}w_{ki}\ge |H_{ik}|^2\quad(i\ne k).
\end{equation}
For $\mathcal D_k=\Diag((\sqrt{w_{ik}})_{i=1}^n)$ there exist phase correlations
$Q_k$ such that
\begin{equation}\label{mx:eq:dir-goal}
 \off\left(\sum_{k=1}^n \mathcal D_kQ_k\mathcal D_k\right)=2\off(H).
\end{equation}
If $H$ is real, all $Q_k$ can be taken real, though the phase
vectors in their decompositions may be complex.
\end{theorem}

We will decompose $H$ into real Gram matrices whose entries have
the prescribed signs, so their entrywise moduli add. The two types of
extreme rays are rank-one matrices, treated by
Lemma~\ref{mx:lem:reciprocal}, and Gram matrices obtained by scaling
two orthonormal bases of the plane.

\subsection{Reciprocal weights for rank-one matrices}
\begin{lemma}\label{mx:lem:reciprocal}
Let $R$ be a strictly positive real array of any order with
$R_{ik}R_{ki}=1$ for all $i,k$. Define the real symmetric matrix
\[
 Q_{ii}=1,\qquad Q_{ij}=\frac{2}{\sum_k R_{ik}R_{jk}}\qquad (i\ne j).
\]
Then $Q\succeq0$. More precisely, for every bipartition into nonempty
sets $S,T$ one has $\sum_{i\in S,j\in T}Q_{ij}^2\le1$.
\end{lemma}
\begin{proof}
Denote the sum in the assertion by $C$ and let $p_{ij}=Q_{ij}^2/C$
on $S\times T$. Write $u,v$ for its two marginal probability vectors
and $w$ for the probability vector equal to $u/2$ on $S$ and $v/2$
on $T$. Jensen's inequality gives
\[
 -\log Q_{ij}^2
 \ge 2\sum_k w_k\big(\log R_{ik}+\log R_{jk}-\log(2w_k)\big).
\]
Average against $p$. The terms containing $R$ add to
$4\sum_{\ell,k}w_\ell w_k\log R_{\ell k}=0$ by reciprocity.
Writing $\mathcal H$ for Shannon entropy, this yields
\[
 \mathcal H(p)-\log C\ge \mathcal H(u)+\mathcal H(v)\ge\mathcal H(p),
\]
where the last inequality follows from nonnegativity of the relative
entropy of $p$ with respect to $u\otimes v$. Hence $C\le1$.

For any real vector $x$, split its coordinates by sign. The entries
of $Q$ on either side are nonnegative with diagonal one, and the
cross block has operator norm at most its Frobenius norm $\sqrt C$.
Thus $x^{\mathsf T}Qx\ge(\|x_S\|_2-\|x_T\|_2)^2$ when both sides
are nonempty. The one-sided case is immediate.
\end{proof}

\subsection{The signed four-cycle with independent directional ratios}

\begin{lemma}\label{mx:lem:dir-cycle}
Let
\[
 H_0=\begin{pmatrix}I_2&J\\J^T&I_2\end{pmatrix},
 \qquad J=\begin{pmatrix}c&s\\s&-c\end{pmatrix},
 \qquad c,s>0,\qquad c^2+s^2=1 .
\]
Let $a_{ik}>0$ satisfy $a_{ik}a_{ki}=1$, and set
$v^{(k)}_i=a_{ik}\sqrt{|(H_0)_{ik}|}$. There are real positive
semidefinite matrices $L_k$ satisfying
\[
 (L_k)_{ii}=(v^{(k)}_i)^2,\qquad
 \off\left(\sum_k L_k\right)=2\off(H_0).
\]
\end{lemma}

\begin{proof}
For real symmetric $F$ with zero diagonal, let
\[
 h_F(v)=\max\{\Tr(FG):G\text{ real symmetric},\ G\succeq0,\ G_{ii}=v_i^2\}.
\]
The possible off-diagonals of $\sum_k L_k$ with the prescribed
diagonals form a compact convex set. By separation it suffices to show
\begin{equation}\label{mx:eq:dir-dual}
 \sum_k h_F(v^{(k)})\ge2\Tr(FH_0)
\end{equation}
for every such $F$. We may assume all four entries in the upper-right
block of $F$ are nonzero by continuity, since the maxima are over
fixed compact sets.

\paragraph{Separating the directional ratios.}
Write $\sigma_{11}=\sigma_{22}=1$, $\sigma_{12}=\sigma_{21}=-1$.
There exist $X_1,X_2,Y_1,Y_2,T>0$ with
\[
 a_{2+j,i}=\frac{X_i}{Y_j}T^{\sigma_{ij}}
 \qquad (i,j=1,2).
\]
Indeed, for $R_{ij}=a_{2+j,i}$ take
$T^4=R_{11}R_{22}/(R_{12}R_{21})$. The array
$R_{ij}T^{-\sigma_{ij}}$ has rank one and positive entries.
Let $D=\Diag(X_1,X_2,Y_1,Y_2)$ and $F'=D^{-1}FD^{-1}$.
We have $h_F(v)=h_{F'}(Dv)$. For pivot $i$ the vector
$Dv^{(i)}/X_i$ has pivot radius one, zero at the other row, and radii
$\sqrt{|J_{ij}|}T^{\sigma_{ij}}$ at the two columns.
For pivot $2+j$ the vector $Dv^{(2+j)}/Y_j$ has the analogous radii
$\sqrt{|J_{ij}|}T^{-\sigma_{ij}}$ at the rows.

Let $p_i$ and $q_j$ be half the respective values of $h_{F'}$ at these
rescaled radii. Put
\[
 g_{ij}=F'_{i,2+j}\operatorname{sgn}(J_{ij})\sqrt{|J_{ij}|},
 \qquad A_{ij}=g_{ij}T^{\sigma_{ij}},\qquad B_{ij}=g_{ij}T^{-\sigma_{ij}}.
\]
By homogeneity, \eqref{mx:eq:dir-dual} is equivalent to
\begin{equation}\label{mx:eq:dir-quad}
 \sum_i p_iX_i^2+\sum_j q_jY_j^2
 \ge 2\sum_{i,j} g_{ij}\sqrt{|J_{ij}|}X_iY_j .
\end{equation}
To compute $p_i$, first absorb the signs of $J_{i1},J_{i2}$ in the
two column unit vectors of a real Gram representation. If their inner
product is $t$, maximize over the pivot unit vector. This gives
\[
 p_i=\max_{-1\le t\le1}
 \left(\sqrt{A_{i1}^2+A_{i2}^2+2tA_{i1}A_{i2}}
       +\operatorname{sgn}(J_{i1}J_{i2})\sqrt{cs}\,F'_{34}t\right).
\]
The factors $T^{\sigma_{i1}}T^{\sigma_{i2}}$ cancel in the last term.
The analogous formula for $q_j$ uses column $j$ of $B$ and the chord
$F'_{12}$. At $t=0$ we obtain
\[
 p_i\ge\sqrt{A_{i1}^2+A_{i2}^2},\qquad
 q_j\ge\sqrt{B_{1j}^2+B_{2j}^2}.
\]
At $t=1$ adding opposite pivots cancels each chord, so
\begin{equation}\label{mx:eq:dir-chords}
 p_1+p_2\ge\sum_i|A_{i1}+A_{i2}|,\qquad
 q_1+q_2\ge\sum_j|B_{1j}+B_{2j}|.
\end{equation}

\paragraph{At most two positive entries.}
Discard nonpositive terms on the right of \eqref{mx:eq:dir-quad}.
A single positive entry is covered by
$A_{ij}X_i^2+B_{ij}Y_j^2\ge2g_{ij}X_iY_j$, since $A_{ij}B_{ij}=g_{ij}^2$.
The same argument works for two entries in disjoint rows and columns.
For two positive entries in row $i$, use $q_j\ge B_{ij}$ and complete
the two squares in $Y_j$. This requires a coefficient of $X_i^2$ equal to
\[
 \sum_j |J_{ij}|g_{ij}^2/B_{ij}
 =\sum_j |J_{ij}|A_{ij}
 \le\sqrt{A_{i1}^2+A_{i2}^2}\le p_i.
\]
Here the row of $J$ has norm one. The column case follows by transposition.

\paragraph{Three or four positive entries.}
For three positive entries, move the negative entry to position $(2,2)$.
For four positive entries, \eqref{mx:eq:dir-chords} shows that at most one
$p_i$ falls below its row sum in $A$. Put that row first if it exists,
and put the analogous deficient column of $B$ first if it exists.
These permutations preserve the estimates after possibly exchanging
$c,s$ and replacing $T$ by $1/T$. In particular
$|J_{11}|=|J_{22}|=c$ in the new notation.

Normalize by replacing the variables $X_i,Y_j$ by
$\sqrt{A_{11}}X_i,\sqrt{B_{11}}Y_j$, respectively.
Accordingly divide $A,p$ by $A_{11}$, $B,q$ by $B_{11}$ and $g$ by
$g_{11}$. The bounds are homogeneous separately in $(A,p)$ and
$(B,q)$. The mixed term in \eqref{mx:eq:dir-quad} scales correctly
since $A_{11}B_{11}=g_{11}^2$ and $g_{11}>0$ before normalization.
For some $b,d>0$, $z\ne0$ and $\gamma=T^4>0$ the normalized arrays are
\[
 A=\begin{pmatrix}1&b\\d/\gamma&z\end{pmatrix},\qquad
 B=\begin{pmatrix}1&\gamma b\\d&z\end{pmatrix},\qquad
 g=\begin{pmatrix}1&\sqrt\gamma b\\d/\sqrt\gamma&z\end{pmatrix}.
\]
Put $u=(1+b-p_1)_+$ and $v=(1+d-q_1)_+$, where $x_+=\max(x,0)$.
The norm estimates imply
\begin{equation}\label{mx:eq:dir-uv}
 0\le u\le1+b-\sqrt{1+b^2}\le b,\qquad
 0\le v\le1+d-\sqrt{1+d^2}\le d.
\end{equation}
We always have $p_1\ge1+b-u$, $q_1\ge1+d-v$.
\begin{enumerate}
\item If $z=-e<0$, then
\[
 p_2\ge d/\gamma+(u-e)_+,\qquad q_2\ge\gamma b+(v-e)_+.
\]
Indeed $p_2\ge d/\gamma$, and when $u>0$ the chord bound gives
$p_2\ge u+|d/\gamma-e|\ge u+d/\gamma-e$. Apply the same argument
to $q_2$.
\item If $z>0$, our ordering and \eqref{mx:eq:dir-chords} give
$p_2\ge d/\gamma+z+u$ and $q_2\ge\gamma b+z+v$.
Reserve $z(X_2^2+Y_2^2)$ to cover $2z\sqrt c\,X_2Y_2$.
This reduces the estimates to the preceding case with $e=0$.
\end{enumerate}
Writing $X=X_1$, $Y=Y_1$, it remains to prove
\begin{align}
 &(1+b-u)X^2+(1+d-v)Y^2
   +[d/\gamma+(u-e)_+]X_2^2+[\gamma b+(v-e)_+]Y_2^2 \notag\\
 &\quad\ge 2\sqrt c\,XY+
  2\sqrt s\left(\sqrt\gamma bXY_2+\frac{d}{\sqrt\gamma}X_2Y\right)
  -2e\sqrt c\,X_2Y_2 .\label{mx:eq:dir-rem}
\end{align}

\paragraph{Reduction to the endpoints in $e$.}
For fixed $X,Y$, truncate $X_2$ at $\sqrt{s\gamma}\,Y$ and $Y_2$ at
$\sqrt{s/\gamma}\,X$. This can only decrease the difference between the
left and right sides of \eqref{mx:eq:dir-rem}. Indeed, each truncation
moves the corresponding quadratic with coefficient $d/\gamma$ or
$\gamma b$ to its minimizer when needed, and the remaining terms
depending on that variable are nondecreasing. Thus write
$X_2=\sqrt{s\gamma}\,\ell Y$, $Y_2=\sqrt{s/\gamma}\,m X$ with
$0\le\ell,m\le1$. Define
\begin{align*}
 r&=1+b-u,& t&=1+d-v,\\
 A_0&=r-sb m(2-m),& B_0&=t-sd\ell(2-\ell),\\
 A(e)&=A_0+(s/\gamma)m^2(v-e)_+,&
 B(e)&=B_0+s\gamma\ell^2(u-e)_+.
\end{align*}
By \eqref{mx:eq:dir-uv}, $r\ge\sqrt{1+b^2}\ge c+sb$ and
$t\ge\sqrt{1+d^2}\ge c+sd$. Consequently $A_0,B_0\ge c$.
After substitution, \eqref{mx:eq:dir-rem} follows from
\begin{equation}\label{mx:eq:dir-product}
 \sqrt{A(e)B(e)}\ge\sqrt c\,(1-es\ell m).
\end{equation}
On $0\le e\le\min(u,v)$ the left side is concave as the geometric
mean of two positive affine functions. It suffices to check $e=0$
and to prove the estimate for $e\ge\min(u,v)$.

\paragraph{The endpoint $e=0$.}
Minimizing in $m$ and $\ell$ separately gives
\[
 A(0)\ge r-\frac{sb^2}{b+v/\gamma},\qquad
 B(0)\ge t-\frac{sd^2}{d+\gamma u}.
\]
Their two lower bounds are positive and concave in $(u,v)$ on the
rectangle \eqref{mx:eq:dir-uv}, because $-1/x$ is concave for $x>0$.
Their geometric mean is concave as well, since the geometric mean
is concave and increasing in each argument. We may therefore check
the four corners of the rectangle. If $u=0$ the first lower bound
is at least $1+b-sb\ge1$ and the second is at least $c$. The case
$v=0$ is symmetric.

At the remaining corner $r=\sqrt{1+b^2}$ and $t=\sqrt{1+d^2}$.
Put $\lambda=1-u/b$, $\mu=1-v/d$, and
$P=uv/(bd)=(1-\lambda)(1-\mu)$. Both $\lambda,\mu$ belong to $[0,1)$.
Since $\lambda=(r-1)/b$, we have
\[
 \frac{ur}{b}=\frac{1+\lambda^2}{1+\lambda}
 \ge 1-\lambda+\lambda^2,\qquad
 \frac{vt}{d}\ge 1-\mu+\mu^2.
\]
An identity independent of $\gamma$ is
\begin{align*}
 2(1-\lambda+\lambda^2)(1-\mu+\mu^2)
 &=2P+(1-P)^2+(\lambda-\mu)^2+\lambda^2\mu^2 .
\end{align*}
It follows that
\[
 P(rt-c)-c(1-c)\ge
 (1-c)P+\tfrac12(1-P)^2-c(1-c)
 =\tfrac12(P-c)^2+\tfrac12(1-c)^2\ge0 .
\]
Now $r-sb\ge c$ and $t-sd\ge c$ imply
\[
 A(0)\ge\frac{bc+(v/\gamma)r}{b+v/\gamma},\qquad
 B(0)\ge\frac{dc+\gamma u t}{d+\gamma u}.
\]
Subtracting $c$ from the product of these last two fractions and
clearing the positive denominator gives
\[
 bd\big[P(rt-c)-c(1-c)\big]
   +cb\gamma u(t-1)+cd(v/\gamma)(r-1)\ge0 .
\]
This proves \eqref{mx:eq:dir-product} at $e=0$.

\paragraph{The range $e\ge\min(u,v)$.}
Interchanging $u,b,m$ with $v,d,\ell$ and inverting $\gamma$ if
necessary, suppose $v\le u$. Put $L=t-sd$. We have $L\ge c$ and
$L\ge1-sv>0$ since $d\ge v$ and $v\le1+d-\sqrt{1+d^2}<1$. Moreover
\[
 B_0=L+sd(1-\ell)^2,\qquad A_0\ge c+(1-c)(1-m)^2 .
\]
The second inequality writes $A_0$ as a convex combination of
$r-sb\ge c$ and $r\ge1$ with weight $(1-m)^2$ on the latter.
Cauchy--Schwarz yields
\begin{align*}
 \frac{(1-sv\ell m)^2}{B_0}
 &\le\frac{(1-svm)^2}{L}+\frac{s v^2m^2}{d}\\
 &\le\frac{(1-m)^2}{c}+2m(1-m)+m^2\big[(1-sv)+sv\big]\\
 &=1+(c^{-1}-1)(1-m)^2\le A_0/c .
\end{align*}
For the second line expand $1-svm=(1-m)+m(1-sv)$ and use the two
bounds on $L$ and $v\le d$. As $e\ge v$, this proves
\eqref{mx:eq:dir-product} and completes the proof.
\end{proof}

\subsection{From the two estimates to all real correlations}

\begin{proof}[Proof of Theorem~\ref{mx:directed}]
Conjugating all $Q_k$ by the same diagonal unitary preserves their
phase representations and commutes with every $\mathcal D_k$. We may therefore
assume $H$ real.

On a pair with $H_{ik}\ne0$, let $\rho_{ik}=\sqrt{w_{ik}/w_{ki}}$.
On zero pairs put $\rho_{ik}=1$. Thus $\rho_{ik}\rho_{ki}=1$ and
$\rho_{ik}|H_{ik}|\le w_{ik}$, including the diagonal. We seek
real positive semidefinite matrices $L_k$ satisfying
\begin{equation}\label{mx:eq:dir-conformal}
 (L_k)_{ii}=\rho_{ik}|H_{ik}|,\qquad
 \off\left(\sum_k L_k\right)=2\off(H).
\end{equation}

Consider the cone of all real positive semidefinite matrices with
the same weak entry signs as $H$, imposing zeros at the zero entries
of $H$. Its trace-one base is compact. By finite-dimensional convexity,
$H$ is a finite sum of matrices on extreme rays of this cone. Their
absolute values add entrywise because all nonzero summands at each
entry have the same sign. It suffices to solve \eqref{mx:eq:dir-conformal}
on each extreme ray, keeping $\rho$ fixed.

For an extreme ray represented by a matrix $G$ of rank $r$, take
spanning real Gram vectors $v_i$ on its nonzero rows. The space of
real symmetric $r\times r$ matrices $T$ satisfying
$v_i^T T v_j=0$ whenever $i<j$ and $G_{ij}=0$ must have dimension one.
It contains the identity, and any independent solution would give
two nonproportional perturbations by the Gram forms $I\pm\epsilon T$
preserving all zeros and all nonzero signs for small $\epsilon>0$.
Thus at least $r(r+1)/2-1$ independent zero equations are needed.

Rank four is impossible. Rank three requires at least five zero
pairs, leaving at most one off-diagonal edge. Such a matrix is a
direct sum of blocks of order at most two and cannot span an extreme
ray of rank three. In rank two there must be two independent
orthogonality equations. They cannot share a nonzero Gram vector,
because its orthogonal complement is a line. Thus there are two
disjoint orthogonal pairs. After normalization they give two
orthonormal bases of $\R^2$. The cross matrix is orthogonal, with no
zero entry since otherwise the two bases coincide up to signs and
order and the equations are dependent. By permuting coordinates and
changing signs, this gives the matrix of Lemma~\ref{mx:lem:dir-cycle}.
Rank one, after normalization and sign changes, gives the all-ones
matrix on the nonzero rows.

More explicitly, on its nonzero rows write $G=D H_0 D$ with
$D=\Diag(d_i)$ real invertible and $H_0$ either all ones or the
normalized signed four-cycle. Set
\[
 a_{ik}=\sqrt{\rho_{ik}|d_k|/|d_i|}.
\]
This is a positive reciprocal array. For the all-ones case take
$Q$ from Lemma~\ref{mx:lem:reciprocal} and
$M_k=\Diag(a_{:k})Q\Diag(a_{:k})$. For the four-cycle take the matrices $M_k$ from Lemma~\ref{mx:lem:dir-cycle}. In either case,
\[
 (M_k)_{ii}=a_{ik}^2|(H_0)_{ik}|,\qquad
 \off\left(\sum_k M_k\right)=2\off(H_0).
\]
The matrices $DM_kD$ now have diagonal entries $\rho_{ik}|G_{ik}|$
and the required summed off-diagonal entries. Extend by zero rows
and columns, using zero matrices for absent pivots. Summing over the
extreme rays proves \eqref{mx:eq:dir-conformal}.

Increase each diagonal $(L_k)_{ii}$ to $w_{ik}$ by adding a nonnegative
diagonal matrix. Normalize the resulting matrices on their positive
diagonal coordinates and extend by an identity block on the remaining
coordinates. This gives real correlations $Q_k$ satisfying
\eqref{mx:eq:dir-goal}.

Finally every real correlation of order at most four is a phase
correlation. Indeed, at an extreme real correlation of rank $r$, the
unit Gram vectors $v_i$ must have $v_iv_i^T$ spanning the symmetric
matrices of order $r$. Otherwise a nonzero symmetric matrix orthogonal
to them would give two distinct perturbations of the Gram form
preserving the diagonal. Thus $r(r+1)/2\le4$ and $r\le2$. Identify
planar unit vectors with complex numbers $z_i$ of modulus one.
Their real Gram matrix equals $(zz^*+\bar z z^T)/2$. Take convex
combinations of the extreme points to finish.
\end{proof}

\subsection{Application to the composition of two PPT DOC maps}

\begin{corollary}\label{mx:cor:dir-real}
Let $\Phi_{A,B,C}$ and $\Psi_{D,E,F}$ be PPT DOC maps in the same
basis on $M_n(\C)$ with $n\le4$. Put
$q_i=\sqrt{A_{ii}D_{ii}}$ and $S=\{i:q_i>0\}$.
On $S$ define two correlations
\begin{equation}\label{mx:eq:dir-HK}
 H_{ij}=\frac{E_{ij}B_{ij}+F_{ij}\overline{C_{ij}}}{2q_iq_j},
 \qquad K_{ij}=\frac{E_{ij}C_{ij}+F_{ij}\overline{B_{ij}}}{2q_iq_j}.
\end{equation}
If $H$ and $K$ are each real after conjugation by a diagonal unitary,
then $\Psi\circ\Phi$ is entanglement breaking. The two unitaries may be different.
In particular this holds for arbitrary population matrices when
$B,C,E,F$ are real.
\end{corollary}
\begin{proof}
The Schur product theorem gives positivity in \eqref{mx:eq:dir-HK},
and the common diagonal conditions give unit diagonals. On $S$ take
\[
 w_{ik}=D_{ik}A_{ki}/q_i^2.
\]
Then $w_{ii}=1$ and the two input PPT inequalities give
\[
 \max\{|H_{ik}|,|K_{ik}|\}
 \le \frac{\sqrt{D_{ik}D_{ki}A_{ik}A_{ki}}}{q_iq_k}
 =\sqrt{w_{ik}w_{ki}} .
\]
Apply Theorem~\ref{mx:directed} separately to $H,K$ with this same
array. Conjugate both decompositions by $\Diag((q_i)_{i\in S})$.
For pivot $k$ the resulting two phase ensembles have the same
coordinate moduli $\sqrt{D_{ik}A_{ki}}$. Their second moments,
summed over $k$, give exactly the two off-diagonal coherences of
$\Psi\circ\Phi$ from \eqref{mx:eq:dir-HK}.
Extend these vectors by zeros outside $S$ and use zero vectors for
$k\notin S$. At every index outside $S$, positivity forces the
corresponding row and column of at least one factor's two coherence
matrices to vanish. Thus the composite coherences vanish on all
such pairs. Lemma~\ref{sq:assembly} with $p_i^k=D_{ik}$ and
$s_i^k=A_{ki}$ proves separability, including when $S$ is empty.
\end{proof}

\clearpage
\secx{Reproducibility of the finite calculations}\label{app:checks}

The directory \texttt{anc/} of the source archive contains the integer
and rational checks and their text outputs. All parameters defining the
channels occur in the paper itself. The program reads the three arrays
in Appendix~\ref{sec:list} directly from the source and compares them
with a separately encoded copy.

\paragraph{The example in dimension 22,950.}
Run the following command in the directory containing the manuscript.
\begin{center}
\small\verb|python3 anc/Audit_22950.py PPT_DOC_Counterexample_Full.tex|
\end{center}
The independent calculation checks the Gram identity, incidence phases
and the local tests used in Lemma~\ref{lem:time-five}. It then decodes
the lists and verifies the comparison rules and the inequalities in
Proposition~\ref{prop:fixed-witness}. The following counts allow an
independent implementation to check the data at intermediate stages.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Point triples $i<j<k$ of the full plane & $790\,244$\\
Local complex assignments of orders $1,2,3,4,5$ &
 $2,\ 17,\ 2\,791,\ 11\,697,\ 48\,310$\\
Retained incidences & $2\,240$\\
Total length of the line paths & $18\,470$\\
Comparison functions for pairs of lines & $16\,471$\\
Direct comparisons between incidences at distinct points & $2\,480\,400$\\
Transitivity tests & $100\,394\,842$\\
Distinct positive prescriptions & $243\,448\,110$\\
Conflicts on diagonals, edges or reversed pairs & $0$\\
\bottomrule
\end{tabular}
\end{center}

The calculation uses incidence data and bit sets. In particular one
need not store a dense Choi matrix of order $22\,950^2$.
The parameters involving $t$ are handled by inequalities on exponents.
The sign of the witness pairing is certified by rational bounds.

\paragraph{Running the complete set of checks.}
With Python 3.10 or later, NumPy and SymPy installed, run
\verb|python3 anc/run_checks.py| with assertions enabled. Besides the
preceding check this runs the following programs.
\begin{description}[leftmargin=0pt,labelsep=0pt,labelwidth=0pt,style=nextline,itemsep=4pt]
\item[\normalfont\texttt{anc/Verify\_DOC\_Powers.py}]
Checks the $391$ real corner determinants, the exceptional phase
estimates, the six interleavings, the comparison data, and the
numerical inequalities for the dimension bounds. It also tests finite
examples of the ordering in Section~\ref{sec:track}.
\item[\normalfont\texttt{anc/Audit\_Bernstein.py}]
Recomputes the fourteen polynomial tests of Section~\ref{sec:nine}
using integer Bernstein coefficients and subdivision.
\item[\normalfont\texttt{anc/Audit\_Exponents.py}]
Encloses the contour integrals by rational arithmetic and checks
the numerical margins for the signed-walk estimates.
\end{description}

The programs check the finite reductions stated in the proofs.
In particular they do not establish the general sorting argument,
the probabilistic existence statements or the analytic estimates
preceding the numerical bounds. These parts are proved in the text.

\clearpage
\markboth{References}{}
\phantomsection
\end{document}